\ifdefined\pdfoutput\pdfoutput=1\fi
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=24mm,top=22mm,bottom=23mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,enumitem}
\usepackage{xcolor,tikz,microtype}
\usetikzlibrary{arrows.meta,positioning,calc,fit,backgrounds}
\usepackage{titlesec}
\usepackage{hyperref}
\definecolor{ink}{RGB}{24,48,75}
\definecolor{sea}{RGB}{0,99,100}
\definecolor{rust}{RGB}{152,66,25}
\hypersetup{colorlinks=true,allcolors=sea,pdftitle={CDAWG Size and Optimal Bit-Space Bounds for Pattern Matching},pdfauthor={Shunsuke Inenaga}}
\titleformat*{\section}{\Large\bfseries}
\titleformat*{\subsection}{\large\bfseries}
\titlespacing*{\section}{0pt}{2.4ex plus .5ex minus .2ex}{1.1ex}
\titlespacing*{\subsection}{0pt}{1.9ex plus .4ex minus .2ex}{.75ex}
\titlespacing*{\paragraph}{0pt}{1.1ex plus .3ex minus .1ex}{1em}
\setlist{leftmargin=1.6em,topsep=4pt,itemsep=2pt,parsep=0pt}
\renewcommand{\arraystretch}{1.14}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newtheorem{corollary}{Corollary}
\newcommand{\eps}{\varepsilon}
\newcommand{\term}{\mathtt{\$}}
\newcommand{\rev}[1]{#1^{\mathrm R}}
\newcommand{\MR}{\mathsf{MRep}(T)}
\newcommand{\CDAWG}{\mathsf{CDAWG}}
\newcommand{\occ}{\mathsf{occ}}
\newcommand{\Pre}{\mathsf{LChar}}
\newcommand{\Post}{\mathsf{RChar}}
\newcommand{\cN}{\mathcal C}
\newcommand{\vect}{\mathbf p}
\newcommand{\rl}{g_{\mathrm{rl}}}
\newcommand{\noov}{z_{\mathrm{no}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doiurl}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\code}[1]{\mathtt{#1}}
\newcommand{\im}{\varphi}
\newcommand{\sdom}{\operatorname{dom}}
\tikzset{
  exdiagram/.style={x=1cm,y=1cm,>=Stealth,every node/.style={font=\small}},
  exvertex/.style={draw=ink,fill=white,line width=.6pt,rounded corners=2pt,
                minimum width=10mm,minimum height=6.2mm,inner xsep=4pt,inner ysep=1pt},
  exfocus/.style={exvertex,draw=sea,fill=sea!7,line width=.85pt},
  exedge/.style={->,line width=.64pt,draw=ink},
  exmain/.style={exedge,draw=sea,line width=1pt},
  exother/.style={exedge,draw=rust,line width=.8pt},
  exlabel/.style={fill=white,inner sep=1.5pt},
  exhead/.style={font=\small},
  exleaf/.style={circle,draw=ink,fill=white,inner sep=1pt,minimum size=5.6mm}
}
\newcommand{\Sub}{\mathsf{Sub}}
\newcommand{\pre}{\mathsf{pre}}
\newcommand{\wt}{\mathsf{weight}}
\newcommand{\bp}{B^+}
\newcommand{\first}{\mathsf{first}}
\newcommand{\capocc}{\widehat{\mathsf{occ}}}
\newcommand{\eL}{e_{\rm L}}
\newcommand{\good}{\mathcal{T}}
\newcommand{\dF}{\mathcal F}
\begin{document}
\thispagestyle{plain}
\suppressfloats[t]% no float above the title
\begin{center}
{\LARGE CDAWG Size and Optimal Bit-Space Bounds for Pattern Matching\par}
\vspace{1.5em}
{\large Shunsuke Inenaga\par}
\vspace{.35em}
{Department of Informatics, Kyushu University\par}
\end{center}

\smallskip
\begin{abstract}
\setlength{\baselineskip}{13pt}
\vspace{.25em}
Let $T$ be a text of length $n-1$ over an integer alphabet of size $2\le\sigma\le n$,
and let $e$
be the number of edges of the compact directed acyclic word graph (CDAWG)
[Blumer et al.\ 1987] of $T\term$, where $\term$ is a unique end-marker.
Previous CDAWG-based indexing structures [Belazzougui \& Cunial, SPIRE 2017, and Inenaga,
Acta Inf.\ 2024] can report all occurrences of a pattern in $T$ with $O(e)$ words,
namely $O(e\log n)$ bits.

\medskip
For the decision version of pattern matching, we present a deterministic index of
$O(e\log\sigma)$ bits which determines whether a pattern of length $m$ occurs in $T$
in $O(m)$ time without access to $T$. A query uses $O(\min\{m,e\})$ words of working
space. The query time is independent of $\sigma$, and the index takes $O(e)$ bits for
constant-size alphabets. For each alphabet size, we exhibit a family of texts with a
common value of $e$ such that every index for this decision problem requires
$\Omega(e\log\sigma)$ bits for at least one member of the family, regardless of
the query time.
Thus, our index is asymptotically optimal in worst-case space as a function of $e$ and $\sigma$.

\medskip
We also show that, for pattern matching, $e$ alone can give a better bound on
worst-case index space in bits than eight other measures of repetitiveness combined.
These include the number of runs in the Burrows--Wheeler transform and the sizes of
the LZ77 factorization and the smallest grammar. We allow unrestricted query time
in this comparison. For fixed $n$ and $\sigma$, we consider bounds that depend only
on the chosen measures and are non-decreasing in each. Thus, a bound evaluated at
$T$ must cover every text whose measures are no larger. For some binary texts, all
eight measures are $o(e)$, yet the smallest such bound in terms of the eight measures
is $\Theta(e\sqrt{\log e})$ bits, whereas $e$ alone gives $O(e)$ bits. More generally,
for $\sigma=e^{o(1)}$, all eight measures can be $o(e)$ while the smallest such
bound in terms of them is $\omega(e\log\sigma)$ bits.
\end{abstract}

\setlength{\abovedisplayskip}{8pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 3pt}
\setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}

\section{Introduction}\label{sec:intro}
Let $T$ be a non-empty text over an integer alphabet $\Sigma$ of size $\sigma$.
Without access to $T$ at query time, we wish to determine whether a given pattern $P$
of length $m$ occurs in $T$.

The suffix tree~\cite{weiner} answers queries in $O(m)$ time. Merging its isomorphic
subtrees gives the \emph{compact directed acyclic word graph} (CDAWG)~\cite{blumer}.
Let $\term$ be a unique end-marker, $n=|T\term|$, and $e$ the number of edges of the
CDAWG of $T\term$. We assume $2\le\sigma\le n$. We have $e=O(n)$~\cite{blumer},
and $e$ can be sublinear for repetitive texts~\cite{composite}. Let $\occ(P)$ denote
the number of occurrences of $P$ in $T$. Belazzougui and Cunial~\cite{bc} report them in
$O(m+\occ(P))$ time with $O(e)$ words, without storing $T$ explicitly. Two words
per edge for its destination and label length already take $\Theta(e\log n)$ bits.

In his survey, Navarro~\cite{nav} describes $e$ as the weakest of the measures of
repetitiveness studied there. Indeed, the number $r$ of runs in the Burrows--Wheeler
transform (BWT), the size $z$ of the LZ77 factorization, the substring complexity
$\delta$, and the sizes $\gamma$ and $g$ of the smallest string attractor and the
smallest grammar are all $O(e)$, while $e$ can be much larger~\cite{cleary,nav,np}.
For example, $T=\code{a}^{n-1}$ has only $r=2$ BWT runs, while $e=2n-2$.

In view of this gap, $e$ might seem a poor choice for bounding the size of an index.
Surprisingly, for the decision version of pattern matching, the
optimal worst-case index size in terms of $e$ and $\sigma$ is $\Theta(e\log\sigma)$ bits.
Up to a constant factor, this is the space needed to store one character per CDAWG edge.
Namely, we present a deterministic index of $O(e\log\sigma)$ bits which determines
whether $P$ occurs in $T$ in $O(m)$ time without access to $T$
(Theorem~\ref{thm:membership}). Conversely, for each alphabet size, we construct
a family of texts with a common value of $e$. Every index for this decision problem
requires $\Omega(e\log\sigma)$ bits for at least one member of the family, regardless
of the query time (Theorem~\ref{thm:info}).
Thus, our index is asymptotically optimal in worst-case space as a function of $e$ and $\sigma$.

Theorem~\ref{thm:info} leaves room for better bounds in terms of other measures.
Consider again $T=\code{a}^{n-1}$. Since $r=2$, the $O(r\log n)$-bit index of
Nishimoto and Tabei~\cite{nt} uses only $O(\log n)$ bits, although $e=2n-2$.
Combining measures can narrow the class of texts that a space bound must cover.

To make the comparison precise, we fix $n$ and $\sigma$ and consider space bounds that depend only on the chosen
measures and are non-decreasing in each. The index may use any property of the text,
and we allow unrestricted query time. A bound in terms of $r$ alone must
cover all texts with at most $r$ BWT runs. If we also use $z$, we need only cover those among them
with at most $z$ LZ77 phrases. If $r,z,\delta,\gamma$ and $g$ are all $o(e)$, can we
always improve on the $O(e\log\sigma)$-bit bound by using all five measures together?

The answer is negative even if we use three more measures. We show that, for the
decision version of pattern matching, $e$ alone can give a better bound on worst-case
index space in bits than all eight measures combined. For $\sigma=e^{o(1)}$, we exhibit
texts for which all eight measures are $o(e)$, yet the smallest such bound in terms
of all eight is $\omega(e\log\sigma)$ bits (Theorem~\ref{thm:measures}).
For the binary texts in Table~\ref{tab:intro-comparison}, each measure is
$\Theta(e/\sqrt{\log e})$. Together they give a tight bound of $\Theta(e\sqrt{\log e})$
bits, whereas $e$ alone gives $O(e)$ bits.

Table~\ref{tab:results} compares CDAWG indexes for three tasks, with the working
space shown separately. Our space improvement for pattern matching concerns the
decision problem. The previous indexes also report occurrences~\cite{bc,sim}.
We can also compute the \emph{matching statistics lengths}, i.e., for each suffix
of $P$, the length of its longest prefix occurring in $T$. The $O(m)$ time for
both pattern matching and computing these lengths is independent of $\sigma$.

\begin{table}[!htb]
\centering
\caption{Index sizes for CDAWG-based data structures. Our bounds and those
of~\cite{bc} hold for integer alphabets. Our data structures recover $T$ in $O(n)$
time and perform each of the other tasks in $O(m)$ time. The working space is for
our algorithms and excludes the output. For matching statistics, we use a read-write
output array for the lengths and also test the uniqueness of non-empty matches.}
\label{tab:results}
\smallskip
\small
\setlength{\tabcolsep}{1.4pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lcccl@{}}
\toprule
task & previous work & this work (bits) & working space (words) & \\
\midrule
pattern matching & $O(e)$ words~\cite{bc,sim} & $O(e\log\sigma)$ & $O(\min\{m,e\})$ & Theorem~\ref{thm:membership}\\
matching statistics & $O(e)$ words~\cite{bc,om} & $O(e\log\sigma)$ & $O(\min\{m,e\})$ & Corollary~\ref{cor:ms}\\
recovering $T$ & $O(e)$ words~\cite{bcst} & $O(e\log\sigma)$ & $O(e)$ & Proposition~\ref{prop:decode}\\
\bottomrule
\end{tabular*}
\end{table}

The three additional measures in Table~\ref{tab:intro-comparison} are the size $b$ of
the smallest bidirectional macro scheme, the size $\rl$ of the smallest run-length
grammar and the number $\noov$ of phrases in the LZ77 factorization without overlaps.

\begin{table}[!htb]
\centering
\caption{Monotone bounds on worst-case index space in bits for pattern matching
evaluated at the binary texts $T$ of Theorem~\ref{thm:measures}.
The index for $T$ itself can be smaller. We allow unrestricted query time.
Our index attains the second bound in $O(m)$ query time.}
\label{tab:intro-comparison}
\smallskip
\small
\renewcommand{\arraystretch}{1.26}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lcc@{}}
\toprule
measures used & value of each measure for $T$ & smallest monotone bound (bits)\\
\midrule
$r,z,b,\gamma,\delta,\rl,g,\noov$ & $\Theta(e/\sqrt{\log e})$ & $\Theta(e\sqrt{\log e})$\\
CDAWG size $e$ alone & $e$ & $\Theta(e)$\\
\bottomrule
\end{tabular*}
\end{table}

Why is the first bound in Table~\ref{tab:intro-comparison} larger? Fix one of the
binary texts $T$ of Theorem~\ref{thm:measures}. For each of the eight measures,
take its value on $T$ as an upper limit. By monotonicity, the first bound must
cover every binary text of length $|T|$ that satisfies all eight limits.
In Section~\ref{sec:eight}, we construct $2^{\Theta(e\sqrt{\log e})}$ such texts.
For any two of them, some pattern occurs in one but not in the other. Their indexes
must therefore be distinct, which gives the lower bound of $\Omega(e\sqrt{\log e})$
bits. The second bound need only cover texts with at most $e$ CDAWG edges.
Each of the texts we construct has far more than $e$ edges.

\clearpage
\begin{figure}[!htb]
\centering
\begin{tikzpicture}[exdiagram]
\node[exvertex] (r) at (0,0) {$\eps$};
\node[exvertex] (a) at (2.65,0) {$\code a$};
\node[exfocus] (aa) at (5.35,0) {$\code{aa}$};
\node[exfocus,minimum width=15mm] (y) at (8.95,0) {$\code{aaab}$};
\node[exvertex,double,double distance=1.4pt] (t) at (13.2,0) {sink};
\draw[exmain] (r)--node[exlabel] {$\code a$}(a);
\draw[exmain] (a)--node[exlabel] {$\code a$}(aa);
\draw[exmain] (aa)--node[exlabel] {$\code{ab}$}(y);
\draw[exmain] (y)--node[exlabel] {$\code{aaab}\term$}(t);
\draw[exother] (aa.south) .. controls +(0,-.85) and +(-.18,-.85) ..
     node[exlabel] {$\code b$} ([xshift=-3mm]y.south);
\draw[exother] (a.north) .. controls +(.5,1.08) and +(-.55,1.08) ..
     node[exlabel] {$\code b$} ([xshift=-3mm]y.north);
\draw[exother] (r.north) .. controls +(.4,2.06) and +(-.35,2.06) ..
     node[exlabel] {$\code b$} ([xshift=1mm]y.north);
\draw[exedge] ([xshift=4.5mm]y.north) .. controls +(.2,.92) and +(-.2,.92) ..
     node[exlabel] {$\term$} (t.north);
\draw[exedge] (r.south) .. controls +(.7,-1.93) and +(-.7,-1.93) ..
     node[exlabel] {$\term$} (t.south);
\end{tikzpicture}
\caption{The CDAWG of $T\term$ for $T=\code{aaabaaab}$, which has $e=9$ edges and $\mu=4$ non-sink nodes. The horizontal path from the source $\eps$ (the empty string) to the sink spells out $T\term$.
There are two edges from $\code{aa}$ to $\code{aaab}$, one of which is labeled by $\code{ab}$
since $\code{aaa}$ is followed only by $\code b$ in $T$.}
\label{fig:cdawg}
\end{figure}

\paragraph{Our data structure.}
How can we check the next character inside a CDAWG edge without storing
its label? In Figure~\ref{fig:cdawg}, after matching $\code{aaa}$, we are halfway
along the edge labeled $\code{ab}$. Consider the suffix $\code{aa}$ of the match.
In $T$, $\code{aa}$ can be followed by either $\code a$ or $\code b$.
If we know that it is preceded by $\code a$, only $\code b$ is possible.
If it is preceded by $\code b$, as in $\code{baa}$, only $\code a$ is possible
(Figure~\ref{fig:matrix}). Section~\ref{sec:scan} shows how to update the suffixes
needed for these tests in groups, taking $O(1)$ amortized time per character of $P$.

\paragraph{Related work.}
The CDAWG was introduced by Blumer et al.~\cite{blumer}. Belazzougui and
Cunial~\cite{bcst,bc} showed how to perform suffix tree operations by using maximal
repeats, and how to count and report pattern occurrences in linear time with $O(e)$
words. Their data structure in~\cite{bcst} also gives random access to $T$ in
$O(\log n)$ time. Takagi et al.~\cite{takagi} represented the edge labels by a grammar.
Inenaga~\cite{sim} simplified this to a data structure of $O(e)$ words on the pointer
machine which reports all occurrences in $O(m\log\sigma+\occ(P))$ time. Cleary et
al.~\cite{cleary} used a separate grammar for the text, and Arimura et al.~\cite{ari}
used an ordering of the paths to compute other indexing structures from the CDAWG.

For matching statistics, Belazzougui et al.~\cite{composite} achieved $O(m\log\log n)$
time with the CDAWG and the run-length encoded BWT, and Belazzougui and Cunial~\cite{bc}
achieved $O(m)$ time with $O(e)$ words. Oliveira and Meidanis~\cite{om} used the
simplified linear-size CDAWG~\cite{sim} to compute matching statistics.
We compute the matching statistics lengths in $O(m)$
time with an index of $O(e\log\sigma)$ bits, even when the CDAWG of the reversed
text has $\Theta(e^2)$ edges.

The FM-index~\cite{fm} counts pattern occurrences by backward search, and Belazzougui and
Navarro~\cite{bn} achieved $O(m)$ time with $O(n\log\sigma)$ bits of space for any $\sigma$.
Among the indexing structures whose sizes are bounded in terms of $r$~\cite{gnp,nt},
OptBWTR~\cite{nt} uses $O(r)$ words of space, and can compute $\occ(P)$ in
$O(m)$ time and report all occurrences in $O(m+\occ(P))$ time for polylogarithmic alphabet sizes. Our data
structure of $O(e\log\sigma)$ bits can determine whether $P$ occurs in $T$ and, if so,
whether it occurs only once. MONI~\cite{moni} uses the BWT runs and thresholds to find match
positions, and Tatarnikov et al.~\cite{kmem} extended it to report, in an online manner, the
maximal substrings of $P$ that occur at least a given number of times in $T$. String
attractors~\cite{kp,np} and the substring complexity $\delta$~\cite{kno,knp} bound the sizes
of several compressors, and Kociumaka et al.~\cite{kno} achieved near-optimal reporting time
in $\delta$-optimal space, and linear-time counting with an extra logarithmic factor. In
Section~\ref{sec:sep}, we follow the information-theoretic approach of~\cite{knp}, while we
consider seven or eight measures at once and only the answers to patterns of a single
length.

\clearpage
\section{Preliminaries}\label{sec:prelim}
\subsection{Strings}
Let $\Sigma$ be an integer alphabet of size $\sigma$. An element of $\Sigma^*$ is called a
string. The length of a string $T$ is denoted by $|T|$. The empty string is denoted by
$\eps$. For $1\le i\le j\le |T|$, let $T[i]$ denote the $i$-th character of $T$, and let
$T[i..j]$ denote the substring of $T$ that begins at position $i$ and ends at position $j$.
For convenience, let $T[i..j]=\eps$ for $i>j$. Let $\rev T$ denote the reversed string of
$T$. Let $X^k$ denote the concatenation of $k\ge0$ copies of a string $X$, and let
$\prod_{i=1}^kX_i=X_1\cdots X_k$ for strings $X_1,\ldots,X_k$. In the rest of this paper,
$T$ denotes the input text. We use two distinct special characters
$\lambda,\term\notin\Sigma$ that represent the left end and the right end of $T$,
respectively, where $\term<\lambda<a$ for each $a\in\Sigma$. Let $n=|T\term|$. We assume
$\Sigma=[1..\sigma]$ with $2\le\sigma\le n$, where some characters of $\Sigma$ may not occur
in $T$. We also use $0,1$ or $\code a,\code b$ to denote two characters of $\Sigma$.

All logarithms are to base two unless otherwise stated. Let $w=\lceil\log(n+1)\rceil$.
We assume the word RAM model with machine word size $\Theta(w)$ and constant-time
word operations including multiplication. Let $P\in\Sigma^m$ be a given pattern with
$1\le m\le n$, where longer patterns can also be handled if positions fit in a word. We read
$P$ one character at a time, except that $P$ is scanned in both directions in
Corollary~\ref{cor:ms}. The text $T$ can be accessed only through the data structure.
All information stored about $T$ and all auxiliary tables are counted in the size of the
data structure. The working space is evaluated separately and excludes the output.
For matching statistics we specify whether the output array can be read during the
computation. Each field width is rounded up to at least one bit.

\subsection{Maximal Repeats and CDAWGs}
For a string $X$, let $\occ(X)$ denote the number of occurrences of $X$ in $T$, where
$\occ(\eps)=n$. Occurrences involving $\lambda$ or $\term$ are counted in $\lambda T\term$. Let
$\Pre(X)$ and $\Post(X)$ denote the sets of the characters preceding and following an occurrence
of $X$, respectively. The elements of $\Pre(X)$ (resp.\ $\Post(X)$) are called the
\emph{left-extensions} (resp.\ \emph{right-extensions}) of $X$. A substring $X$ of $T$ is said
to be \emph{left-maximal} if $|\Pre(X)|\ge2$, and is said to be \emph{right-maximal} if
$|\Post(X)|\ge2$. A substring that is both left-maximal and right-maximal is called a
\emph{maximal repeat} in $T$. Let $\MR$ denote the set of maximal repeats in $T$ including
$\eps$, and let $\mu=|\MR|$. Note that every suffix of a right-maximal substring is
right-maximal, and symmetrically, every prefix of a left-maximal substring is left-maximal.
For example, in $T=\code{aaabaaab}$ of Figure~\ref{fig:cdawg}, $\code{aa}$ is a maximal
repeat, while $\code{aaa}$ is not since both occurrences are followed by $\code b$.

The \emph{suffix tree}~\cite{weiner} of $T\term$ is the trie of the non-empty suffixes of
$T\term$ in which each unary chain is contracted into one edge. Each internal node
represents the right-maximal substring that is spelled out by the path from the root. By
merging all isomorphic edge-labeled subtrees of the suffix tree, we obtain the
\emph{CDAWG}~\cite{blumer} of $T\term$~\cite{ari,bcst}, which is a directed acyclic graph with
one source and one sink, and is denoted by $\CDAWG(T\term)$. Two internal nodes of the suffix
tree are merged iff their substrings have the same set of ending positions in $T$, where those of $\eps$ are
$0,\ldots,|T|$. This is because the paths below a node spell out all the remaining suffixes
of $T\term$, whose lengths determine the ending positions.

The substrings represented by the same non-sink node are suffixes of the longest one, and their
lengths are consecutive since the sets of ending positions are nested along the suffixes. The
longest one is left-maximal, since otherwise it could be extended to the left without losing any
occurrence. On the other hand, no left-maximal substring admits such an extension. Thus, there
is a one-to-one correspondence between the non-sink nodes and the maximal repeats in $\MR$. In
what follows, we identify each non-sink node with the longest string it represents. The
\emph{source} represents $\eps$, and the \emph{sink} represents all non-empty suffixes of
$T\term$. We call the other nodes of the CDAWG \emph{internal nodes}.
For instance, the four paths from the source to node $\code{aaab}$ in
Figure~\ref{fig:cdawg} spell out $\code b,\code{ab},\code{aab},\code{aaab}$, all of which end at
positions $4$ and $8$ in $T$. The two paths from this node to the sink spell out
$\code{aaab}\term$ and $\term$.

Let $e=e(T)$ denote the number of edges of $\CDAWG(T\term)$. Since there is exactly one
out-going edge of node $X\in\MR$ for each character in $\Post(X)$, we have $2\mu\le
e=\sum_{X\in\MR}|\Post(X)|\le(\sigma+1)\mu$. Hence $e=\Theta(\mu)$ for constant-size
alphabets. Also, reversing $T$ preserves $\mu$.
Since the $n$ paths from the source to the sink have distinct non-empty sets of edges, we
have $n\le 2^e-1$ and $w\le e$. On the other hand, the suffix tree of $T\term$ has $n$
leaves and at most $n-1$ internal nodes, and merging its subtrees does not increase the
number of edges. Thus we have $e\le 2n-2$.

\subsection{Two Trees on Maximal Repeats}\label{sec:trees}
Let $A$ and $B$ be the trees on $\MR$ rooted at $\eps$, where the parent of each non-empty
$Y\in\MR$ in $A$ (resp.\ $B$) is the longest proper suffix (resp.\ prefix) of $Y$ in $\MR$.
An edge $(X,Y)$ is labeled by $a$ if $Y=DaX$ in $A$, and by $c$ if $Y=XcZ$ in $B$, where $D$
and $Z$ can be empty. The child of $X$ that is connected by an edge labeled $a$ is called
the \emph{$a$-child} of $X$. Each edge $(X,Y)$ of $A$ is the reverse of the \emph{suffix
link} from $Y$ to $X$. The depth of a node is the number of edges from the root. See
Figure~\ref{fig:trees} for an example. The following lemma characterizes the edge labels.

\begin{figure}[t]
\centering
\begin{tikzpicture}[exdiagram]
\foreach \start/\id in {0/l,7.9/r}{
 \begin{scope}[xshift=\start cm]
 \node[exvertex,minimum width=8mm] (\id0) at (0,0) {$\eps$};
 \node[exvertex,minimum width=8mm] (\id1) at (1.8,0) {$\code a$};
 \node[exfocus] (\id2) at (3.65,0) {$\code{aa}$};
 \node[exfocus] (\id3) at (5.95,0) {$\code{aaab}$};
 \draw[exedge] (\id0)--node[exlabel] {$\code a$}(\id1);
 \draw[exedge] (\id1)--node[exlabel] {$\code a$}(\id2);
 \end{scope}}
\node[exhead] at (3,.77) {(a) Parents in $A$ are suffixes};
\node[exhead] at (10.9,.77) {(b) Parents in $B$ are prefixes};
\draw[exother] (l0.south) .. controls +(.3,-1.02) and +(-.3,-1.02) ..
     node[exlabel] {$\code b$}(l3.south);
\draw[exmain] (r2)--node[exlabel] {$\code a$}(r3);
\node at (10.9,-.95) {$\code{aaab}=\underbrace{\code{aa}}_{X}\,\underbrace{\code a}_{c}\,\underbrace{\code b}_{Z}$};
\end{tikzpicture}
\caption{The two trees on the non-sink nodes of $\CDAWG(T\term)$ in Figure~\ref{fig:cdawg}. In
$A$, the parent of $\code{aaab}$ is $\eps$, and the edge is labeled by the last character $\code
b$. In $B$, the parent is $\code{aa}$, and the edge is labeled by the first character $\code a$
of the CDAWG edge label $\code{ab}$.}
\label{fig:trees}
\end{figure}

\begin{lemma}\label{lem:child}
Let $X\in\MR$ and $a,c\in\Sigma$. Node $X$ has an $a$-child in $A$ iff $aX$ is right-maximal,
and if the $a$-child is $DaX$, then every occurrence of $aX$ is preceded by $D$. Symmetrically,
node $X$ has a $c$-child in $B$ iff $Xc$ is left-maximal, and if the $c$-child is $XcZ$, then
every occurrence of $Xc$ is followed by $Z$. In either tree, the child is unique for each label.
\end{lemma}
\begin{proof}
If $DaX$ is a child of $X$ in $A$, then its suffix $aX$ is right-maximal. Conversely, suppose
that $aX$ is right-maximal. We extend $aX$ to the left as long as all of its occurrences are
preceded by the same character. Since $aX$ occurs at least twice, this character cannot be
$\lambda$. Each step of this extension preserves all the occurrences, and hence the
right-extensions. The first left-maximal substring $DaX$ obtained in this way is the unique
$a$-child of $X$, since any further extension would have $DaX$ as a proper suffix. The proof for
$B$ is symmetric.
\end{proof}

For each $X\in\MR$, we define a matrix $E_X$ with rows $a\in\Sigma\cup\{\lambda\}$ and columns
$c\in\Sigma\cup\{\term\}$, and let $C_X[c]$ denote the sum of column $c$, namely,
\[
 E_X[a,c]=\occ(aXc),\qquad C_X[c]=\sum_a E_X[a,c]=\occ(Xc).
\]
Each occurrence of $X$ contributes to the entry given by its two neighboring characters (see
also Figure~\ref{fig:matrix}). Column $c$ counts the occurrences that take the CDAWG edge
beginning with $c$. By definition, $Xc$ is left-maximal iff column $c$ has at least two positive
entries, and the positive entries in row $a$ give $\Post(aX)$. In what follows, we often
use the numbers of occurrences capped at two, namely, $\capocc(X)=\min\{2,\occ(X)\}$.
For constant-size alphabets, storing $\min\{2,E_X[a,c]\}$ for all the entries of all the
matrices takes $O(e)$ bits.

For larger alphabets, even storing one bit for each non-zero row of each matrix may be
too expensive. Let $\eL=e(\rev T)=\sum_{X\in\MR}|\Pre(X)|$. Consider, for instance,
$T=\prod_{i=1}^k b_i a^k c$, where $a,c,b_1,\ldots,b_k$ are all distinct and $k\ge2$
(see also~\cite{ik}). The maximal repeats are $\eps,a,\ldots,a^{k-1}$ and $a^kc$. Each
$a^j$ with $1\le j<k$ has $k+1$ left-extensions and only two right-extensions. Hence,
we have $e=4k+1$ and $\eL=k^2+2k+2$. We will show how to use the matrices without
explicitly storing all their non-zero rows.

\subsection{Representing Trees and Sets of Integers}\label{sec:primitives}
We number the nodes of each tree in preorder, where the children are visited in the order of
the characters for the edge-labeled trees $A$ and $B$. We represent the trees by balanced
parentheses. For a bitvector, a rank query returns the number of ones in a prefix, and a
select query returns the position of the $i$-th one. These queries, as well as those for the
parent, the $i$-th child, the depth, the ancestor at a given depth (level ancestor), and the
lowest common ancestor of two given nodes, can be supported in constant time with a linear
number of bits and linear construction time~\cite{ns}.

We also use a constant number of dictionaries, each of which stores $O(e)$ integers from
a universe of size $O(e(\sigma+2)^2)$. We can determine whether a given integer belongs
to the set, find its rank if it belongs to the set, and obtain the $i$-th smallest integer,
all in constant time. Note that we do not ask for the rank of an integer that does not
belong to the set. Such a dictionary takes $O(e\log\sigma)$ bits and can be built
deterministically in $O(e\log\sigma)$ time with $O(e)$ words of working space
(Appendix~\ref{app:dict}). A tuple of integers is regarded as an integer by concatenating
its fields in the given order. For instance, by storing all pairs of a node number and
the label of an out-going edge, together with the rank of the child among the children
of the node, we can find the $a$-child of a given node in $A$ or $B$ in constant time.
We emphasize that the full correspondence between $A$ and $B$ is used only in the
construction.

\section{Pattern Matching in \texorpdfstring{$O(e\log\sigma)$}{O(e log sigma)} Bits}\label{sec:scan}
In this section, we present our data structure for pattern matching and prove
the following theorem.

\begin{theorem}\label{thm:membership}
For any text $T$ over an integer alphabet of size $\sigma$, there exists a deterministic data
structure of $O(e\log\sigma)$ bits which, given a pattern $P$ of length $m$, can determine
whether $P$ occurs in $T$ in $O(m)$ time with $O(\min\{m,e\})$ words of working space,
without access to $T$.
\end{theorem}

Since $e\le 2n-2$, the index takes $O(n\log\sigma)$ bits in the worst case.
The ratio between the previous $O(e\log n)$-bit bound and ours is of order
$\log_\sigma n$, which is constant for $\sigma=n^{\Omega(1)}$.
For constant-size alphabets, $e=\Theta(\mu)$ and our index uses only $O(1)$ bits
per maximal repeat on average. A query uses $O(\min\{m,e\}\log n)$ bits of
working space, which gives $O(e\log n)$ bits for $m\ge e$.

\paragraph{Outline of the algorithm.}
Consider again Figure~\ref{fig:cdawg}. The suffixes of the match $\code{aa}$ are
$\eps,\code a,\code{aa}$, which form a path in $A$ (Figure~\ref{fig:trees}).
Reading $\code a$ extends them to $\code a,\code{aa},\code{aaa}$. The first two
again form a path in $A$. The third ends inside an edge, and the next character
$\code b$ is forced. In $B$, the $\code a$-child of $\code{aa}$ is
$\code{aaab}$, which includes this forced character.

We scan $P$ from left to right. For pattern matching alone we can also scan
$P$ from right to left and omit Section~\ref{sec:rows}. We use both scans for
matching statistics (Section~\ref{sec:ms}).

For pattern matching, we can stop as soon as a prefix of $P$ does not occur in $T$.
For matching statistics, we need to continue from the longest suffix that occurs in $T$.
For $1\le j\le m$, let $W_j$ denote the longest suffix of $P[1..j]$
that occurs in $T$, and let $W_0=\eps$. The extension at $j$ is said to \emph{succeed} if
$W_{j-1}P[j]$ occurs in $T$, and to \emph{fail} otherwise. We then continue from $W_j$.

\begin{lemma}\label{lem:scan}
For any text $T$ over an integer alphabet of size $\sigma$, there exists a deterministic data
structure of $O(e\log\sigma)$ bits which, given a pattern $P$ of length $m$, can determine
which extensions succeed in $O(m)$ time with $O(\min\{m,e\})$ words of working space.
The time per character is $O(1)$ amortized, and can be $\Theta(\min\{m,e\})$ in the worst
case for our algorithm, which also computes $\min\{2,\occ(W_j)\}$ for each $j$.
\end{lemma}
\begin{proof}[Proof of Theorem~\ref{thm:membership}]
We apply Lemma~\ref{lem:scan}. As long as the first $j$ extensions succeed, we have
$W_j=P[1..j]$. Thus, if the first failure occurs at position $j$, then $P[1..j]$ does not
occur in $T$, and neither does $P$. If all the extensions succeed, then $W_m=P$ occurs in $T$.
\end{proof}

If $P$ occurs in $T$, then $\capocc(W_m)$ also tells us whether it occurs exactly
once. To prove Lemma~\ref{lem:scan}, we first identify the suffixes of the current
match needed for an update (Sections~\ref{sec:list} and~\ref{sec:failure}).
Updating them individually can take quadratic time. We group them into paths in
$A$ and show when a step in $B$ preserves such a path (Lemma~\ref{lem:preserve}).
At most $3m$ operations on paths, called path transfers, suffice
(Sections~\ref{sec:paths} and~\ref{sec:records}).

Two difficulties arise in implementing these operations. Even for a constant-size
alphabet, an arbitrary correspondence between the two trees takes
$\Theta(\mu\log\mu)$ bits. We store selected correspondences to perform each
transfer in constant time (Lemma~\ref{lem:jump} in Section~\ref{sec:micro}).
For larger alphabets the matrices $E_X$ can have $\Theta(e^2)$ non-zero rows
in total (Section~\ref{sec:trees}). We number the left-extensions so that we can
find the next row number in constant time without storing all the numbers
(Section~\ref{sec:rows}). We bound the total cost in Section~\ref{sec:cost}.
Table~\ref{tab:symbols} summarizes the notation. Figure~\ref{ex:trace} illustrates
the three cases of Lemma~\ref{lem:extend} on the CDAWG of Figure~\ref{fig:cdawg}.

\begin{table}[t]
\centering
\caption{Notation used in Section~\ref{sec:scan}.}\label{tab:symbols}
\smallskip
\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
symbol & meaning & see also\\
\midrule
$\lambda,\term$ & left and right ends of the text & Section~\ref{sec:prelim}\\
$W,\bot$ & current match and its left end & Section~\ref{sec:list}\\
$U,p$ & longest suffix of $W$ in $\MR$ and its predecessor in $W$ & Figure~\ref{fig:matrix}\\
$V$ & last node of the path used for the update & Lemma~\ref{lem:fail}\\
$F_c(X)$ & first branching position at or after a left-maximal $Xc$ & Figure~\ref{fig:transfer}\\
$Z_{X,c}$ & forced continuation from $Xc$ to $F_c(X)$ & Figure~\ref{fig:transfer}\\
$(s,t,c,p')$ & stored endpoints, character, and last predecessor & Figure~\ref{fig:deque}\\
$\beta$ & part of each $Z_{X,c}$ read since the record was created & Section~\ref{sec:records}\\
$\rho_X(a)$ & number of the left-extension $a$ at $X$ & Section~\ref{sec:rows}\\
\bottomrule
\end{tabular*}
\end{table}

\subsection{Left-Maximal Suffixes of the Current Match}\label{sec:list}
Just before reading $P[j]$, let $W=W_{j-1}$ be the current match.
If a proper suffix $X$ of $W$ has a unique left-extension in $T$, it is the
character $a$ preceding $X$ in $W$. Then $\occ(Xc)=\occ(aXc)$ for every $c$, so
$X$ cannot be the longest suffix of $W$ extendible by $c$. We therefore maintain
only the left-maximal suffixes of $W$, in increasing order of length starting with $\eps$.

For each such $X$, its \emph{predecessor} is the character preceding $X$ in $W$,
or $\bot$ if $X=W$. Thus $\bot$ marks the beginning of the match and $\lambda$
that of the text. The list contains $W$ iff $W$ is left-maximal. For instance, for
$T=\code{aaabaaab}$ and $W=\code{aab}$, the list consists only of $(\eps,\code b)$
since $\code b,\code{ab},\code{aab}$ are all preceded only by $\code a$.

Let $U$ be the longest suffix of $W$ in $\MR$, and $p$ its predecessor in $W$.
Since all suffixes of $U$ are right-maximal, the list begins with the path in $A$
from $\eps$ to $U$. Each edge label gives the predecessor of its upper endpoint.
The remaining entries form the \emph{tail}. Each has a unique right-extension.
For $W=\code{aaa}$, the path is $\eps,\code a,\code{aa}$, $p=\code a$, and the tail
consists only of $\code{aaa}$.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[exdiagram]
\node[exhead] at (1.62,.73) {(a) Four occurrences};
\node[exhead] at (6.85,.73) {(b) Extension counts};
\node[exhead] at (12.14,.73) {(c) Two out-going edges};
\node at (.36,.13) {start};
\node at (2.44,.13) {$a\,X\,c$};
\foreach \pos/\lchar/\rchar/\row/\shade in
  {1/\lambda/\code a/1/sea,2/\code a/\code b/2/rust,5/\code b/\code a/3/sea,6/\code a/\code b/4/rust}{
 \node at (.36,{.13-.53*\row}) {$\pos$};
 \node at (1.81,{.13-.53*\row}) {$\lchar$};
 \node[fill=ink!6,inner xsep=3pt,inner ysep=2pt] at (2.44,{.13-.53*\row}) {$\code{aa}$};
 \node[fill=\shade!10,text=\shade,inner sep=2pt] at (3.07,{.13-.53*\row}) {$\rchar$};}
\node at (5.21,.13) {$E_{\code{aa}}$};
\foreach \sym/\col in {\code a/6.32,\code b/7.34,\term/8.36}
 \node at (\col,.13) {$\sym$};
\foreach \sym/\row/\leftnum/\rightnum in {\lambda/1/1/0,\code a/2/0/2,\code b/3/1/0}{
 \node at (5.21,{.13-.53*\row}) {$\sym$};
 \node at (8.36,{.13-.53*\row}) {$0$};
 \node at (6.32,{.13-.53*\row}) {$\leftnum$};
 \node at (7.34,{.13-.53*\row}) {$\rightnum$};}
\draw[ink!70] (4.53,-.14)--(8.87,-.14) (4.53,-1.73)--(8.87,-1.73)
  (5.81,.36)--(5.81,-2.23);
\node at (5.21,-2.03) {$C_{\code{aa}}$};
\node at (8.36,-2.03) {$0$};
\node[fill=sea!10,text=sea,minimum width=8mm,inner sep=2pt] at (6.32,-2.03) {$2$};
\node[fill=rust!10,text=rust,minimum width=8mm,inner sep=2pt] at (7.34,-2.03) {$2$};
\node[exfocus] (x) at (10.32,-.98) {$\code{aa}$};
\node[exfocus] (y) at (14.04,-.98) {$\code{aaab}$};
\draw[exmain] (x.north) .. controls +(.15,.91) and +(-.15,.91) ..
  node[exlabel] {$\code{ab}$} (y.north);
\draw[exother] (x.south) .. controls +(.15,-.91) and +(-.15,-.91) ..
  node[exlabel] {$\code b$} (y.south);
\node[sea] at (12.18,-.60) {$C_X[\code a]=2$};
\node[rust] at (12.18,-1.36) {$C_X[\code b]=2$};
\end{tikzpicture}
\par\smallskip
{\small
\begin{tabular*}{.95\linewidth}{@{\extracolsep{\fill}}ccclc@{}}
\toprule
$W$ & $p$ & tail & rule for $\occ(Wc)$ & $(\occ(W\code a),\occ(W\code b))$ \\
\midrule
$\code{aa}$  & $\bot$    & empty & $C_U[c]$               & $(2,2)$\\
$\code{baa}$ & $\code b$ & empty & $E_U[\code b,c]$       & $(1,0)$\\
$\code{aaa}$ & $\code a$ & $\code{aaa}$ & $\occ(W)$ if $E_U[\code a,c]>0$, else $0$ & $(0,2)$\\
\bottomrule
\end{tabular*}\par}
\caption{The three cases of Lemma~\ref{lem:extend} for $T=\code{aaabaaab}$.
In each row, $U=\code{aa}$ is the longest suffix of $W$ in $\MR$, $p$ is the
character preceding $U$ in $W$ (or $\bot$ if $W=U$), and the tail consists of
the left-maximal suffixes of $W$ longer than $U$. Each occurrence of $X=U$ in
(a) contributes one to $E_U[a,c]$ in (b). The column sums count the occurrences
taking the respective edges in (c).}
\label{fig:matrix}
\end{figure}

Among the three matches in Figure~\ref{fig:matrix}, only $\code{aa}$ ends at node $U$ in
Figure~\ref{fig:cdawg}. The other two matches $\code{baa}$ and $\code{aaa}$ end inside the edges
labeled $\code{aaab}\term$ and $\code{ab}$, respectively. For $W=\code{aa}$, we use all four
occurrences of $U$. For $W=\code{baa}$, we use only row $\code b$ of $E_U$. For $W=\code{aaa}$,
the only positive entry in row $\code a$ gives the forced next character $\code b$.
The following lemma holds.

\begin{lemma}\label{lem:extend}
For any $c\in\Sigma\cup\{\term\}$, we have
\[
 \occ(Wc)=
 \begin{cases}
 C_U[c] & \text{if }p=\bot,\\
 E_U[p,c] & \text{if }p\ne\bot\text{ and the tail is empty},\\
 \occ(W)\,[E_U[p,c]>0] & \text{if the tail is non-empty},
 \end{cases}
\]
where $[Q]$ is one if $Q$ holds and zero otherwise.
\end{lemma}
\begin{proof}
If $p=\bot$, then $W=U$. Otherwise, we begin with $pU$ and extend it to the left in $W$ until it
becomes left-maximal or equal to $W$. Every step is forced, and thus preserves the counts for
all right-extensions. If the tail is empty, then we reach $W$, which proves the second case. If
the tail is non-empty, then we reach its first entry. Since this entry has a unique
right-extension, $pU$ and $W$ have the same unique right-extension, which proves the third case.
\end{proof}

\subsection{Failed Extensions and List Updates}\label{sec:failure}
Let $c=P[j]$. If $C_\eps[c]=0$, then $c$ does not occur in $T$.
We reset the list to $(\eps,\bot)$ and the capped count to two, completing the
update. Otherwise, on success let $V=U$. On failure, no entry in the tail can be
extended with $c$, since its unique right-extension is also that of $W$.

\begin{lemma}\label{lem:fail}
Suppose that $C_\eps[c]>0$ and the extension of $W$ with $c$ fails.
Let $V$ be the deepest node on the path from $\eps$ to $U$ in $A$ such that
$C_V[c]>0$. Then $W_j=Vc$.
\end{lemma}
\begin{proof}
Removing the last character of $W_j$ gives a suffix of $P[1..j-1]$ that occurs in $T$,
hence a suffix of $W$. Since $Vc$ occurs in $T$, it suffices to show that the suffix
of $Wc$ of length $|Vc|+1$ does not occur in $T$. If $V=U$, then $W\ne U$ since the extension
has failed, and thus
$\occ(pUc)=0$ follows from the last two cases of Lemma~\ref{lem:extend}. Otherwise, let $DaV$ be
the child of $V$ on the path to $U$. By Lemma~\ref{lem:child}, every occurrence of $aV$ is
preceded by $D$. Hence we have $\occ(aVc)=\occ(DaVc)=0$ by the choice of $V$.
\end{proof}

For $W=\code{baa}$ in Figure~\ref{fig:matrix}(b), row $\code b$ gives $E_U[\code b,\code a]=1$
and $E_U[\code b,\code b]=0$. Thus, $\code{baaa}$ occurs in $T$ but $\code{baab}$ does not. In
the latter case, $C_U[\code b]=2$ implies $V=U$, and the new match $\code{aab}$ is represented
by node $\code{aaab}$ in Figure~\ref{fig:cdawg}.

For $C_\eps[c]>0$, we proceed as follows. On failure, we discard all entries after
$V$. The new predecessor of $V$ is $\bot$ and the count is $C_V[c]$. On success,
we keep the predecessor of $V$, extend the tail with $c$ and obtain the count by
Lemma~\ref{lem:extend}. This forced extension preserves left-maximality.
In both cases, we cap the count at two. On the path to $V$, we keep only nodes
$X$ for which $Xc$ is left-maximal, appending $c$ to each while preserving its
predecessor. Finally, we prepend $(\eps,c)$. The list is complete since removing
the last character from any non-empty left-maximal suffix of the new match gives
a left-maximal suffix of $W$.

\subsection{Paths Preserved by Right-Extensions}\label{sec:paths}
Updating the entries individually takes $\Theta(k^2)$ time for $T=P=\code a^k$.
We group the entries that reach a \emph{branching position}, where the next
character is not unique. For $c\in\Sigma\cup\{\term\}$, let $\sdom F_c$ consist
of the nodes $X$ of $B$ having a $c$-child. Thus $\sdom F_{\term}=\emptyset$.
For $X\in\sdom F_c$, let $F_c(X)$ be this child and let $Z_{X,c}$ denote the
possibly empty string satisfying $F_c(X)=XcZ_{X,c}$. By Lemma~\ref{lem:child},
$Xc$ is left-maximal and every occurrence of $Xc$ is followed by $Z_{X,c}$.
Since each non-root node of $B$ has a unique parent, $F_c$ is injective.
Figure~\ref{fig:transfer} shows how $Z_{X,c}$ determines which edges $F_c$ preserves.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,
  vtx/.style={draw=sea,fill=sea!5,rounded corners=2pt,minimum width=16mm,minimum height=7mm,inner sep=2pt},
  arr/.style={->,semithick,draw=ink},every node/.style={font=\small}]
\node[anchor=east] at (0,1.8) {Path in $A$};
\node[anchor=east] at (0,0) {Images under $F_{\code a}$};
\foreach \i/\x/\u/\v in {0/1.3/\eps/a,1/4.5/a/aa,2/8.0/aa/aaab}{
  \node[vtx] (a\i) at (\x,1.8) {$\code{\u}$};
  \node[vtx] (b\i) at (\x,0) {$\code{\v}$};}
\draw[arr] (a0)--node[above] {$\code a$}(a1);
\draw[arr] (a1)--node[pos=.77,above] {$\code a$}(a2);
\draw[arr] (b0)--node[above] {$\code a$}(b1);
\draw[->,sea] (a0)--node[right] {$+\code a$}(b0);
\draw[->,sea] (a1)--node[right] {$+\code a$}(b1);
\draw[->,rust,densely dashed] (a2)--node[right] {$+\code{ab}$}(b2);
\draw[rust,thick] (6.15,-.37) -- (6.15,2.15);
\node[fill=white,text=rust,inner sep=3pt] at (6.15,.87) {cut};
\node[sea] at (2.9,-.71) {$Z_{\eps,\code a}=Z_{\code a,\code a}=\eps$};
\node[rust] at (8,-.71) {$Z_{\code{aa},\code a}=\code b$};
\end{tikzpicture}
\caption{Lemma~\ref{lem:preserve} for $T=\code{aaabaaab}$ and $c=\code a$.
Each arrow appends $c$ and the forced continuation $Z_{X,c}$ to $X$, giving
$F_c(X)=XcZ_{X,c}$. The first edge is preserved in $A$. The second is a
\emph{cut} since only $X=\code{aa}$ needs an extra $\code b$ and its image
$\code{aaab}$ is a child of $\eps$.}
\label{fig:transfer}
\end{figure}

\begin{lemma}\label{lem:preserve}
Let $Y=DaX$ be the $a$-child of $X$ in $A$, and suppose that $X,Y\in\sdom F_c$. Then, $Z_{X,c}$ is a
prefix of $Z_{Y,c}$. If $Z_{X,c}=Z_{Y,c}$, then $F_c(Y)$ is the $a$-child of $F_c(X)$ in $A$. If $Z_{X,c}$ is a
proper prefix of $Z_{Y,c}$, then $F_c(X)$ has no $a$-child in $A$.
\end{lemma}
\begin{proof}
Since the ending positions of $Yc$ form a subset of those of $Xc$, every character that
is forced after $Xc$ is also forced after $Yc$. Thus $Z_{X,c}$ is a prefix of $Z_{Y,c}$.
By Lemma~\ref{lem:child}, every occurrence of $aX$ is preceded by $D$, and hence
$aXcZ_{X,c}$ and $YcZ_{X,c}$ have the same right-extensions. If $Z_{X,c}=Z_{Y,c}$, then
$YcZ_{X,c}=F_c(Y)$ is a maximal repeat. Thus the forced left-extension from $aF_c(X)$ ends
at $F_c(Y)$, which shows that $F_c(Y)$ is the $a$-child of $F_c(X)$. Otherwise,
$YcZ_{X,c}$ has a unique right-extension, and thus $aF_c(X)$ is not right-maximal. The claim
now follows from Lemma~\ref{lem:child}.
\end{proof}

An edge in the latter case is called a \emph{cut} for $c$, and we mark its lower endpoint.
On a path in $\sdom F_c$, a cut can be detected by a missing child, and $F_c$ preserves
the edge labels between cuts.

\subsection{Storing the List by Records}\label{sec:records}
A record stores a path \emph{before} an extension to represent the entries
\emph{after} it. In Figure~\ref{fig:deque}, for example, the path
$\eps,\code a,\code{aa}$ represents $\code a,\code{aa},\code{aaa}$.
We store the predecessor $p_\eps$ of $\eps$ separately and the remaining entries
in a deque of records $(s,t,c,p')$. Initially $p_\eps=\bot$ and the deque is empty.
For each record, let $\beta$ denote the string read since its creation. We store
neither $\beta$ nor its length. We maintain the following invariants.

\begin{enumerate}[label=(\roman*)]
\item For each node $X$ on the downward path $s,\ldots,t$ in $A$, the record represents one
entry $Xc\beta$. Every such $X$ belongs to $\sdom F_c$, and $\beta$ is a prefix of every $Z_{X,c}$
on the path.
\item The edge labels of the path give the predecessors of the entries in order, except for the
last entry whose predecessor is $p'$.
\item The entry $\eps$ with $p_\eps$ and the entries of the records in the order of the deque
are exactly the left-maximal suffixes of $W$ in increasing order of length, with their
predecessors in $W$.
\end{enumerate}

The following example shows why $p'$ is needed. Consider $T=\code{aababa}$. For both
$W=\code{aab}$ and $W=\code{bab}$, the only entry in the tail is $\code{ab}$, and the records
$(\code a,\code a,\code b,\code a)$ and $(\code a,\code a,\code b,\code b)$ differ only in $p'$.
After reading $\code a$, this entry becomes the maximal repeat $\code{aba}$, and $p'$ gives the
row of $E_{\code{aba}}$ that is used in the next step. Here, $\code{aabab}$ occurs in $T$ but
$\code{babab}$ does not.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[exdiagram]
\node[anchor=west] at (0,.94) {Stored path in $A$};
\node[anchor=west] at (0,-.04) {Entries after $\code{aaa}$};
\node[anchor=west] at (0,-1.02) {After recovery};
\foreach \name/\x/\v/\s in {i/5.15/\eps/a,j/7.65/\code a/aa,k/10.15/\code{aa}/aaa}{
  \node[exvertex] (\name) at (\x,.94) {$\v$};
  \node[exvertex] (\name e) at (\x,-.04) {$\code{\s}$};
  \draw[exedge,thin] (\name.south)--(\name e.north);}
\draw[exedge](i)--node[exlabel]{$\code a$}(j);
\draw[exedge](j)--node[exlabel]{$\code a$}(k);
\node[anchor=west] at (11.25,.94) {$s=\eps,\ t=\code{aa}$};
\node[anchor=west] at (11.25,-.04) {$c=\code a,\ \beta=\eps$};
\node[exfocus,minimum width=35mm] at (6.4,-1.02) {path to $U=\code{aa}$};
\node[exvertex,fill=rust!6,draw=rust,minimum width=19mm] at (10.15,-1.02) {tail $\code{aaa}$};
\draw[exmain](ie.south)--(5.15,-.71);
\draw[exmain](je.south)--(7.65,-.71);
\draw[exother](ke.south)--(10.15,-.71);
\node[anchor=west] at (11.25,-1.02) {$s=t=\code{aa}$};
\node[anchor=west] at (0,-2.02) {After reading $\code b$};
\node[exfocus,minimum width=19mm] at (10.15,-2.02) {$\code{aaab}$};
\draw[exother] (10.15,-1.32)--(10.15,-1.72);
\node[anchor=west] at (11.25,-2.02) {$\beta=\code b$};
\node at (6.4,-2.02) {tail record unchanged};
\end{tikzpicture}
\caption{Illustration for the record $(\eps,\code{aa},\code a,\bot)$ with $T=\code{aaabaaab}$.
The cut in Figure~\ref{fig:transfer} separates the first two entries from $\code{aaa}$. Together
with the root, they form the path to $\code{aa}$. The remaining record
$(\code{aa},\code{aa},\code a,\bot)$ does not change when $\code{aaa}$ is extended to
$\code{aaab}$.}
\label{fig:deque}
\end{figure}

In Figure~\ref{fig:deque}, $\code a$ and $\code{aa}$ are already right-maximal, while
$\code{aaa}$ still needs $\code b$. In general, an entry $Xc\beta$ has reached a branching
position iff $\beta=Z_{X,c}$. By Lemma~\ref{lem:preserve}, once this fails for an entry, it also
fails for the rest of the record. We next show how to find this point without knowing $\beta$.

\paragraph{Recovering the path.}
Before reading the next character, we recover the path to $U$ in $A$.
Suppose that we have recovered the path up to node $u$, whose predecessor is $p$.
Initially, $u=\eps$ and $p=p_\eps$. We stop if the deque is empty, $p=\bot$, or $u$ has no
$p$-child in $A$. Otherwise, we take the first record $(s,t,c,p')$. By (iii), its first entry
$sc\beta$ is the shortest left-maximal suffix of $W$ longer than $u$, and it ends with $pu$.
By Lemma~\ref{lem:child}, the $p$-child of $u$ is the first left-maximal string obtained by
extending $pu$ to the left, where every step is forced. Hence, the $p$-child coincides with
$sc\beta$. Thus the first entry is right-maximal, which means that $\beta=Z_{s,c}$ and that
$F_c(s)$ is known. Note that it is necessary to check whether the deque is empty. For
$W=\code{aab}$, the $\code b$-child $\code{aaab}$ of $u=\eps$ is longer than $W$.

Let $x$ be the last node before the first cut on the path from $s$ to $t$, or let $x=t$ if there
is no cut. For each node $X$ up to $x$, we have $Z_{X,c}=\beta$, and the entry is $F_c(X)$.
Computing $F_c(x)$ from $s,t,c$ and $F_c(s)$ is called a \emph{path transfer}
(Lemma~\ref{lem:jump}). We update $u$ to $F_c(x)$, and have two cases.
\begin{itemize}
\item If $x=t$, then we remove the first record and repeat with $p=p'$.
\item Otherwise, let $y$ be the child of $x$ on the path to $t$. The new $p$ is the label of
$(x,y)$. We replace $s$ by $y$ and stop. By Lemma~\ref{lem:preserve}, the new $u$ has no
$p$-child.
\end{itemize}
If the deque is empty or $p=\bot$, then there is no further entry. Otherwise, $u$ has no
$p$-child, and thus $pu$ is not right-maximal by Lemma~\ref{lem:child}. Since every further
entry ends with $pu$, it is not right-maximal, either. Thus we have $u=U$, $p$ is its
predecessor, and the remaining deque represents exactly the tail.
For $W=\code{aaa}$ in Figure~\ref{fig:deque}, the first cut is between $\code a$ and
$\code{aa}$, and thus $x=\code a$ and $u=F_{\code a}(x)=\code{aa}$. We stop since $\code{aa}$
has no $\code a$-child in $A$, and only $\code{aaa}$ remains in the tail.

\paragraph{Creating new records.}
Let $d=P[j]$ be the next character. If $C_\eps[d]=0$, we clear the deque, let
$p_\eps=\bot$, reset the capped count to two, and proceed to the next character.
Otherwise, we test the extension by Lemma~\ref{lem:extend}. On success, $V=U$
and the tail records remain unchanged. Only the implicit string $\beta$ of each
such record is extended with the forced character $d$ (Figure~\ref{fig:deque}).
On failure, we discard the tail and obtain $V$ by Lemma~\ref{lem:fail}.

On the path to $V$, we delete each node $X$ for which $Xd$ is not left-maximal. Each maximal
subpath that remains gives one record with $c=d$ and $\beta=\eps$, whose edge labels give the
internal predecessors. If it ends at $V$, then $p'=p$ for a success and $p'=\bot$ for a failure.
Otherwise, $p'$ is the label of the edge to the next deleted node. The new records precede
the tail in root-to-$V$ order. To prepend them one at a time, we process the remaining
subpaths from deepest to shallowest. The new $p_\eps$ is $d$. This implements the
update of Section~\ref{sec:failure}, and thus preserves (iii). The new records satisfy (i)
and (ii). For each entry $Xc\beta$ that remains in the tail, $\beta$ was a proper prefix
of $Z_{X,c}$, and thus the forced extension preserves (i) and (ii), too.
Figure~\ref{ex:trace} shows how the records change in the three cases of Lemma~\ref{lem:extend}.

\paragraph{Number of path transfers.}
Consuming a record leaves its entries in the list. We delete an entry only if its
extension does not survive the update. Let $\ell_j$ be the list length after $j$ characters.
Only $\eps$ is new at step $j$, so we delete $\ell_{j-1}+1-\ell_j$ entries.
Since $\ell_0=1$ and $\ell_m\ge1$, there are $m+1-\ell_m\le m$ deletions in total.
Deleting $k$ nodes from a path leaves at most $k+1$ maximal subpaths, giving at most $2m$
records in total. Each transfer consumes a record or ends the recovery for one character.
Thus there are at most $3m$ path transfers.

\begin{figure}[!htbp]
\small
\begingroup
\newcommand{\tracegraph}[1]{%
\begin{tikzpicture}[x=1cm,y=.91cm,>=Stealth,
 q/.style={draw=ink,fill=white,rounded corners=2pt,minimum height=5mm,
 minimum width=6mm,inner xsep=2pt,font=\small},
 lab/.style={fill=white,inner sep=.75pt,font=\small},
 pale/.style={->,draw=ink!58,thin},
 on/.style={->,draw=sea,very thick},
 pt/.style={fill=rust,draw=white,line width=.65pt,circle,inner sep=0pt,minimum size=6.3pt}]
\node[q] (r) at (0,0) {$\eps$};
\node[q] (a) at (1.28,0) {$\code a$};
\node[q,fill=sea!9,draw=sea] (u) at (2.53,0) {$\code{aa}$};
\node[q] (z) at (4.42,0) {$\code{aaab}$};
\node[q,double,font=\scriptsize] (t) at (6.96,0) {sink};
\draw[pale] (r.north) .. controls +(.33,1.08) and +(-.2,1.08) ..
   node[lab] {$\code b$} (z.north);
\draw[pale] (a.north) .. controls +(.4,.61) and +(-.28,.61) ..
   node[lab] {$\code b$} ([xshift=-2.5mm]z.north);
\draw[pale] (u.south) .. controls +(0,-.56) and +(0,-.56) ..
   node[lab] {$\code b$} (z.south);
\draw[pale] ([xshift=3mm]z.north) .. controls +(.15,.75) and +(-.18,.75) ..
   node[lab] {$\term$} (t.north);
\draw[pale] (r.south) .. controls +(.4,-1.13) and +(-.5,-1.13) ..
   node[lab] {$\term$} (t.south);
\draw[on] (r)--node[lab] {$\code a$}(a);
\draw[on] (a)--node[lab] {$\code a$}(u);
\draw[pale] (u)--(z);
\draw[pale] (z)--(t);
\coordinate (k) at (3.39,0);
\coordinate (l) at (5.58,0);
\ifnum#1=2 \node[pt] at (u.south east) {};\fi
\ifnum#1=3 \draw[sea,very thick](u)--(k);\node[pt] at (k) {};\fi
\ifnum#1=6 \draw[on](u)--(z);\draw[sea,very thick](z)--(l);\node[pt] at (l) {};\fi
\node[lab] at (3.09,0) {$\code a$};
\node[lab] at (3.68,0) {$\code b$};
\node[lab] at (5.24,0) {$\code{aa}$};
\node[lab] at (6.04,0) {$\code{ab}\term$};
\end{tikzpicture}}
\noindent
In all three steps below, $U=\code{aa}$. The highlighted path in $A$ leads to $U$, and the table shows $E_U$.
\par\smallskip
\noindent\begin{minipage}[c]{.49\linewidth}\centering
\begin{tikzpicture}[exdiagram,scale=.88,transform shape]
\node[exvertex] (e) at (0,.2) {$\eps$};
\node[exvertex] (x) at (2.25,.2) {$\code a$};
\node[exfocus] (y) at (4.5,.2) {$\code{aa}$};
\node[exvertex] (z) at (2.25,-.94) {$\code{aaab}$};
\draw[exmain] (e)--node[exlabel]{$\code a$}(x);
\draw[exmain] (x)--node[exlabel]{$\code a$}(y);
\draw[exedge] (e)--node[exlabel]{$\code b$}(z);
\node at (4.5,-.94) {\small tree $A$};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.49\linewidth}\centering\small
$\begin{array}{c|ccc}
 E_{\code{aa}} & \code a & \code b & \term\\ \hline
 \lambda & 1&0&0\\
 \code a & 0&\mathbf{2}&0\\
 \code b & \mathbf{1}&0&0\\ \hline
 C_{\code{aa}} &2&2&0
\end{array}$
\end{minipage}\par\smallskip
\noindent
For each $j$ shown below, the left side gives $W=W_{j-1}$, $p_\eps$ and the only record in the deque
before recovery. The right side shows how we test $d=P[j]$ by Lemma~\ref{lem:extend}. After the
first $\code a$, we have $p_\eps=\code a$ and one record $(\eps,\eps,\code a,\bot)$.

\newcommand{\tracepair}[5]{%
\par\smallskip\noindent{\color{ink!40}\rule{\linewidth}{.4pt}}\par\smallskip
\noindent\begin{minipage}[c]{.49\linewidth}
\centering\small
$j=\number\numexpr#1+1\relax\quad W=\code{#2}\quad d=\code{#3}$\par
\smallskip
\tracegraph{#1}\par
$p_\eps=\code a,\qquad #4$
\end{minipage}\hfill
\begin{minipage}[c]{.49\linewidth}#5\end{minipage}\par}
\tracepair{2}{aa}{a}{(\eps,\code a,\code a,\bot)}{
\textbf{1. Reading a column.} Since $W=U$, we have $p=\bot$. The column sum $C_U[\code
a]=1+0+1=2$ is positive, and thus $\code a$ is accepted. We store the record
$(\eps,\code{aa},\code a,\bot)$ for the three extensions $\code a,\code{aa},\code{aaa}$.}
\tracepair{3}{aaa}{b}{(\eps,\code{aa},\code a,\bot)}{
\textbf{2. Testing a forced character.} Due to the cut in Figure~\ref{fig:transfer},
$\code{aaa}$ remains in the tail, and $p=\code a$. Since only column $\code b$ is positive in
row $\code a$, we accept $\code b$ and keep the current count. The record
$(\code{aa},\code{aa},\code a,\bot)$ of the tail does not change.}
\smallskip
\noindent
We delete all three path entries since $\code b,\code{ab},\code{aab}$ are preceded only by
$\code a$ in $T$. Now $p_\eps=\code b$. The unchanged tail record represents $\code{aaab}$,
which we recover as the $\code b$-child of $\eps$ in $A$. We consume this record without knowing $\beta$.
The next two $\code a$'s give the records $(\eps,\eps,\code a,\code b)$ and
$(\eps,\code a,\code a,\code b)$ in turn.
\tracepair{6}{aaabaa}{a}{(\eps,\code a,\code a,\code b)}{
\textbf{3. Reading one entry.} Now $p=\code b$ and the tail is empty. Since $E_U[\code b,\code
a]=1$, $\code{aaabaaa}$ occurs in $T$. If the last character is $\code b$ instead, then
$E_U[\code b,\code b]=0$ shows that $\code{aaabaab}$ does not occur in $T$, while the column sum
alone would accept both.}
\medskip
\noindent
Only the occurrence of $\code{aa}$ at $T[5..6]$ is preceded by $\code b$. It is followed by $\code a$.
\endgroup
\caption{Matching $P=\code{aaabaaa}$ against $T=\code{aaabaaab}$. The bold CDAWG path spells $W$ and
the dot marks its end. The query accesses neither $T$ nor the edge labels.}
\label{ex:trace}
\end{figure}
\clearpage

\subsection{Constant-Time Path Transfers}\label{sec:micro}
In this subsection, we show how to perform a path transfer in constant time. A na\"ive method
is to follow all the edge labels from $s$ to $x$ beginning at $F_c(s)$. Instead, we store
selected pairs $(z,F_c(z))$, so that only a short path remains on each side after the last such
pair, which can be processed by a table lookup (see also Figure~\ref{fig:sample}).

\begin{lemma}\label{lem:jump}
There exists a data structure of $O(e\log\sigma)$ bits which, given a character $c$, the
endpoints of a downward path $s,\ldots,t$ in $A$ that consists only of nodes in $\sdom F_c$,
and $F_c(s)$, can return the last node $x$ before the first cut on the path, $F_c(x)$, and
the next node of $x$ on the path if any, in $O(1)$ time. If there is no cut, then $x=t$.
\end{lemma}
\begin{proof}
For each $c$, we mark the lower endpoints of the cuts for $c$. Let $(s,t]$ denote the path
from $s$ to $t$ excluding $s$. The first marked node on $(s,t]$ is the next node of $x$, and
its parent is $x$. If there is none, then $x=t$. By Lemma~\ref{lem:preserve}, the paths
$s,\ldots,x$ and $F_c(s),\ldots,F_c(x)$ have the same edge labels. We have to take care of
two points when $\sigma$ is large. First, we cannot afford to use a bitvector of length
$\mu$ for each $c$. Second, a node may have as many as $\sigma$ children.

\paragraph{A tree for all the characters.}
Since the pairs $(c,X)$ with $X\in\sdom F_c$ correspond to the edges of $B$, we have
\[
           \sum_{c\in\Sigma\cup\{\term\}}|\sdom F_c|=\mu-1.
\]
Moreover, the mapping from $(c,X)$ to $F_c(X)$ is a bijection onto $\MR\setminus\{\eps\}$.
For each $c$, we keep only the pairs of balanced parentheses of $A$ for the nodes in $\sdom
F_c$. We concatenate the resulting forests in the order of the characters and add a dummy
root. Let $\dF$ be the tree of $\mu$ nodes obtained in this way.

Let $\pre_A(X)$ denote the preorder number of $X$ in $A$. The preorder of $\dF$
excluding its root is the lexicographic order of $(c,\pre_A(X))$. A dictionary
of Section~\ref{sec:primitives} converts each pair to the corresponding node
$(c,X)$ and vice versa in constant time. If $X\ne\eps$ and its parent in $A$
belongs to $\sdom F_c$, we copy the label of the in-coming edge of $X$ to that of
$(c,X)$. Otherwise, including when $X=\eps$, we use a special label. Thus each
step from $s$ to $t$ in $A$ is preserved on the path from $(c,s)$ to $(c,t)$ in
$\dF$. For each cut for $c$ with lower endpoint $Y$, we mark $(c,Y)$.

\paragraph{Sampling the correspondence.}
Let $b_\Sigma=\lceil\log(\sigma+2)\rceil$ be the number of bits we use per label.
For a sufficiently small constant $\eta>0$, let $q=\lfloor\eta\log(\mu+1)/b_\Sigma\rfloor$.
If $q<2$, then $\log(\mu+1)=O(b_\Sigma)$, and hence we can
store all the images $F_c(X)$ in the preorder of $\dF$ using $O(\mu\log\sigma)$ bits.
Suppose that $q\ge2$. We convert each of $A$ and $\dF$ into a binary tree, where the left
child is the first child and the right child is the next sibling in the original tree. This
preserves the preorder. We keep the original labels at the nodes.

We traverse each binary tree in a bottom-up manner, and combine each node with the
unassigned parts of its child subtrees. Whenever the resulting subtree is of size at least
$q$, we remove it as one component. The remaining nodes, if any, form one more component.
Thus, each component has at most $2q-1$ nodes, and there are at most $1+\mu/q$ components.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[exdiagram,
 part/.style={line width=.6pt,rounded corners=3pt},
 exid/.style={font=\footnotesize\sffamily,inner sep=1pt,text=ink}]
\draw[part,draw=sea!70,fill=sea!5] (-.76,-.57) rectangle (5.22,.96);
\draw[part,draw=rust!70,fill=rust!5] (5.95,.96) -- (14.17,.96) -- (14.17,-.57) --
 (11.85,-.57) -- (11.85,-4.75) -- (3.32,-4.75) -- (3.32,-1.76) -- (5.95,-1.76) -- cycle;
\node[exvertex] (v1) at (0,0) {$\eps$};
\foreach \i/\x/\word in {2/2.26/a,3/4.36/aa,9/6.94/baa,10/9.72/aabaa,11/12.91/baaabaa}
 \node[exvertex] (v\i) at (\x,0) {$\code{\word}$};
\foreach \i/\x/\y/\word in {4/4.36/-3.25/aaa,5/7.24/-2.65/aaaa,6/10.54/-2.65/aaaaa,
 7/7.24/-4.15/baaa,8/10.54/-4.15/aabaaa}
 \node[exvertex] (v\i) at (\x,\y) {$\code{\word}$};
\foreach \i in {1,2,3,5,6,7,8,9,10,11} \node[exid,above=2pt] at (v\i.north) {\i};
\node[exid,above=2pt] at (v4.north west) {4};
\foreach \i/\j/\ch in {1/2/a,2/3/a,3/9/b,9/10/a,10/11/a,4/5/a,5/6/a,4/7/b,7/8/a}
 \draw[exedge] (v\i)--node[exlabel] {$\code{\ch}$}(v\j);
\draw[exedge] (v3.south)--node[exlabel,pos=.30] {$\code a$} (v4.north);
\end{tikzpicture}
\caption{Tree $A$ for the text in Figure~\ref{fig:sample}, numbered in preorder.
For illustration, both figures use the threshold $q=5$ independently of the
asymptotic formula. Since node $9$ is the right child of node $4$ in the binary
tree, nodes $4$--$11$ form one component and nodes $1$--$3$ the other.
Both children of node $3$ in $A$ belong to the first component.}
\label{fig:partition}
\end{figure}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,every node/.style={font=\small},
  box/.style={rounded corners=3pt,thin},
  path/.style={->,draw=ink,semithick},
  vtx/.style={inner sep=2pt,minimum width=14mm,minimum height=5mm}]
\foreach \l/\r/\y/\col in {-.76/3.46/1.42/sea,4.23/11.35/1.42/rust,-.76/3.46/0/sea,4.23/11.35/0/rust}{
 \draw[box,draw=\col!65,fill=\col!6] (\l,\y-.36) rectangle (\r,\y+.36);}
\node[anchor=east] at (-1,1.42) {Path in $\dF$};
\node[anchor=east] at (-1,0) {Image in $A$};
\foreach \i/\x/\u/\v in {0/0/\eps/a,1/2.55/a/aa,2/5.1/aa/aaa,3/7.65/baa/baaa,4/10.35/aabaa/aabaaa}{
 \node[vtx] (s\i) at (\x,1.42) {$\code{\u}$};
 \node[vtx] (f\i) at (\x,0) {$\code{\v}$};}
\foreach \i/\j/\letter in {0/1/a,1/2/a,2/3/b,3/4/a}{
 \draw[path] (s\i)--node[above,inner sep=1pt] {$\code{\letter}$} (s\j);
 \draw[path] (f\i)--node[above,inner sep=1pt] {$\code{\letter}$} (f\j);}
\draw[->,sea,thick] (s0)--node[right,text=sea,inner sep=2pt] {given} (f0);
\draw[->,rust,very thick] (s1)--node[right,text=rust,inner sep=2pt] {sample} (f1);
\node at (0,2.05) {$s$};
\node at (2.55,2.05) {$z$};
\node at (10.35,2.05) {$x$};
\node at (0,-.65) {$F_{\code a}(s)$};
\node at (2.55,-.65) {$F_{\code a}(z)$};
\node at (10.35,-.65) {$F_{\code a}(x)$};
\end{tikzpicture}
\caption{A path transfer for $T=\code b\code a^3\code b\code a^2\code b\code a^3\code b\code a^6$
and $q=5$ (Lemma~\ref{lem:jump}). Above, each node $(\code a,X)$ of $\dF$ on
the path is labeled by $X$. Below are the images in $A$. Boxes show component
boundaries. At the \emph{sample} $z=\code a$ we store $F_{\code a}(z)=\code{aa}$.
We follow the next edge separately since it crosses a boundary, and the remaining
labels $\code b,\code a$ by one table lookup.}
\label{fig:sample}
\end{figure}

In each original tree, mark every node that has at least one child in a different component.
There are at most $\mu/q$ such nodes. Indeed, in the binary tree, the paths from a node to
its children in the original tree form a single path consisting of one left edge followed by
zero or more right edges. These paths are edge-disjoint for distinct parents. Thus, each
marked parent accounts for at least one different edge between components. For each $(c,z)$
in $\dF$, we store $F_c(z)$ if
\[
          (c,z)\ \mbox{is marked in }\dF\qquad\mbox{or}\qquad
          F_c(z)\ \mbox{is marked in }A.
\]
We call each such pair a \emph{sample}. Since the mapping is a bijection, we store at most
$2\mu/q$ images. In Figures~\ref{fig:partition} and~\ref{fig:sample}, the edge from node $3$
to node $4$ in $A$ crosses a boundary. Hence we store $F_{\code a}(\code a)=\code{aa}$.

\paragraph{Table lookup after the last sample.}
Let $(c,z)$ be the last sample on the path from $(c,s)$ to $(c,x)$ in $\dF$, or let $z=s$
with the given $F_c(s)$ if there is none. If $z=x$, then we are done. Otherwise, let $y$ be
the child of $z$ on the path to $x$, obtained by a level ancestor query. We obtain $F_c(y)$
by following the edge with the same label from $F_c(z)$ in $A$. Now the remaining path from
$(c,y)$ to $(c,x)$ in $\dF$ is inside one component, and so is its image in $A$, since
otherwise there would be a later sampled parent.

We encode the binary tree of each component, including the left and right child positions
and the labels of its nodes, padded to $O(qb_\Sigma)$ bits, and number its nodes locally in preorder.
We use a table whose key consists of the encodings of the two components and the local
numbers of $(c,y),(c,x)$ and $F_c(y)$, and whose answer is the local number of $F_c(x)$.
To see that the answer is determined by the key, consider an edge of either remaining
path. Since both endpoints are in the same component, the binary path between them is
also in it. Thus we can read the original edge labels backwards in the first component,
by going up past the preceding siblings to each parent, and follow the labels in the second
component, by visiting the first child and its following siblings. Since each key is of
$O(qb_\Sigma)$ bits, for sufficiently small $\eta$ the table takes
$2^{O(qb_\Sigma)}\mathrm{poly}(q,b_\Sigma)=o(\mu)$ bits and construction time.

\paragraph{Finding the first marked node on a path.}
We mark the cuts and the samples separately in $\dF$. For any fixed set of marked nodes, we
keep only their pairs of balanced parentheses, add a dummy root, and use a bitvector to
identify the retained positions by rank and select queries. For the opening parenthesis of
node $u$, the deepest marked pair that encloses it gives the nearest marked ancestor of $u$,
where $u$ is regarded as an ancestor of itself, and the dummy root represents the case where
there is no marked ancestor. The last retained parenthesis up to this position either opens
this ancestor or closes one of its children. Let $d(u)$ denote the depth of this ancestor in
the restricted tree, where the dummy root is of depth zero. Then, $d(u)$ is the number of
marked nodes on the path from the root to $u$, and the marked nodes on a path $(u,v]$ have
depths $d(u)+1,\ldots,d(v)$. If this range is non-empty, then the first marked node is the
ancestor of the last one at depth $d(u)+1$. Similarly, the last sample is the nearest
sampled ancestor of $(c,x)$ if it is not above $(c,s)$. Each set takes $O(\mu)$ bits, and
the number of sets is constant.

\paragraph{Space for the correspondence.}
A component can occupy several intervals in the global preorder. Since every change of
components crosses an edge between components in the depth-first traversal, there are
$O(1+\mu/q)$ intervals in total. We also use a second numbering of the nodes, which is
given by concatenating the local preorders of the components. Each interval of consecutive
nodes in one component is consecutive in both numberings. We mark the beginnings of the
intervals in both of the numberings by bitvectors, and store the corresponding position and
the component number for each of them, so that the two numberings can be translated into
each other in constant time by rank and select queries. For each component, we store its
first position in the second numbering and its encoding. The samples are also accessed by
their ranks. Thus, besides the dictionaries, the space is
$O(\mu b_\Sigma+(1+\mu/q)\log(\mu+1))=O(\mu\log\sigma)$ bits.
\end{proof}

\subsection{Representing the Matrices}\label{sec:rows}
It remains to show how to obtain the counts in Lemmas~\ref{lem:extend} and~\ref{lem:fail}
in the desired time and space. We store the $e$ pairs $(X,c)$ with $C_X[c]>0$, together
with $\min\{2,C_X[c]\}$, in a dictionary. The difficulty is to determine whether the entry
$E_X[a,c]$ is positive, since there are $\eL$ non-zero rows. Our idea is to number the
left-extensions of $X$ so that the rows with a unique positive entry in column $c$ are
given consecutive numbers. The numbers at $X$ and its $c$-child in $B$ can be different.

For each $X\in\MR$, let $H_X$ be the set of characters $a$ such that row $a$ of $E_X$
has at least two positive entries. For every $c\in\Sigma\cup\{\term\}$, let
\[
             P_{X,c}=\{a\in\Sigma\cup\{\lambda\}:E_X[a,c]>0\}.
\]
If $c\notin\Post(X)$, then $P_{X,c}=\emptyset$. In this case $(X,c)$ is absent
from the dictionary, so we return zero for $C_X[c]$ and for every entry of column $c$.
By Lemma~\ref{lem:child}, $a\in H_X$ iff $X$ has an $a$-child in $A$, and
$P_{X,c}=\Pre(F_c(X))$ if $X\in\sdom F_c$.

\begin{lemma}\label{lem:numbers}
There is a numbering $\rho_X$ of $\Pre(X)$ from $0$ to $|\Pre(X)|-1$ for each $X\in\MR$
with the following property. With a data structure of $O(e\log\sigma)$ bits, given $X$,
$a\in\Pre(X)$, $\rho_X(a)$ and $c\in\Sigma\cup\{\term\}$, we can determine whether
$E_X[a,c]>0$ in constant time. If so, and if
$X\in\sdom F_c$, then we can also obtain $\rho_{F_c(X)}(a)$ in constant time without
knowing the node number of $F_c(X)$. In both cases, $\rho_X(a)$ is unnecessary if $a\in H_X$.
\end{lemma}
\begin{proof}
Suppose that $X$ has an $a$-child $Y$ in $A$. Then, the positive entries of row $a$ of
$E_X$ are in the columns for $\Post(Y)$, since every step from $aX$ to $Y$ is a forced
left-extension. Since every non-root node of $A$ is a child exactly once, we have
\begin{equation}\label{eq:cells}
 \sum_{X\in\MR}\sum_{c\in\Post(X)}|P_{X,c}\cap H_X|
       =\sum_{Y\in\MR\setminus\{\eps\}}|\Post(Y)|=e-|\Post(\eps)|.
\end{equation}
Thus we can store all the triples $(X,a,c)$ with $a\in P_{X,c}\cap H_X$, together with
$\rho_{F_c(X)}(a)$ if defined.

We number the left-extensions in a bottom-up manner in $B$. For each node $X$, the sets
$P_{X,c}\setminus H_X$ for different $c$ are disjoint, since each row in them has only one
positive entry. We assign consecutive intervals to these sets in the order of $c$, and give
the remaining numbers to the characters in $H_X$. For each $c\in\Post(X)$, let $[l,l+s)$ be the
interval for $P_{X,c}\setminus H_X$, where $s=|P_{X,c}\setminus H_X|$. We store $l$ and $s$
with the column sum. Then, for $a\notin H_X$, $E_X[a,c]>0$ holds iff $\rho_X(a)$ belongs to
this interval.

If $X$ has no $c$-child in $B$, then $s\le 1$. Otherwise, let $Y=F_c(X)$ and let
$J=\{\rho_Y(a):a\in P_{X,c}\setminus H_X\}$. We choose a bijection $f$ from $[0,s)$ onto $J$
such that $f(i)=i$ for every $i\in[0,s)\cap J$. Namely, we match the elements of
$[0,s)\setminus J$ and of $J\setminus[0,s)$ in increasing order. We give the number $l+i$ at
$X$ to the character numbered $f(i)$ at $Y$. Hence, we only have to store $f(i)$ for those
$i$ with $f(i)\ne i$. The number of such $i$ is at most
\[
          |\Pre(Y)|-s=|P_{X,c}\cap H_X|.
\]
By~\eqref{eq:cells}, there are only $O(e)$ of them in total. We store them in a dictionary
with keys $(X,c,i)$. Each number takes $O(\log\sigma)$ bits, and the claim follows.
\end{proof}

For instance, let $T=\code{bbabbb}$, $X=\code b$, and $Y=F_{\code b}(X)=\code{bb}$. At $X$,
we have $H_X=\{\code b\}$, and rows $\lambda$ and $\code a$ have their only positive entries
in column $\code b$. Suppose that $\rho_Y$ gives the order $\code b,\lambda,\code a$. Then
$s=2$ and $J=\{1,2\}$. We have $f(1)=1$ and store only $f(0)=2$. Thus, when $\code{ab}$ is
extended to $\code{abb}$, the predecessor $\code a$ remains the same, but its number changes
from $0$ to $2$.

\paragraph{Obtaining the number of the predecessor.}
We store $\rho_\eps(a)$ for all $a\in\Pre(\eps)$ in a dictionary. While recovering the path
in Section~\ref{sec:records}, we maintain $\rho_u(p)$ whenever $p\ne\bot$. For each record
$(s,t,c,p')$ with $p'\ne\bot$, we store one more integer
\[
                          \rho_{F_c(t)}(p').
\]
We omit this integer in the figures. The last entry $tc\beta$ may not yet have reached
$F_c(t)$. However, the right-extensions
up to $F_c(t)$ are forced, and hence the left-extensions do not change. Thus, we can keep
the same integer as long as the record remains in the tail, even when $s$ changes.

When we remove the first record in the recovery, we obtain the number of its last
predecessor from the record itself. If we stop at a cut $(x,y)$, then the new predecessor
$p$ is the label of $(x,y)$ in $A$. Hence $p\in H_x$. Also $E_x[p,c]>0$ since $yc$ occurs in
$T$. Thus, the triple $(x,p,c)$ gives $\rho_{F_c(x)}(p)$.

It remains to show how to obtain the integer for a new record $(s,t,d,p')$. If $t=V$,
then either $p'=\bot$, or the extension succeeded and we have just obtained $\rho_t(p')$
in the recovery. If $t\ne V$, then $p'$ is the label of the edge from $t$ to the next deleted
node, and hence $p'\in H_t$. In either case with $p'\ne\bot$, we have $E_t[p',d]>0$,
since $p'td$ occurs in the new match. Thus Lemma~\ref{lem:numbers} gives the required
integer. The predecessor of $\eps$ is now $d$, whose number is stored at the root.

\subsection{Correctness and Complexity}\label{sec:cost}
\begin{proof}[Proof of Lemma~\ref{lem:scan}]
The correctness follows by induction from the three invariants in Section~\ref{sec:records}
and Lemmas~\ref{lem:extend} and~\ref{lem:fail}. We show that each update can be performed
in the desired time. Let $d$ be the next character. If $C_\eps[d]=0$, we reset
the list and the capped count and finish this update. Suppose that $C_\eps[d]>0$.
For $p=\bot$, we use $\min\{2,C_U[d]\}$. Otherwise, we test whether $E_U[p,d]>0$
by Lemma~\ref{lem:numbers}. If $U$ has a $p$-child $Y$ in $A$, then $E_U[p,d]=C_Y[d]$
by Lemma~\ref{lem:child}. If there is no such child, then all the occurrences of $pU$ and
hence those of $W$ are followed by the same character. Thus a successful extension in
this case preserves the count. This implements Lemma~\ref{lem:extend} in constant time.

On failure, we go up from $U$ in $A$ to the first node $V$ with $C_V[d]>0$. Each node passed
before reaching $V$ is deleted by this update. Thus, the total number of upward steps
is at most $m$. On success we have $V=U$.

We mark the nodes of $\dF$ whose in-coming edges have the special label of
Section~\ref{sec:micro}. These marks identify the beginnings of the subpaths for new records.
Let $v$ be the deepest node of the remaining path, where initially $v=V$. If $v\notin\sdom
F_d$, then we delete $v$ and proceed to its parent. Otherwise, the nearest marked ancestor
of $(d,v)$ in $\dF$ gives the first node $s$ of the maximal remaining subpath ending at $v$.
This is because each parent step up to this mark is also a parent step in $A$. We prepend
the corresponding record and proceed to the parent of $s$. We stop as soon as the root is
deleted or included in a record.

Thus an update with $k$ deletions takes $O(k+1)$ time apart from the recovery. Since
there are at most $m$ deletions and at most $3m$ path transfers (Section~\ref{sec:records}),
each of which takes constant time (Lemma~\ref{lem:jump}), the total time is $O(m)$,
even if the discarded records are charged individually.

For two consecutive entries in the list, the longer one specifies one of at least two
left-extensions of the shorter one, and thus the numbers of occurrences are strictly
decreasing in the list. Extending each non-empty entry to the right until it reaches a
branching position preserves its number of occurrences and gives a maximal repeat, where
such a position exists since the entry occurs at least twice. These numbers are all different,
and so are the maximal repeats. Therefore, the list has at most $\mu$ entries and also at
most $m+1$ entries, which proves the claimed working space. By
Lemmas~\ref{lem:jump} and~\ref{lem:numbers}, the data structure takes $O(e\log\sigma)$ bits in total.

Each step visits $O(1)$ records or nodes per entry of the list. For $T=P=\code a^k\code b$
with $k\ge2$, reading the last $\code b$ deletes all the $k$ entries on the path
$\eps,\ldots,\code a^{k-1}$, since each $\code a^i\code b$ occurs only once in $T$.
Here, we have $e=2k+1$ and $m=k+1$, which proves the claimed worst case.
\end{proof}

\section{Space Bounds for Pattern Matching}\label{sec:sep}
We first prove the $\Omega(e\log\sigma)$-bit worst-case lower bound for any
index for the decision version of pattern matching (Section~\ref{sec:lower}).
We then compare bounds on worst-case index space in bits with unrestricted query
time. The two lower bounds use the same counting argument. Texts that give
different answers to some pattern must have distinct encodings. The difference
is which texts a space bound must cover.

For the first lower bound, the texts all have the same number of CDAWG edges.
For the comparison in Table~\ref{tab:intro-comparison}, we fix a text $T$ and
construct many texts of the same length whose eight measures are no larger
than those of $T$ (Sections~\ref{sec:budget}--\ref{sec:eight}). We encode a
permutation in the lengths of runs of zeros. Pattern matching queries recover
the order of the runs, so the index must distinguish all the permutations.

We also study how the bounds change when we omit the smallest grammar size $g$
(Sections~\ref{sec:dropg} and~\ref{sec:seven}) or restrict the patterns to one
short length (Section~\ref{sec:short}). Table~\ref{tab:budget} in
Section~\ref{sec:binary} summarizes the results for binary texts.

\subsection{Texts Requiring \texorpdfstring{$\Omega(e\log\sigma)$}{Omega(e log sigma)} Bits}\label{sec:lower}
The following theorem holds for all data structures, including those that are not based on
the CDAWG. We emphasize that it is not a lower bound for every text. For instance, the text
$0^{n-1}$ can be encoded in $O(\log n)$ bits, while it has $e=2n-2$ (see also
Section~\ref{sec:binary}). Even reporting is possible for this text with the indexes
of $O(r)$ words~\cite{nt} and $O(\delta\log n)$ words~\cite{kno,knp}, which use
$O(\log n)$ and $O(\log^2 n)$ bits, respectively.

\begin{theorem}\label{thm:info}
For every sufficiently large $n$ and all integers $2\le\sigma\le n$ and
$\lceil\log n\rceil\le E\le n$, there exist an integer $e^*=\Theta(E)$ and a
family $\good\subseteq\Sigma^{n-1}$ with $e(T)=e^*$ for every $T\in\good$.
Let $m_0=1+\lceil\log_\sigma(E/2)\rceil$. For each fixed $m$ with $m_0\le m\le n-1$,
any index that answers pattern matching queries of length $m$ correctly for all
$T\in\good$ without access to $T$ uses $\Omega(e^*\log\sigma)$ bits for at least
one $T\in\good$, regardless of the query time.
If $\sigma\le\min\{E,n-1\}$, then every $T\in\good$ contains all $\sigma$ characters.
\end{theorem}

For a string $X$, let $\Sub_i(X)$ denote the set of substrings of length $i$ in $X$. Note
that $\Sub_m(X)$ determines $\Sub_i(X)$ for all $1\le i\le m\le |X|$, since every shorter
substring is contained in one of length $m$. Our idea is to choose a string of length
$\Theta(E)$ which can be recovered from its short substrings with little additional
information, and to pad the text to length $n-1$. The padding must add only $O(\log n)$
edges regardless of its length. We define $\im$ on binary strings by concatenating the
images
\begin{equation}\label{eq:code}
       \im(0)=\code{0010001010100},\qquad \im(1)=\code{1010001000001},
\end{equation}
which we also use in Section~\ref{sec:family}. For $j\ge0$, let $Y_j=\im^j(1)$, where
$\im^j$ denotes the $j$-fold iteration of $\im$. Since $\im(1)$ begins with $1$, each $Y_j$
is a prefix of $Y_{j+1}$. Let $R_L$ denote the length-$L$ prefix of the resulting infinite
string.

\begin{lemma}\label{lem:pad}
For any $L\ge1$, the string $R_L$ begins with $1$, does not contain $11$, and has
$O(\log(L+1))$ maximal repeats. Also, $|\Sub_i(R_L)|=O(i)$ for any $i\ge1$. For any
$j\ge1$, the string $Y_j$ ends with $1$ and does not contain $0^6$, and each maximal
repeat of length at least $26$ in $Y_j$ is $\im(x)$ for a maximal repeat $x$ in $Y_{j-1}$.
\end{lemma}
\begin{proof}
Each block $\im(a)$ begins and ends with $a$, and does not contain $11$. Thus the strings $Y_j$
begin and end in $1$ and do not contain $11$, even across blocks. There
are at most five consecutive zeros within a block and at most four across a
boundary. The marker $\code{10001}$ begins
exactly at the third position of each complete block. This is because, for each of the four
pairs $\im(a)\im(b)$, the marker begins in the first $13$ positions only at the third one. Every
substring of length at least $26$ contains a complete block, and thus the marker determines its
alignment modulo $13$.

Suppose that such a substring begins strictly inside a block. Then, the last bit of the block is
contained in the substring, and it determines the block and hence the preceding character.
Therefore, every left-maximal substring of this length begins at a block boundary.
Symmetrically, every right-maximal substring of this length in $Y_j$ ends at a block boundary.
Thus, a maximal repeat of length at least $26$ in $Y_j$ is $\im(x)$ for some string $x$ in
$Y_{j-1}$. Every occurrence of $x$ gives an occurrence of $\im(x)$, and the converse follows
from the alignment. Since the first and last bits of the adjacent blocks preserve the left- and
right-extensions, $x$ is also a maximal repeat. Since there are only a constant number of
shorter strings per level, $Y_j$ has $O(j+1)$ maximal repeats.

If we cut $Y_j$ at length $L$, then only the suffixes of $R_L$ obtain a new right-extension.
Hence, only the left-maximal suffixes of $R_L$ can become new maximal repeats. Let $H(L)$ denote
the number of these left-maximal suffixes. Each of them of length at least $26$ begins at a
block boundary. We complete the last block if necessary. Since the first bit of this block is
contained in $R_L$ and determines the missing part, all the occurrences have the same completion
in $\im(R_{\lceil L/13\rceil})$. Inverting the blocks preserves their left-extensions, including
the left end of the string, and distinct beginning blocks give distinct left-maximal suffixes of
$R_{\lceil L/13\rceil}$. Thus we have $H(L)\le H(\lceil L/13\rceil)+26$ for $L\ge26$.
Since the shortest $Y_j$ that contains $R_L$ has $j=O(\log(L+1))$, the number of maximal
repeats in $R_L$ is $O(\log(L+1))$.

Finally, let $h$ be the smallest non-negative integer such that $13^h\ge i$. Each substring
of length $i$ in the infinite string is determined by its beginning position in a block
$\im^h(a)$ and the two consecutive blocks $\im^h(a)\im^h(b)$ containing it. Thus, we have
$|\Sub_i(R_L)|\le4\cdot13^h=O(i)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:info}]
Let $D=\lfloor E/64\rfloor$ and $k=m_0-1$. We first consider the case where $\sigma>D$.
Let $h=\min\{\sigma,E,n-1\}-2=\Theta(E)$. Choose $h$ distinct characters other than
$0,1$, arrange them in any order to obtain a string $Q$, and let $T=QR_{n-1-h}$.
There are $\sigma^{\Omega(E)}$ choices for $Q$, since each of the first $\lfloor h/2\rfloor$
characters can be chosen in at least $(\sigma-2)/2$ ways. The substrings of length two
consisting of characters other than $0,1$ give the adjacent pairs in $Q$, and thus determine
$Q$. All non-empty repeats occur only in the padding. Replacing the left end of the padding
by the last character of $Q$ preserves all its maximal repeats and their right-extensions.
Only the source gains edges, and hence $e(T)=h+e(R_{n-1-h})=\Theta(E)$.

Suppose that $2\le\sigma\le D$. Let $Q$ be a fixed string consisting of all the characters
other than $0,1$, each occurring once. Choose $V$ uniformly at random from $\Sigma^D$ and let
\[
                 U=QV1^D,\qquad T=UR_L,\qquad L=n-1-|U|.
\]
Here $|U|\le3D$, $L\ge n/2$, $k=O(\log E)=o(D)$, and $\sigma^k\ge E/2$.
By Lemma~\ref{lem:pad}, the probability that $V$ and $R_L$ have a common substring
of length $2k$ is at most
\[
              \frac{D\,|\Sub_{2k}(R_L)|}{\sigma^{2k}}=O(k/E).
\]
Suppose that they have no such substring. Then, no substring of length $2k+1$ beginning
in $U$ occurs inside $R_L$. Indeed, a substring beginning in $Q$ starts with a character
other than $0,1$. One beginning in $V$ either starts with $2k$ characters of $V$ or
contains $11$. One beginning in $1^D$ also contains $11$ since $R_L$ begins with $1$.

\paragraph{The number of edges.}
For the upper bound, we have to count the right-extensions of the maximal repeats,
since $\sigma$ can be large. Let $l=2k+1$. We truncate all the non-empty suffixes of
$T\term$ at length $l$ and take the compact trie of the resulting distinct strings. There
are at most $|U|+|\Sub_l(R_L)|+l$ leaves, including those for strings ending with $\term$.
Each maximal repeat of length less than $l$ is a branching node of this trie with all its
out-going edges. Thus, these maximal repeats contribute $O(D+k)$ edges in total.

If a maximal repeat of length at least $l$ occurs inside $R_L$, then all its occurrences
are inside $R_L$. It remains a maximal repeat when we replace the preceding character at
the boundary by the left end of the padding. By Lemma~\ref{lem:pad}, these maximal repeats
contribute $O(\log n)$ edges, since each has at most three right-extensions. All the other
maximal repeats of length at least $l$ are branching nodes with their full out-degrees in the
compact trie of the suffixes of $T\term$ that begin in $U$, which has $O(D)$ edges.
On the other hand, each $1^i$ with $1\le i<D$ is a maximal repeat, as can be seen from
the two ends of the run containing $1^D$. Thus $e(T)=\Omega(D)$ and
$e(T)=O(D+\log n)=O(E)$.

\paragraph{Recovering the string.}
For $1\le i\le D-k$, mark position $i$ of $V$ if $V[i..i+k-1]$ has another occurrence
in $T$. For any other given beginning position in $QV$, the probability of equality is
$\sigma^{-k}$ even if the two occurrences overlap. Indeed, fix all the characters outside
$V[i..i+k-1]$. If the other position is to the right, then all the $k$ characters are
uniquely determined from right to left. The other case is symmetric. There are only $O(k)$
different substrings of length $k$ beginning in $1^D R_L$ by Lemma~\ref{lem:pad}. Thus,
the expected number of marked positions is at most
\[
             \frac{D(2D+O(k))}{\sigma^k}\le (1/16+o(1))D.
\]
By Markov's inequality, at least half of the $\sigma^D$ strings $V$ have at most $D/4$
marked positions and have no common substring of length $2k$ with $R_L$, for sufficiently
large $E$.

Suppose that we are given $\Sub_{k+1}(T)$ and the first $k$ characters of $V$. If
$V[i..i+k-1]$ is followed by only one character in $\Sub_{k+1}(T)$, then we obtain
$V[i+k]$ for free. Otherwise, we are given this character. Since the latter case occurs
only at a marked position, we can recover $V$ with at most $k+\lfloor D/4\rfloor$
additional characters, including the first $k$ characters. By padding this additional string
to the same length for all choices, we see that the number of distinct sets
$\Sub_{k+1}(T)$ is at least
$\sigma^D/(2\sigma^{k+\lfloor D/4\rfloor})=\sigma^{\Omega(E)}$.

Thus in either case we have $\sigma^{\Omega(E)}$ distinct sets $\Sub_{m_0}(T)$,
since $m_0\ge2$ and $\Sub_{m_0}(T)$ determines $\Sub_2(T)$. We choose one text
for each distinct set. Among them,
$\sigma^{\Omega(E)}/O(E)=2^{\Omega(E\log\sigma)}$ texts have the same number $e^*$
of edges. Let $\good$ denote the set of these texts. For every $m$ with $m_0\le m\le n-1$,
the vectors of the answers to all patterns of length $m$ are pairwise distinct for the texts
in $\good$. Since the query algorithm can access only the data structure and the pattern,
these texts must have distinct encodings. Therefore, at least one of them requires
$\Omega(e^*\log\sigma)$ bits, even if $n,\sigma,e^*,m$ are given for free.
\end{proof}

For $\sigma=2$, we have $m_0=\lceil\log E\rceil$. More generally, the answers to all
patterns of length $m$ fit in $\sigma^m$ bits. For instance, when $E=\sigma^d$ for a fixed
positive integer $d$ and $\sigma$ grows, length $d$ cannot give the above lower bound,
while length $d+1$ suffices.

\subsection{Eight Measures and Space Bounds}\label{sec:budget}
We first recall the eight measures for a string $T$ over $\Sigma$ (see
also~\cite{nav}). Let $r$ denote the number of runs in the BWT of $T\term$, where
a run is a maximal block of equal characters. The BWT lists the characters preceding
the non-empty suffixes of $T\term$ in lexicographic order of the suffixes, where we
regard $\term$ as preceding $T\term$. The other measures are for $T$ without $\term$.
\begin{itemize}
\item $z$ is the number of phrases in the greedy LZ77 factorization. At each step we
take the longest prefix of the remaining string that has an earlier occurrence,
called its source. If there is no such non-empty prefix, we take the next character.
A phrase may overlap with its source. We denote the number of phrases by $\noov$
when such overlaps are disallowed.
\item $b$ is the minimum number of phrases in a bidirectional macro scheme. Each
phrase is a character or a copy of a substring beginning earlier or later in $T$.
Following the copies from any position must eventually lead to an explicit character.
\item $\gamma$ is the size of the smallest string attractor, namely the minimum number of
positions such that every non-empty substring has an occurrence containing one of them.
\item The substring complexity is $\delta=\max_{i\ge1}|\Sub_i(T)|/i$, where
$\Sub_i(T)$ is the set of distinct substrings of $T$ of length $i$.
\item $g$ is the minimum total length of the right-hand sides of a straight-line
grammar generating only $T$. Its run-length version $\rl$ also allows a rule
generating a power of a variable. Such a \emph{power rule} has constant size
regardless of the exponent.
\end{itemize}
Let $\vect(T)=(r,z,b,\gamma,\delta,\rl,g,\noov)$. The following relations hold for
any string~\cite{kp,knp,nav} (see also~\cite{bwt}).
\begin{equation}\label{eq:measures}
 \delta\le\gamma\le b\le z\le\noov\le g,\qquad b=O(r),\qquad
 z=O(\rl),\qquad \rl\le g.
\end{equation}
Since $g=O(e)$~\cite{bcst} and $r\le e$~\cite{composite} for any text, all the eight
measures are $O(e)$.

\paragraph{Monotone space bounds.}
Let $\mathbf v$ be a vector of measures, such as $\vect$. We call $F$ a
\emph{space bound for pattern matching in terms of $\mathbf v$} if it satisfies
the following two conditions.
\begin{enumerate}[label=(\roman*)]
\item $F$ depends only on $n$, $\sigma$ and the values of the measures in $\mathbf v$,
and is non-decreasing in each measure.
\item There is an index that, for every $X\in\Sigma^{n-1}$, uses at most
$F(n,\sigma,\mathbf v(X))$ bits and determines whether a given pattern occurs
in $X$ without access to $X$.
\end{enumerate}
The restriction in (i) applies only to the bound. The index may use any property of
$X$. We count the bits in its encoding of $X$, without rounding up to whole
words. The query algorithm knows $n$ and $\sigma$ and may use unrestricted time.
For queries of a single length $m\le n-1$, both the index and $F$ may depend on $m$.
We suppress this argument of $F$ and keep $m$ fixed over all texts being compared.

For a given text $T$, conditions (i) and (ii) imply that $F(n,\sigma,\mathbf v(T))$
bits must suffice for every text in
\[
       \cN_{\mathbf v}(T)=\{X\in\Sigma^{n-1}:\mathbf v(X)\le\mathbf v(T)\},
\]
where the inequality is componentwise. If two texts have different sets of
substrings of length $m$, some query of length $m$ distinguishes them.
Since fewer than $2^{s+1}$ bit strings have length at most $s$, we have
\begin{equation}\label{eq:answers}
        F(n,\sigma,\mathbf v(T))\ge\log|\{\Sub_m(X):X\in\cN_{\mathbf v}(T)\}|-1.
\end{equation}
The index for $T$ itself may use far fewer bits. The text requiring the most space
in $\cN_{\mathbf v}(T)$ may differ from $T$.

Below, the \emph{smallest space bound} in terms of $\mathbf v$ refers to these
monotone bounds. We say that it is $\Theta(B)$ bits for $T$ if every such bound
evaluated at $\mathbf v(T)$ is $\Omega(B)$ and some such bound is $O(B)$.

\paragraph{Space bounds in terms of $e$.}
Consider first the case where the only measure is $e$. For an integer $s$, the value
$F(n,\sigma,s)$ must suffice for every $X\in\Sigma^{n-1}$ with $e(X)\le s$.
For sufficiently large $n$, let $C\log n\le s\le 2n-2$ for a sufficiently large
constant $C$. For patterns of a single length $m$ with $1\le m\le n-1$, the smallest
such bound satisfies
\begin{equation}\label{eq:ebound}
          F(n,\sigma,s)=\Theta(s\log\sigma)\ \mbox{bits}
          \qquad\mbox{if}\qquad 2\sigma^{m-1}\ge s.
\end{equation}
The upper bound follows from Theorem~\ref{thm:membership} even with $O(m)$ query time.
For the lower bound, let $K\ge1$ be an absolute constant such that $e^*\le KE$ in
Theorem~\ref{thm:info}. Taking $E=\lfloor s/(2K)\rfloor$, we have
$\lceil\log n\rceil\le E\le n$ and $e^*=\Theta(s)$ with $e^*\le s$. Since
$E/2\le\sigma^{m-1}$, the length $m_0$ in Theorem~\ref{thm:info} is at most $m$.
Thus, $F(n,\sigma,s)\ge F(n,\sigma,e^*)=\Omega(s\log\sigma)$ by monotonicity.
We will use~\eqref{eq:ebound} with $s=e(T)$ to compare the bounds for the same $T$ and $m$.

\paragraph{Comparing two factors.}
Let $e=e(T)$, and let $\alpha\ge1$ and $\beta>0$. Suppose that each of the eight
measures for $T$ is at most $e/\alpha$, and that every space bound $F$ in terms
of them satisfies $F(n,\sigma,\vect(T))\ge\beta e\log\sigma$. For any string $X$, we
can encode a smallest grammar
in $O(g(X)\log(g(X)+\sigma))$ bits by numbering the variables and the characters, and
marking the boundaries of the rules. Since we can expand the grammar at query time, this
gives a space bound in terms of the eight measures. It follows from $g(T)\le e/\alpha$ that
\[
    \beta e\log\sigma=O\left(\frac{e}{\alpha}\log(e+\sigma)\right),
\]
and hence
\begin{equation}\label{eq:product}
    \alpha\beta=O\left(\frac{\log(e+\sigma)}{\log\sigma}\right)
               =O(1+\log_\sigma e).
\end{equation}
In particular, if $\sigma\ge e^c$ for a constant $c>0$ and $g=o(e)$, then the grammar
takes only $o(e\log\sigma)$ bits. For $\sigma=e^{o(1)}$, the smaller of $\alpha$
and $\beta$ is $O(\sqrt{\log_\sigma e})$ by~\eqref{eq:product}.
We next show that both factors can attain this order.

\subsection{A Family of Strings}\label{sec:family}
We use the following family of strings for the lower bounds below. As in
Section~\ref{sec:lower}, let $Y_j=\im^j(1)$ for $\im$ of~\eqref{eq:code}, and let $Q$
be a fixed string consisting of all the characters of $\Sigma$ other than $0,1$, each
occurring once. Thus $Q=\eps$ for $\sigma=2$.

\begin{samepage}
\begin{lemma}\label{lem:family}
For a sufficiently large integer $t$ and any integers $2\le\sigma\le t$, $1\le j\le t$
and $5t\le H\le t^2$, let
\begin{equation}\label{eq:family}
          T=QY_j S,\qquad S=1\left(\prod_{a=t+1}^{2t}0^a1\right)0^H.
\end{equation}
Then, $T$ contains all the characters of $\Sigma$, $n=13^j+\Theta(t^2)$ and
$e(T)=\Theta(H)$, and all the eight measures for $T$ are $\Theta(t)$.
\end{lemma}
\end{samepage}

The prefix $Q$ ensures that every character occurs in $T$. As in
Section~\ref{sec:lower}, $Y_j$ controls $n$. The first $t$ runs of zeros in $S$ control
the eight measures, and the last run controls $e$.

\begin{proof}
We first consider the case where $\sigma=2$.
The length is obtained by summing up the lengths of the runs. By Lemma~\ref{lem:pad},
$Y_j$ ends with $1$ and contains neither $11$ nor $0^6$. Thus, $11$ occurs in $T$ only at
the boundary of $Y_j$ and $S$, and every substring across this boundary occurs only once.
Also, every substring of length $12$ in $S$ contains at most one $1$, and thus contains
$0^6$. Therefore, if a substring of length at least $12$ occurs at least twice in $T$, then
all of its occurrences are inside $Y_j$ or all of them are inside $S$.

\paragraph{The number of edges.}
Each maximal repeat of length at least $12$ that occurs in $Y_j$ is also a maximal repeat
in $Y_j$ alone, where the right end of $Y_j$ replaces the first $1$ of $S$. By
Lemma~\ref{lem:pad}, there are only $O(j)$ of them. In $S$, any substring with at least
two $1$'s occurs only once, since the runs of zeros between two $1$'s have distinct lengths.
Consider a substring $0^a1\,0^b$ of length at least $12$. It occurs at each $1$ for which
the pair of the numbers of zeros immediately before and after it is componentwise at least
$(a,b)$. These pairs form a suffix of the sequence
\[
                  (0,t+1),(t+1,t+2),\ldots,(2t-1,2t),(2t,H).
\]
If the first pair of this suffix is not $(a,b)$ itself, then all the occurrences are preceded
by $0$, or all of them are followed by $0$. Thus, at most $t+1$ substrings of this form are
maximal repeats. Finally, every $0^a$ with $1\le a<H$ is a maximal repeat, since its first
and last occurrences in the last run have different preceding and following characters.
By adding $\eps$ and a constant number of shorter strings, we have $H\le\mu\le H+O(t+j)$,
and thus $e(T)=\Theta(H)$.

\paragraph{The eight measures.}
For each run boundary in the BWT of $T\term$, the longest common prefix of the two adjacent
suffixes is a maximal repeat, and each maximal repeat is obtained from at most two
boundaries. There are only $O(t)$ maximal repeats other than $0^a$ with $2t<a<H$. These
$0^a$ occur only in the last run of zeros, where only the first position is not preceded by
$0$. Hence, every run boundary for them is adjacent to the suffix that begins at this
position, and there are at most two such boundaries. Thus we have $r=O(t)$. We can generate
$\im^i(0)$ and $\im^i(1)$ from $\im^{i-1}(0)$ and $\im^{i-1}(1)$ by two rules of constant
size, $0,\ldots,0^{2t}$ by successive extensions, and $0^H$ by $O(\log H)$ further rules of
constant size. Thus we have $g=O(j+t+\log H)=O(t)$.

It now suffices to show $\delta=\Omega(t)$ by~\eqref{eq:measures}. Consider the substrings
of length $5t$ that begin inside the first $t-1$ runs of zeros in $S$, which do not exceed
the end of $T$ since $H\ge5t$. Each of them contains the next two $1$'s, since their
relative positions are at most $4t+1$. The distance between these $1$'s determines the run,
and the position of the first one determines the beginning position in the run. Hence, these
$\Omega(t^2)$ substrings are all distinct, and we have $\delta\ge |\Sub_{5t}(T)|/(5t)=\Omega(t)$.

\paragraph{Prepending $Q$.}
For any non-empty binary string $Z$, we have $e(QZ)=e(Z)+|Q|$. Indeed, no repeat
contains a character of $Q$, and replacing the left end of $Z$ by the last character of
a non-empty $Q$ preserves left-maximality. Thus only the source gains edges. Also,
$\delta(QZ)\ge\delta(Z)$ and $g(QZ)\le g(Z)+O(|Q|+1)$. In the BWT, the old suffixes
keep their order, we insert $|Q|$ new suffixes and change at most one preceding character.
Hence $r(QZ)\le r(Z)+O(|Q|+1)$. Applying these observations to $Z=Y_j S$ completes the
proof by~\eqref{eq:measures}, since $|Q|=\sigma-2\le t$.
\end{proof}

\subsection{Lower Bound in Terms of the Eight Measures}\label{sec:eight}
For $H=\omega(t)$ in Lemma~\ref{lem:family}, all eight measures are smaller than
$e$ by a factor of $\Theta(H/t)$. Since $\sigma\le t$ and $g=\Theta(t)$, the grammar
encoding gives an $O(t\log t)$-bit bound. We will show that every monotone bound
in terms of the eight measures is $\Omega(t\log t)$ when evaluated at $\vect(T)$.
To balance the two factors of Section~\ref{sec:budget}, we choose $H$ so that, up to rounding,
\[
                    \frac{H}{t}=\frac{t\log t}{H\log\sigma},
                    \qquad\mbox{or equivalently,}\qquad H=t\sqrt{\log_\sigma t}.
\]

\begin{samepage}
\begin{theorem}\label{thm:measures}
Let $\sigma=\sigma(t)\ge2$ be such that $\sigma=t^{o(1)}$ as $t$ tends to infinity.
There exists a family of strings $T$ over $\Sigma$, each containing all the $\sigma$
characters, with $e=e(T)=\Theta(t\sqrt{\log_\sigma t})$ such that
\begin{enumerate}[label=(\roman*)]
\item Each of the eight measures for $T$ is $\Theta(e/\sqrt{\log_\sigma e})=o(e)$.
\item Every monotone space bound $F$ for pattern matching in terms of the eight
measures satisfies
\[
 F(n,\sigma,\vect(T))=\Omega(e\log\sigma\cdot\sqrt{\log_\sigma e})
                     =\omega(e\log\sigma).
\]
\end{enumerate}
This lower bound is tight. It holds even with unrestricted query time and for
any single pattern length $m$ with $w\le m\le n-1$, where $n=|T|+1$ and
$w=\lceil\log(n+1)\rceil=\Theta(t)$.
\end{theorem}
\end{samepage}

\begin{proof}
For a sufficiently large constant $C$, let $q=\lfloor t/C\rfloor$ and
$H=\lceil t\sqrt{\log_\sigma t}\rceil$. Since $\log_\sigma t$ tends to infinity,
we have $5t\le H\le t^2$ for sufficiently large $t$. We take the string $T$ of
Lemma~\ref{lem:family} with $j=q$. Then, $w=q\log 13+O(1)\ge 2q+3$ and
$e=\Theta(H)$. Since $\log e=\Theta(\log t)$, we have
\begin{equation}\label{eq:balance}
       t=\Theta\left(\frac{e}{\sqrt{\log_\sigma e}}\right),\qquad
       t\log t=\Theta\left(e\log\sigma\cdot\sqrt{\log_\sigma e}\right).
\end{equation}
The first equality and Lemma~\ref{lem:family} give (i).

For (ii), we need many strings in $\cN_{\vect}(T)$ with different answers to patterns
of length $m$. We encode a permutation in the lengths of runs of zeros, so that short
substrings reveal all its adjacent pairs (see also Figure~\ref{fig:budget}). For each
permutation $\pi=(\pi_1,\ldots,\pi_q)$ of $\{1,\ldots,q\}$, choose the length $f$
of the last run of zeros so that the following string has length $n-1$.
\[
                 X_\pi=Q\,1\,0^{\pi_1}1\,0^{\pi_2}1\cdots0^{\pi_q}1\,0^f.
\]
This is possible since $q^2+\sigma=o(n)$.
For $1\le a,a'\le q$, the string $1\,0^a1\,0^{a'}1$ occurs in $X_\pi$ iff $a$
immediately precedes $a'$ in $\pi$, since $Q$ contains neither $0$ nor $1$ and the last
run of zeros is not followed by $1$. This string has length at most $2q+3\le w$.
Thus, $\Sub_m(X_\pi)$ determines $\pi$ for any $m$ with $w\le m\le n-1$.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small]
\node[anchor=east] at (.75,1.08) {$T$};
\foreach \x/\z/\n/\col in {1/3.25/{$Y_j$}/ink,3.25/10.7/{$1\,0^{t+1}1\,0^{t+2}1\,\cdots\,0^{2t}1$}/sea,10.7/13.1/{$0^H$}/rust}{
 \draw[draw=\col,fill=\col!7] (\x,.73) rectangle (\z,1.43);
 \node[text=\col] at ({(\x+\z)/2},1.08) {\n};}
\node[anchor=east] at (.75,-.02) {$X_\pi$};
\node[anchor=west] at (1,-.02) {$1\,\textcolor{sea}{\code{000}}\,1\,\textcolor{sea}{\code0}\,1\,\textcolor{sea}{\code{0000}}\,1\,\textcolor{sea}{\code{00}}\,1\,0^f$};
\foreach \x/\v in {7.9/3,9.45/1,11/4,12.55/2}
 \node[exvertex] (x\v) at (\x,-.02) {$\v$};
\foreach \a/\b in {3/1,1/4,4/2}
 \draw[exedge] (x\a)--(x\b);
\end{tikzpicture}
\caption{Illustration for Lemma~\ref{lem:family} and the proof of Theorem~\ref{thm:measures}.
We omit the common prefix $Q$ in both rows. The upper row shows $T$, where the only occurrence of $11$ is at the boundary
of $Y_j$ and $S$. The lower row shows the string $X_\pi$ for $\pi=(3,1,4,2)$, where the
three substrings $1\,0^a1\,0^{a'}1$ give the arrows on the right.
For example, $\code{1000101}$ occurs since $3$ immediately precedes $1$, whereas
$\code{10010001}$ does not occur since $2$ does not immediately precede $3$.}
\label{fig:budget}
\end{figure}

We now show that $X_\pi\in\cN_{\vect}(T)$. The BWT of $X_\pi\term$ contains only
$q+1$ ones, the $\sigma-2$ characters of $Q$ and one $\term$ besides the zeros. Hence
$r(X_\pi)=O(q+\sigma)$. We can generate $0,\ldots,0^q$ by successive extensions, and
$0^f$ by $O(\log f)=O(w)$ further rules of constant size according to the binary
representation of $f$. Including $Q$ and the rule for $X_\pi$, we have
$g(X_\pi)=O(q+w+\sigma)=O(q)$, since $\sigma=t^{o(1)}$. By~\eqref{eq:measures}, all
the eight measures for $X_\pi$ are $O(q)$, while those for $T$ are $\Omega(t)$.
Thus, $X_\pi\in\cN_{\vect}(T)$ for sufficiently large $C$. By~\eqref{eq:answers}
and~\eqref{eq:balance}, we obtain a lower bound of
\[
      \log(q!)-1=\Theta(t\log t)=\Theta(e\log\sigma\cdot\sqrt{\log_\sigma e})
      \ \mbox{bits}.
\]
The encoding of a smallest grammar in Section~\ref{sec:budget} takes
$O(g(T)\log(g(T)+\sigma))=O(t\log t)$ bits for $T$, which proves tightness.
\end{proof}

The lower bound in (ii) comes from the $q!$ strings $X_\pi$. Their last run of
zeros contributes $f-1$ maximal repeats, so $e(X_\pi)=\Theta(n)$.
A bound in terms of $e$ can therefore allow much more space for $X_\pi$ than for
$T$. In contrast, $F(n,\sigma,\vect(T))$ must suffice for every $X_\pi$.

For example, when $\sigma=2$, the particular text $T$ in~\eqref{eq:family}
can be recovered from $t,j,H$ alone. Consider an encoding with a one-bit flag
followed by self-delimiting codes for these three integers for texts of this
form, and the other flag followed by the text itself otherwise. With unrestricted
query time we can decode the text before answering a query. The encoding of $T$
has length $O(\log t)$ bits, although every monotone bound in terms of the eight
measures is $\Omega(t\log t)$ bits at $\vect(T)$.

Since $\log e=\Theta(\log t)$, the condition $\sigma=t^{o(1)}$ is equivalent to
$\sigma=e^{o(1)}$ for this family. We can take $\alpha=\beta=\Theta(\sqrt{\log_\sigma e})$
in~\eqref{eq:product}, and hence their product is best possible up to a constant factor.
For the same $T$ and $m$, the smallest space bound in terms of $e$ is
$\Theta(e\log\sigma)$ bits by~\eqref{eq:ebound}. Indeed, $e=\omega(w)$, and
$2\sigma^{m-1}\ge 2^w>n>e$ for sufficiently large $t$.

We can also obtain (i) and (ii) with $n$ polynomial in $e$.

\begin{samepage}
\begin{corollary}\label{cor:shorter}
For any constant $c\ge2$ and the same range of $\sigma$ as in Theorem~\ref{thm:measures},
there exists a family of strings $T$ containing all the characters of $\Sigma$ with
$n=|T|+1=\Theta(e^c)$ such that (i) and (ii) of Theorem~\ref{thm:measures} hold.
The lower bound in (ii) is tight even for patterns of a single length $m$ with
$e/\sqrt{\log_\sigma e}\le m\le n-1$ and unrestricted query time.
\end{corollary}
\end{samepage}

\begin{proof}
In the proof of Theorem~\ref{thm:measures}, we use $j=\lceil\log_{13}(H^c)\rceil$
instead of $j=q$. Then $n=\Theta(H^c)=\Theta(e^c)$ and $w=O(\log t)$. Since
$q^2=o(n)$ and $\sigma=o(q)$, the strings $X_\pi$ are still defined, and the bounds
on their measures still hold. Since $e\ge 2H$ and $\log e=\Theta(\log t)$, we have
$2q+3\le e/\sqrt{\log_\sigma e}$ for sufficiently large $C$ and $t$. Thus, the patterns
of each such length $m$ can distinguish all the permutations. Since $w=O(\log t)$
and $m=\Omega(t)$, the bound of~\eqref{eq:ebound} also applies to $s=e$.
\end{proof}

\subsection{Space Bounds without \texorpdfstring{$g$}{g}}\label{sec:dropg}
The upper bound in Theorem~\ref{thm:measures} uses only $g$. We now exclude $g$ and let
\[
                     \vect'(T)=(r,z,b,\gamma,\delta,\rl,\noov)
\]
denote the vector of the remaining seven measures. We first give an upper bound in
terms of $r$ for patterns of a single length $m$. Given an upper bound on the
pattern length, Ferrada et al.~\cite{fghp} index the parts of the text close to
LZ77 phrase boundaries (see also~\cite{gp}). Here we keep only the characters
close to a string attractor of size $O(r)$ and show how to recover the substrings
thus obtained without storing their positions in the text.

\begin{lemma}\label{lem:fixed}
For any string $X\in\Sigma^{n-1}$ and any $1\le m\le n-1$, we can encode $\Sub_m(X)$
in $O(r(X)\log(m\sigma))$ bits.
\end{lemma}
\begin{proof}
Let $r=r(X)$. By~\eqref{eq:measures}, there is a string attractor of size $O(r)$ for $X$.
Let $I$ consist of the positions in $X$ at distance at most $m-1$ from some
position in the attractor. Then $I$ consists of $O(r)$ maximal intervals of
consecutive positions, and $s=|I|=O(rm)$.
Every substring of $X$ of length $m$ has an occurrence containing a position in
the attractor. This occurrence is contained in one of the intervals.

Let $p_1,\ldots,p_s$ be the positions in $I$ in lexicographic order of the suffixes
of $X\term$ beginning at these positions. Using a character $\star\notin\Sigma\cup\{\term\}$,
we define two strings $L$ and $R$ of length $s$ by
\[
 L[i]=\begin{cases}
 X[p_i-1] & \mbox{if }p_i-1\in I,\\
 \star & \mbox{otherwise},
 \end{cases}
 \qquad
 R[i]=\begin{cases}
 X[p_i] & \mbox{if }p_i+1\notin I,\\
 \star & \mbox{otherwise}.
 \end{cases}
\]
Thus, $L$ gives the preceding character within each interval, and $R$ gives the
last character of each interval. We store only $L$ and $R$.

We list the indices $i$ with $L[i]\ne\star$ in increasing order of the pairs
$(L[i],i)$, and the indices $j$ with $R[j]=\star$ in increasing order of $j$.
Pairing the two lists in order gives $p_j=p_i-1$ for every pair $(i,j)$. Indeed, the suffix
beginning at $p_i-1$ is obtained by prepending $L[i]$ to the suffix beginning at
$p_i$. Thus, the first list gives the suffixes beginning at the positions $p_i-1$
in lexicographic order. These positions are exactly the positions in $I$ other
than the last one of each interval. Hence the second list gives the same suffixes
in the same order.

For each $i$ with $R[i]\ne\star$, we start with $R[i]$. While $L[i]\ne\star$, we
read $L[i]$ and replace $i$ by its paired index $j$. This gives the substring in
one interval from right to left. Taking the union of $\Sub_m(Y)$ over all the
strings $Y$ recovered in this way gives $\Sub_m(X)$.

The string $L$ is obtained from a subsequence of the BWT of $X\term$ by replacing
one character per interval by $\star$. Taking a subsequence cannot increase the
number of runs, and each replacement adds at most two runs. Also, $R$ has only
$O(r)$ characters other than $\star$. Thus, both strings have $O(r)$ runs.
We store the character and the length of each run. Let $\ell_1,\ldots,\ell_u$ be
the run lengths in either string. We can encode each length $\ell_i$ in
$O(\log(1+\ell_i))$ bits by a self-delimiting code. For the analysis, we append
zeros to the list of lengths so that $u=\Theta(r)$. By concavity of the logarithm
and $s=O(rm)$, we have
\[
       \sum_{i=1}^u\log(1+\ell_i)
           \le u\log(1+s/u)=O(r\log(m+1)).
\]
Including the characters and the numbers of runs, the total space is
$O(r\log(m\sigma))$ bits.
\end{proof}

For instance, let $X=\code{abababbab}$ and $m=2$, where $\code a<\code b$.
The positions $2,6,8$ form a string attractor of $X$, giving the intervals $[1,3]$
and $[5,9]$. We have
\[
\begin{array}{c|cccccccc}
i    & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8\\ \hline
p_i  & 8 & 1 & 3 & 5 & 9 & 7 & 2 & 6\\
L[i] & \code b & \star & \code b & \star & \code a & \code b & \code a & \code a\\
R[i] & \star & \star & \code a & \star & \code b & \star & \star & \star
\end{array}
\]
The two lists are $5,7,8,1,3,6$ and $1,2,4,6,7,8$. Starting at $3$ and $5$,
we follow $3,7,2$ and $5,1,6,8,4$, respectively, and recover $\code{aba}$ and
$\code{abbab}$ from right to left. Concatenating them would introduce $\code{aa}$,
which does not occur in $X$.

We now return to the strings of Theorem~\ref{thm:measures}. Since we will also
change the length $H$ of the last run of zeros in Section~\ref{sec:seven}, we
leave $H$ arbitrary in the range of Lemma~\ref{lem:family}.

\begin{theorem}\label{thm:dropg}
Let $\sigma=\sigma(t)\ge2$ satisfy $\sigma=o(t)$, and let $q=\lfloor t/C\rfloor$
for a sufficiently large constant $C$. Let $T$ be the string of
Lemma~\ref{lem:family} with $j=q$ and $5t\le H\le t^2$, and let
$n=|T|+1$ and $w=\lceil\log(n+1)\rceil$.
For each fixed $m$ with $w\le m\le n-1$, the smallest monotone space bound
in terms of the seven measures $\vect'$ evaluated at $\vect'(T)$ is $\Theta(w\log m)$
bits for pattern matching with unrestricted query time.
\end{theorem}

\begin{proof}
Since $n=13^q+\Theta(t^2)$ by Lemma~\ref{lem:family}, we have $w=q\log 13+O(1)=\Theta(t)$ for any such $H$.
Also, $\sigma=o(q)$.

\paragraph{Lower bound for $w\le m<w^2$.}
We use the strings $X_\pi$ in the proof of Theorem~\ref{thm:measures}, adjusting
the length $f$ of the last run of zeros so that $|X_\pi|=|T|$. We still have
$q^2+\sigma=o(n)$ and $2q+3\le w$, and thus $\Sub_m(X_\pi)$ determines $\pi$.
As before, $r(X_\pi)=O(q+\sigma)$ and $g(X_\pi)=O(q+w+\sigma)$. Hence, all eight
measures for $X_\pi$ are $O(q)$, while those for $T$ are $\Omega(t)$ by
Lemma~\ref{lem:family}. For sufficiently large $C$ we have
$X_\pi\in\cN_{\vect}(T)\subseteq\cN_{\vect'}(T)$. Thus, we obtain a lower bound of
$\log(q!)-1=\Theta(w\log w)=\Theta(w\log m)$ bits.

\paragraph{Lower bound for $w^2\le m\le n-1$.}
We now choose the lengths of the runs of zeros from a larger set. We arrange them
in increasing order so that each run can be used as a source for the next one in
the LZ77 factorization without overlaps. Let $K=\min\{m-2,\lfloor\sqrt n\rfloor\}$.
For each choice of $1\le a_1<\cdots<a_q\le K$, choose $f$ so that the string
\[
              X=Q\,1\,0^{a_1}1\,0^{a_2}1\cdots0^{a_q}1\,0^f
\]
has length $n-1$. Since $|Q|+q(K+1)=o(n)$, we have $f>K$
for large $t$. As before, $r(X)=O(q+\sigma)$.
By using one power rule for each run of zeros and spelling out $Q$, we have
$\rl(X)=O(q+\sigma)$. For $\noov$, consider the following factorization of $X$.
Each character of $Q$ and each $1$ is a single phrase. The first run of zeros begins
with a single $0$, and each of the other runs begins with a copy of the previous run.
We then repeatedly copy the prefix of the current run covered so far, shortening the
last copy if necessary. With $a_0=1$ and
$a_{q+1}=f$, there are at most
\[
    |Q|+2(q+1)+\sum_{i=1}^{q+1}\left\lceil\log\frac{a_i}{a_{i-1}}\right\rceil
    \le |Q|+3(q+1)+\log f=O(q)
\]
phrases, and hence $\noov(X)=O(q)$ since the greedy factorization is optimal~\cite{nav}.
By~\eqref{eq:measures}, all the seven measures for $X$ are $O(q)$, and hence
$X\in\cN_{\vect'}(T)$ holds for sufficiently large $C$.

For $1\le a\le K$, the string $1\,0^a1$ is of length at most $m$, and it occurs in $X$
iff $a\in\{a_1,\ldots,a_q\}$. Thus, $\Sub_m(X)$ determines this set. There are
$\binom Kq\ge(K/q)^q$ such sets. Since $m\ge w^2$ and $w\ge 2q+3$, we have
$q\le\sqrt K$ for large $t$. Also, $\log K=\Theta(\log m)$ since $m<n$.
Thus,~\eqref{eq:answers} gives a lower bound of $\Omega(q\log K)=\Omega(w\log m)$ bits.

\paragraph{Upper bound.}
Since $r(T)=\Theta(t)=\Theta(w)$ and $\sigma=o(w)$, Lemma~\ref{lem:fixed} gives
a space bound of $O(w\log m)$ bits for $w\le m\le n-1$. Here we use the fact that
$r$ is one of the seven measures and the query time is unrestricted.
\end{proof}

For the strings $T$ of Theorem~\ref{thm:measures}, we have
$w=\Theta(e/\sqrt{\log_\sigma e})$ by~\eqref{eq:balance}. Thus, for $m=w$, the
bound of Theorem~\ref{thm:dropg} is $\Theta(e\log\sigma\cdot\sqrt{\log_\sigma e})$
bits, the same as with $g$. On the other hand, if $n^\eta\le m\le n-1$ for any fixed
constant $0<\eta<1$, then $\log m=\Theta(w)$ and the bound increases to
$\Theta(w^2)=\Theta(e^2/\log_\sigma e)$ bits. Below, we use
$m=n^{\Omega(1)}$ for this range of pattern lengths.

\subsection{The Largest Common Factor without \texorpdfstring{$g$}{g}}\label{sec:seven}
Let $e=e(T)$, and let $\alpha\ge1$ and $\beta>0$. Suppose that each of the seven
measures for $T$ is at most $e/\alpha$, and that every space bound $F$ in terms
of them satisfies $F(n,\sigma,\vect'(T))\ge\beta e\log\sigma$.
In the proof of~\eqref{eq:product} we used
$g(T)\le e/\alpha$. Here we use $\noov(T)\le e/\alpha$.

Consider the LZ77 factorization without overlaps of any $X\in\Sigma^{n-1}$.
We encode each phrase by a character or by the beginning position and the length of
its source, with one bit to distinguish the two cases. Since we can recover $X$ at query time, this gives a space bound of
$O(\noov(X)\log n)$ bits. Also, the first phrase consists of one character, and each
subsequent phrase is at most as long as the prefix preceding it. Thus,
$n-1\le 2^{\noov(X)-1}$ and hence $\log n\le\noov(X)$. It follows that
\[
    \beta e\log\sigma=O(\noov(T)\log n)
                    =O(\noov(T)^2)
                    =O\left(\frac{e^2}{\alpha^2}\right).
\]
Therefore, we have
\begin{equation}\label{eq:seven}
    \alpha^2\beta=O\left(\frac{e}{\log\sigma}\right),\qquad
    \min\{\alpha,\beta\}=O\left(\sqrt[3]{\frac{e}{\log\sigma}}\right).
\end{equation}

We show that both factors can attain the latter bound. Consider the strings of
Theorem~\ref{thm:dropg} for $m=n^{\Omega(1)}$. The seven measures are all
$\Theta(t)$, and the smallest space bound in terms of them is $\Theta(t^2)$ bits.
These bounds hold for any $5t\le H\le t^2$, while $e=\Theta(H)$. Hence, the two factors are
$\Theta(H/t)$ and $\Theta(t^2/(H\log\sigma))$, respectively. To make them equal
up to constant factors, we choose $H$ so that, up to rounding,
\[
                 \frac{H}{t}=\frac{t^2}{H\log\sigma},
                 \qquad\mbox{or equivalently,}\qquad
                 H=t\sqrt{\frac{t}{\log\sigma}}.
\]

\begin{samepage}
\begin{theorem}\label{thm:seven}
Let $\sigma=\sigma(t)\ge2$ be such that $\sigma=o(t)$ as $t$ tends to infinity.
There exists a family of strings $T$ over $\Sigma$, each containing all the $\sigma$
characters, with $n=|T|+1$ and $e=e(T)=\Theta(t\sqrt{t/\log\sigma})$ such that
\begin{enumerate}[label=(\roman*)]
\item Each of the seven measures in $\vect'(T)$ is $\Theta(t)$.
\item For patterns of any single length $m=n^{\Omega(1)}$ with $m\le n-1$ and
unrestricted query time, the smallest monotone space bound in terms of the seven
measures, evaluated at $\vect'(T)$, is $\Theta(t^2)$ bits.
\end{enumerate}
Thus, we can take $\alpha=\beta=\Theta(\sqrt[3]{e/\log\sigma})$ in~\eqref{eq:seven}.
\end{theorem}
\end{samepage}

\begin{proof}
We take the string $T$ of Theorem~\ref{thm:dropg} with
$H=\lceil t\sqrt{t/\log\sigma}\rceil$. Since $1\le\log\sigma\le\log t$ for large $t$,
we have $5t\le H\le t^2$. Lemma~\ref{lem:family} gives (i) and $e=\Theta(H)$.
Since $w=\Theta(t)$ and $\log m=\Theta(w)$, Theorem~\ref{thm:dropg} gives (ii).
Finally, $e^2\log\sigma=\Theta(t^3)$, and hence
\[
          \frac{e}{t}=\Theta\left(\frac{t^2}{e\log\sigma}\right)
                     =\Theta\left(\sqrt[3]{\frac{e}{\log\sigma}}\right).
          \qedhere
\]
\end{proof}

For the same $T$ and $m$, the smallest space bound in terms of $e$ is
$\Theta(e\log\sigma)$ bits by~\eqref{eq:ebound}, since $w=o(e)$ and
$e<n<2^w\le 2\sigma^{m-1}$ for large $t$.
Including $g$ changes the comparison. The strings $X_\pi$ in the first part of the proof of
Theorem~\ref{thm:dropg} belong to $\cN_{\vect}(T)$ and give different answers for
every $m\ge w$ up to $n-1$. Since $g(T)=\Theta(t)$, the permutation lower bound and
the grammar upper bound give a tight bound of $\Theta(t\log t)$ bits in terms of the
eight measures. Thus, for these texts,
\[
                  t\log t=o(e\log\sigma),\qquad e\log\sigma=o(t^2).
\]
In particular, for constant-size alphabets, the seven measures are all
$\Theta(e^{2/3})$. The smallest space bound in terms of the seven measures is
$\Theta(e^{4/3})$ bits, while with $g$ it is only $\Theta(e^{2/3}\log e)$ bits.

The alphabet in Theorem~\ref{thm:seven} can also be polynomial in $e$. For instance,
taking $\sigma=\lfloor\sqrt t\rfloor$ gives $\sigma=e^{1/3+o(1)}$.

\subsection{Patterns of Length \texorpdfstring{$\Theta(\log_\sigma e)$}{Theta(log base sigma of e)}}\label{sec:short}
The patterns in Theorem~\ref{thm:measures} and Corollary~\ref{cor:shorter} are much
longer than $\log_\sigma e$. We now consider the shortest patterns for which the eight
measures can still give a lower bound of $\omega(e\log\sigma)$ bits. The answers to
all patterns of a single length $m$ fit in $\sigma^m$ bits. Thus, for
$m\le\log_\sigma(e\log\sigma)$, even this table takes only $O(e\log\sigma)$ bits.

Let us first see how the length $m$ affects the two factors $\alpha$ and $\beta$ of
Section~\ref{sec:budget}. Consider either the eight or the seven measures. Since
$r(T)\le e/\alpha$ in both cases, Lemma~\ref{lem:fixed} gives
\[
     \beta e\log\sigma=O\left(\frac{e}{\alpha}\log(m\sigma)\right),
     \qquad\mbox{and hence}\qquad
     \alpha\beta=O(1+\log_\sigma m).
\]
For the eight measures, together with~\eqref{eq:product} we obtain
$\alpha\beta=O(1+\log_\sigma\min\{e,m\})$.
In particular, for binary texts and $m=\Theta(\log e)$, we cannot attain both
factors of Theorem~\ref{thm:measures}. If $r(T)=O(e/\sqrt{\log e})$, then
$O(e\log\log e/\sqrt{\log e})=o(e)$ bits suffice.

For $m=\Theta(\log_\sigma e)$, both factors can tend to infinity only if
$\log_\sigma\log e$ tends to infinity, namely if $\sigma=(\log e)^{o(1)}$.
In this case the smaller factor is $O(\sqrt{\log_\sigma\log e})$. We show
that both can attain this order. For the same texts, we also determine the
smallest space bound for each larger pattern length.

\begin{theorem}\label{thm:logpatterns}
Let $\sigma=\sigma(k)\ge2$ be such that $\sigma=k^{o(1)}$ as $k$ tends to infinity,
and let $t=Ck\sigma^k$ for a sufficiently large integer constant $C$.
There exists a family of strings $T$ over $\Sigma$, each containing all the $\sigma$
characters, with $n=|T|+1=\Theta(e^8)$ for $e=e(T)$ such that
\begin{enumerate}[label=(\roman*)]
\item Each of the eight measures for $T$ is $\Theta(t)=\Theta(e/\sqrt{\log_\sigma\log e})=o(e)$.
\item For each fixed $m$ with $m_*\le m\le n-1$, where $m_*=8k+4=\Theta(\log_\sigma e)$,
the smallest monotone space bound for patterns of length $m$ in terms of the eight
measures, evaluated at $\vect(T)$, is $\Theta(t\log m)$ bits with unrestricted
query time. The same holds for the seven measures $\vect'$ at $\vect'(T)$.
\end{enumerate}
In particular, for $m=m_*$, the bound in (ii) is
$\Theta(e\log\sigma\cdot\sqrt{\log_\sigma\log e})=\omega(e\log\sigma)$ bits.
\end{theorem}

\begin{proof}
We take the string $T$ of Lemma~\ref{lem:family} with
$H=\lceil t\sqrt{\log_\sigma k}\rceil$ and $j=\lceil\log_{13}(H^8)\rceil$.
Since $\log_\sigma k$ tends to infinity, $5t\le H\le t^2$ and $j=O(\log t)\le t$
for large $k$. Then $e=\Theta(H)$ and $n=\Theta(H^8)=\Theta(e^8)$.
Since $\log e=\Theta(k\log\sigma)$ and $\log\log e=\Theta(\log k)$, we have
\[
       \log_\sigma e=\Theta(k),\qquad
       t=\Theta\left(\frac{e}{\sqrt{\log_\sigma\log e}}\right).
\]
This proves (i). Also, the condition $\sigma=k^{o(1)}$ is equivalent to
$\sigma=(\log e)^{o(1)}$ for this family.

For (ii), let $m_*\le m\le n-1$. Since $r(T)=\Theta(t)$ and $\sigma=o(k)$,
Lemma~\ref{lem:fixed} gives an upper bound of $O(t\log m)$ bits for both the
eight and the seven measures. For the lower bound, it suffices to consider the
eight measures since $\cN_{\vect}(T)\subseteq\cN_{\vect'}(T)$.

\paragraph{The number and size of the permutations.}
In Theorem~\ref{thm:measures}, the longer the permutation, the longer the patterns
needed to reveal its adjacent pairs. Here, for $m=m_*$, we encode one permutation
of $\{1,\ldots,k\}$ for each string of length $k$ over $\Sigma$. For larger $m$,
we encode fewer permutations of a larger set, keeping the total number of elements
equal to $k\sigma^k$. Only the strings $X$ used for the lower bound depend on $m$.
The string $T$ is fixed.

More precisely, let $h$ be the smallest integer with $1\le h\le k$ such that
$8k\sigma^{k-h}+4\le m$. Such an $h$ exists since $m\ge8k+4$. We encode $N$
permutations of $\{1,\ldots,q\}$, where
\[
               N=\sigma^h,\qquad q=k\sigma^{k-h}.
\]
Thus $h\le k\le q$, $qN=k\sigma^k=t/C$ and $8q+4\le m$.
We have $\log q=\Theta(\log m)$. Indeed, if $h>1$, then $m<8\sigma q+4$
by the choice of $h$, and $\sigma=o(k)$. If $h=1$, then $q=k\sigma^{k-1}$
and $\log m\le\log n=O(k\log\sigma)=O(\log q)$.

\paragraph{Encoding permutations.}
For each $v=v_1\cdots v_h\in\Sigma^h$, we independently choose a permutation
$\pi_v$ of $\{1,\ldots,q\}$. We call the palindrome $D_v=1\,v\,\rev v\,1$ the
\emph{identifier} of $\pi_v$. Using $\rev v$ helps us bound the number of runs
in the BWT, as we will see below. Let $G_v$ be the string encoding $\pi_v$.
We concatenate these strings in lexicographic order of $v$ and append $f$ zeros
to obtain a string $X$ of length $n-1$. Namely, we let
\[
    G_v=D_v\prod_{a=1}^q \left(0^{2h+\pi_v(a)}D_v\right),\qquad
    X=\left(\prod_{v\in\Sigma^h}G_v\right)0^f.
\]
Such an $f$ exists since the total length of the strings $G_v$ is
$O(q^2N)=O(t^2)=o(n)$. All the characters of $\Sigma$ occur in $X$.
The run of zeros between two consecutive identifiers in the same $G_v$ is called
a \emph{gap}. A run of at least $2h+1$ zeros with a $1$ on each side is always
a gap, since every identifier begins and ends with $1$ and has only $2h$ other
characters, and the last run $0^f$ is not followed by $1$.

For $1\le a,a'\le q$, consider the string
\[
                         1\,0^{2h+a}D_v\,0^{2h+a'}1,
\]
which is of length at most $6h+2q+4\le8q+4\le m$. Any occurrence of this string
in $X$ consists of two gaps and the identifier between them, with a $1$ on
each side. The two gaps are in the same $G_v$, since there are at least two
identifiers between gaps of different strings. Thus, this string occurs in $X$
iff $a$ immediately precedes $a'$ in $\pi_v$. Since $\Sub_m(X)$ determines all
shorter substrings of $X$, it determines all the adjacent pairs and hence all
the permutations.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small]
\node[anchor=east] at (2.0,1.48) {$G_{011}$};
\foreach \i in {0,1,2,3}{
 \node[exvertex,draw=ink,minimum width=19mm] at ({3.2+3.28*\i},1.48) {$\code{10111101}$};}
\foreach \i/\a in {0/9,1/7,2/8}
 \node[text=sea] at ({4.84+3.28*\i},1.48) {$0^{\a}$};
\draw[sea,line width=.7pt] (4.29,1.0) --(4.29,.9)--(8.68,.9)--(8.68,1.0);
\node[font=\scriptsize,text=sea] at (6.48,.64) {pair $(3,1)$};
\node[anchor=east] at (2.0,.06) {$v$};
\node at (3.2,.06) {BWT};
\node[anchor=west] at (4.2,.06) {suffix beginning in $D_v$};
\node[anchor=west] at (10.1,.06) {next identifier};
\foreach \y/\id/\bit/\rem in {-.5/001/0/11001,-1.05/011/1/11101}{
 \node[anchor=east] at (2.0,\y) {$\code{\id}$};
 \node[draw=rust,fill=rust!6,minimum width=6mm,inner sep=2pt,text=rust] at (3.2,\y) {$\code{\bit}$};
 \node[anchor=west] at (4.2,\y) {$\code{01}\,\textcolor{sea}{0^7}\,\code{10}\,\textcolor{rust}{\mathbf{\bit}}\,\code{\rem}\,\cdots$};
 \node[anchor=west] at (10.1,\y) {$\code{10}\,\textcolor{rust}{\mathbf{\bit}}\,\code{\rem}$};}
\end{tikzpicture}
\caption{Illustration for the proof of Theorem~\ref{thm:logpatterns} with $\sigma=2$ and $h=k=q=3$. The upper row shows
$G_v$ for $v=\code{011}$ and $\pi_v=(3,1,2)$, whose gaps are of lengths $9,7,8$.
The lower rows show two suffixes beginning two characters before a gap of length $7$.
Both of them begin
with $\code{01}\,0^7\,\code{10}$, and the next character $v_2$ determines their order
and is also the preceding character in the BWT.}
\label{fig:tags}
\end{figure}

\paragraph{The eight measures.}
We can generate $0,\ldots,0^{2h+q}$ by successive extensions and $0^f$ by
$O(\log n)=O(k\log\sigma)$ rules of constant size. For each $v$, we use one rule of size $O(h)$
for $D_v$ and one of size $O(q)$ for $G_v$. The rule for $X$ has size $O(N)$. Since $h\le q$, we have $g(X)=O(qN)$. We show that $r(X)=O(qN)$ as well.

Let $d=2h+2$ be the length of the identifiers. From the lexicographically sorted
list of suffixes of $X\term$, we first remove those that begin in the first or the
last identifier of each $G_v$, those that begin with the first zero of each gap
or of the last run $0^f$, and the suffix $\term$. We keep the order and the
preceding characters of the other suffixes. We have removed $O((h+q)N)=O(qN)$
suffixes, each of which changes the number of runs by at most two. All the
remaining suffixes that begin in a gap or the last run are preceded by $0$.

Consider a remaining suffix that begins in an identifier $D_v$, and let $\ell$ be
the number of characters from its beginning position to the end of $D_v$, where
$1\le\ell\le d$. Since $D_v$ ends with $1$ and is followed by a gap, the first
occurrence of $0^{2h+1}$ in this suffix is at position $\ell+1$. On the other hand,
for a suffix that begins in a gap or in the last run, the first occurrence of
$0^{2h+1}$ is at position $1$, is after position $d+1$, or does not exist, since the
next gap begins only after a whole identifier. Thus, for any non-empty suffix $x$ of
an identifier, the remaining suffixes that begin with $x0^{2h+1}$ form an interval,
and each of them begins in an identifier with $\ell=|x|$.

If $\ell>h$, then the first $\ell$ characters contain $\rev v\,1$, and thus
determine $v$ and the preceding character, which is $0$ for $\ell=d$. Hence,
these suffixes form at most $(h+2)N$ intervals, each of which has a single
preceding character.

If $\ell\le h$, then the first $\ell$ characters are $\rev{(v_1\cdots v_{\ell-1})}\,1$
and the preceding character is $v_\ell$, where the reversed string is empty for
$\ell=1$. We group these suffixes by the first $\ell$ characters and the length of
the next gap. For each $\ell$, there are at most $q\sigma^{\ell-1}$ groups, each
of which is an interval since the gap is followed by $1$. In one group
$v_1,\ldots,v_{\ell-1}$ are fixed, and the next identifier is again $D_v$, which
begins with $1v_1\cdots v_h$. Thus the suffixes are first sorted by $v_\ell$,
which is also the preceding character (see Figure~\ref{fig:tags}). Each group
therefore has at most $\sigma$ runs. The total number of runs in these groups
is at most
\[
          \sum_{\ell=1}^h q\sigma^{\ell-1}\sigma
             =q\sigma\frac{N-1}{\sigma-1}=O(qN).
\]
There are $O(qN)$ intervals in total. The other suffixes are all preceded by $0$
and form at most one more interval than the number of the above intervals. Hence,
after reinserting the removed suffixes, we have $r(X)=O(qN)$.

By~\eqref{eq:measures}, all eight measures for $X$ are $O(qN)=O(k\sigma^k)$.
The constants are independent of $m$ and $C$, since the $O(\log n)$ rules for
$0^f$ contribute only $o(k\sigma^k)$ for each fixed $C$. All eight measures
for $T$ are $\Omega(t)$ by Lemma~\ref{lem:family}. Thus, for sufficiently large
$C$, we have $X\in\cN_{\vect}(T)$. Since the $(q!)^N$ choices of the permutations
give distinct sets $\Sub_m(X)$, \eqref{eq:answers} gives a lower bound of
\[
           N\log(q!)-1=\Theta(qN\log q)=\Theta(t\log m)\ \mbox{bits}.
\]
For $m=m_*$, we have $t\log m_*=\Theta(t\log k)=
\Theta(e\log\sigma\cdot\sqrt{\log_\sigma\log e})$.
\end{proof}

Thus, both with and without $g$, the two factors $\alpha$ and $\beta$ can be
$\Theta(\sqrt{\log_\sigma\log e})$ for $m=m_*$. This is best possible up to a constant factor. Here $m_*=\Theta(\log_\sigma e)$, whereas $w=\Theta(\log e)$.
In particular, $m_*=o(w)$ when $\sigma$ tends to infinity. Still, the smallest space
bound in terms of $e$ is $\Theta(e\log\sigma)$ bits even for $m=m_*$. Indeed,
$\log_\sigma e=k+O(\log_\sigma k)$ by the choice of $t$ and $H$, and hence
$2\sigma^{m_*-1}\ge e$ for large $k$. Thus,~\eqref{eq:ebound} applies to $s=e$.

\paragraph{Including the working space.}
For the binary texts of Theorem~\ref{thm:logpatterns} and $m=m_*$, the working space
of Theorem~\ref{thm:membership} is only $O(m\log n)=O(\log^2 e)=o(e)$ bits.
For longer patterns we can attain the larger common factor of
Theorem~\ref{thm:measures} while still using $o(e)$ bits of working space.
We use the permutation encoding of Theorem~\ref{thm:logpatterns} with a different
choice of $H$ in Lemma~\ref{lem:family}.

\begin{corollary}\label{cor:working}
There is a family of binary texts $T$ with $n=|T|+1=\Theta(e^8)$, where $e=e(T)$,
such that each of the eight measures is $\Theta(e/\sqrt{\log e})$.
Fix the pattern length $m=\lfloor\sqrt{e(T)}\rfloor$ for all texts of length $n-1$.
The smallest monotone space
bound in terms of the eight measures, evaluated at $\vect(T)$, is
$\Theta(e\sqrt{\log e})$ bits even with unrestricted query time.
The same holds for the seven measures at $\vect'(T)$.
For every binary text $X$ of length $n-1$ with $e(X)\le e(T)$, the index of
Theorem~\ref{thm:membership} answers queries of this length in $O(m)$ time using
$O(e)$ bits in total, including the working space.
\end{corollary}
\begin{proof}
Let $t=Ck2^k$ for a sufficiently large integer constant $C$.
In Lemma~\ref{lem:family}, we take $\sigma=2$, $H=\lceil t\sqrt{\log t}\rceil$ and
$j=\lceil\log_{13}(H^8)\rceil$. Thus $e=\Theta(H)$, $n=\Theta(e^8)$ and all eight
measures are $\Theta(t)=\Theta(e/\sqrt{\log e})$.

For large $k$ we have $8k+4\le m$ and $m=o(t)$. As in Theorem~\ref{thm:logpatterns},
let $h\in[1..k]$ be the smallest integer with $8k2^{k-h}+4\le m$. Then $h>1$ for
large $k$. Hence, for $q=k2^{k-h}$ and $N=2^h$, we have
\[
        qN=t/C,\qquad 8q+4\le m<16q+4,\qquad \log q=\Theta(\log t).
\]
The strings $X$ encoding $N$ permutations of $\{1,\ldots,q\}$ still fit in
$n-1$ characters since $q^2N=O(t^2)=o(n)$. Once $m$ and the permutations are
fixed, only the final run of zeros depends on $n$. Its grammar uses $O(\log n)=O(k)$ rules, and the bound
on the number of BWT runs is independent of its length. Thus all eight measures
of $X$ are $O(qN)$ as before, so $X\in\cN_{\vect}(T)$ for sufficiently large $C$.
The $(q!)^N$ choices give distinct sets $\Sub_m(X)$ as in
Theorem~\ref{thm:logpatterns}. Thus~\eqref{eq:answers} gives a lower bound of
$N\log(q!)-1=\Theta(t\log t)=\Theta(e\sqrt{\log e})$ bits.
Lemma~\ref{lem:fixed} gives the matching upper bound $O(t\log m)$ with or without $g$.

Finally, for every $X\in\{0,1\}^{n-1}$ with $e(X)\le e(T)$, the index takes
$O(e)$ bits and the query uses $O(m\log n)=O(\sqrt e\log e)=o(e)$ additional bits.
\end{proof}

Theorems~\ref{thm:measures}--\ref{thm:logpatterns} and
Corollaries~\ref{cor:shorter} and~\ref{cor:working} also hold if we add
$r(\rev T)$, $z(\rev T)$ and $\noov(\rev T)$ to the measures under consideration
(see Appendix~\ref{app:reversal}).

\subsection{Binary Strings}\label{sec:binary}
For binary strings, the condition in~\eqref{eq:ebound} is simply $2^m\ge s$.
We first study how the worst-case index size in bits depends on $e$ for shorter patterns.
We then give an example where the eight measures together yield a smaller bound than $e$ alone.

\paragraph{Space bounds in terms of $e$.}
For any sufficiently large $n$, let $C\log n\le s\le2n-2$ for a sufficiently large
constant $C$. For patterns of any single length $m$ with $2\le m\le n-1$, the
smallest space bound $F(n,2,s)$ in terms of $e$ is
\[
                              \Theta(\min\{2^m,s\})\ \mbox{bits}.
\]
Indeed, we can use the smaller of the data structure of Theorem~\ref{thm:membership} and
a table of the answers to all patterns of length $m$, with one bit to distinguish them.
Both support queries in $O(m)$ time, since we need the table only when $2^m\le e$.

For the lower bound, observe that the proof of Theorem~\ref{thm:info} for $\sigma=2$
gives $2^{\Omega(J)}$ distinct sets of substrings of length $\lceil\log J\rceil$ for
any sufficiently large $J\le n$, where $J$ replaces $E$. Indeed, we used $E\ge\log n$
only to simplify the upper bound $K(E+\log n)$ on the number of edges for an absolute
constant $K\ge1$. Taking $J=\min\{\lfloor s/(2K)\rfloor,2^m\}$, we have
$K(J+\log n)\le s$ and $\lceil\log J\rceil\le m$. Thus, the claim follows by counting
the distinct sets as in~\eqref{eq:answers}. For bounded $J$, it suffices to take $R_{n-1}$
and its complement. Both have $O(\log n)$ edges and only the latter contains $11$.

\paragraph{A unary text over a binary alphabet.}
Let $T=0^{n-1}$. The maximal repeats in $T$ are $\eps,0,\ldots,0^{n-2}$,
each of which has two out-going edges. Thus $e(T)=2n-2$ is the maximum for all strings of
length $n-1$ (Section~\ref{sec:prelim}), and the above bound is $\Theta(n)$ bits even for
$m=w$. This particular lower bound also follows directly from de Bruijn sequences.
Indeed, let $k=w-2$ and repeat a binary de Bruijn sequence of order $k$ periodically
up to length $n-1\ge2^k+k$. Then, the substrings of length $k+1$ give the character
that follows each string of length $k$, and thus determine the cyclic string. Since there
are $2^{2^{k-1}-k}=2^{\Omega(n)}$ such cyclic strings~\cite{db}, the claim follows
from~\eqref{eq:answers}.

On the other hand, $\delta(T)=1$, and a non-empty string $X$ has $\delta(X)=1$ iff it
consists of a single distinct character. Since $n$ is known, we can store this character for
such $X$ and $X$ itself otherwise, with one bit to distinguish the two cases. Thus the eight
measures give a space bound of only $\Theta(1)$ bits for $T$, which is tight since $0^{n-1}$
and $1^{n-1}$ give different answers. The same holds without $g$.

\begin{table}[t]
\centering
\caption{Smallest monotone bounds on worst-case index space in bits for pattern matching
on binary texts. In each row, $m$ is fixed for all texts of length $|T|$. We evaluate each
bound at the measures of $T$ as in Section~\ref{sec:budget}. The eight measures are
$r,z,b,\gamma,\delta,\rl,g,\noov$. The seven exclude $g$. We allow unrestricted query time.
Our index attains the bounds in the last column in $O(m)$ query time.}
\label{tab:budget}
\smallskip
\small
\setlength{\tabcolsep}{3pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lcccc@{}}
\toprule
text $T$ & length $m$ & eight measures & seven measures & $e$\\
\midrule
Theorem~\ref{thm:measures} & $w$ & $\Theta(e\sqrt{\log e})$ & $\Theta(e\sqrt{\log e})$ & $\Theta(e)$\\
Theorem~\ref{thm:measures} & $n^{\Omega(1)}$ & $\Theta(e\sqrt{\log e})$ & $\Theta(e^2/\log e)$ & $\Theta(e)$\\
Theorem~\ref{thm:seven} & $n^{\Omega(1)}$ & $\Theta(e^{2/3}\log e)$ & $\Theta(e^{4/3})$ & $\Theta(e)$\\
Theorem~\ref{thm:logpatterns} & $w=\Theta(\log e)$ & $\Theta(e\sqrt{\log\log e})$ & $\Theta(e\sqrt{\log\log e})$ & $\Theta(e)$\\
Corollary~\ref{cor:working} & $\lfloor\sqrt e\rfloor$ & $\Theta(e\sqrt{\log e})$ & $\Theta(e\sqrt{\log e})$ & $\Theta(e)$\\
$0^{n-1}$ & $w=\Theta(\log e)$ & $\Theta(1)$ & $\Theta(1)$ & $\Theta(e)$\\
\bottomrule
\end{tabular*}
\end{table}

Table~\ref{tab:budget} summarizes the results for binary strings. In the first two
rows we use the same $T$, for which $w=\Theta(e/\sqrt{\log e})$. Excluding $g$
changes the order of the bound for $m=n^{\Omega(1)}$ but not for $m=w$. In the
third row we change the length of the last run of zeros as in
Theorem~\ref{thm:seven}. Now $w=\Theta(e^{2/3})$, and the bound in terms of $e$
lies between the other two bounds. For the strings of Theorem~\ref{thm:logpatterns},
we have $w=\Theta(\log e)$ and $w\ge m_*$ for large $k$, since $n\ge H^8$ and
$H\ge k2^k$. Hence, with or without $g$, the smallest space bound for $m=w$
is $\Theta(t\log w)=\Theta(e\sqrt{\log\log e})$ bits. In the fourth and fifth
rows the working space of Theorem~\ref{thm:membership} is $O(\log^2 e)$ and
$O(\sqrt e\log e)$ bits, respectively, both $o(e)$. The last column follows
from $e=\omega(\log n)$ and $2^m=\Omega(e)$ in all six cases.

For any binary string, the grammar encoding in Section~\ref{sec:budget} takes
$O(g\log(g+1))=O(e\log e)$ bits. Hence the $O(e)$-bit bound of
Theorem~\ref{thm:membership} can improve on this grammar bound by at most a factor of
$O(\log e)$. In the other direction, for $0^{n-1}$ the smallest bound in terms of the
eight measures improves on the smallest one in terms of $e$ by a factor of $\Theta(n)$
even for $m=w$.

\section{Applications}\label{sec:app}
We show how to compute matching statistics lengths in $O(m)$ time and how to
recover $T$ in $O(n)$ time. Both data structures are static. Section~\ref{sec:build}
specifies what information about the CDAWG suffices to construct them
deterministically in $O(e\log\sigma)$ time with $O(e)$ words of working space.

\subsection{Matching Statistics}\label{sec:ms}
For each $1\le i\le m$, the matching statistics length $L(i)$ is the length of the longest
prefix of $P[i..m]$ that occurs in $T$~\cite{bc,om}. We will apply Lemma~\ref{lem:scan} to
both $T$ and $\rev T$, as in the two scans of~\cite{ims} for the BWTs. For constant-size
alphabets this immediately gives a data structure of $O(e)$ bits since $e(\rev
T)=\Theta(e)$. For larger alphabets, however, $e(\rev T)$ can be much larger than $e$ as we
have seen in Section~\ref{sec:prelim}. We first show how to perform the reversed scan with
$O(e\log\sigma)$ bits.

\paragraph{The tree $\bp$.}
For each $X\in\MR$ and each $c\in\Post(X)$, we add a new leaf as the $c$-child of $X$
in $B$ if $X$ has no such child. By Lemma~\ref{lem:child}, in this case $P_{X,c}$
consists of a single character $p$. We give the leaf color $p$ and weight $C_X[c]$.
Let $\bp$ denote the resulting tree, and let $Q_c(X)$ denote the $c$-child of $X$ in
$\bp$ (see also Figure~\ref{fig:weighttree}). Clearly, $\bp$ has $e$ edges and
$e+1-\mu$ leaves.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[exdiagram]
\foreach \i/\x/\v/\cnt in {0/0/\eps/9,1/3.22/\code a/6,2/6.44/\code{aa}/4,3/9.66/\code{aaab}/2}{
 \node[exfocus,minimum width=14mm] (p\i) at (\x,0) {$\v$};
 \node[above=2pt,text=ink] at (p\i.north) {$\cnt$};}
\foreach \i/\j in {0/1,1/2,2/3}
 \draw[exmain] (p\i)--node[exlabel]{$\code a$}(p\j);
\node[exleaf] (end) at (12.88,0) {$\lambda$};
\draw[exmain] (p3)--node[exlabel] {$\code a$}(end);
\node[above=2pt,text=ink] at (end.north) {$1$};
\foreach \i/\x in {0/.97,1/3.22,2/6.44}{
 \node[exleaf,draw=rust,fill=rust!5] (leaf\i) at (\x,-1.64) {$\code a$};
 \node[below=1pt,text=ink] at (leaf\i.south) {$2$};
 \draw[exother] (p\i) --node[exlabel] {$\code b$}(leaf\i);}
\node[exleaf] (start) at (-.97,-1.64) {$\code b$};
\draw[exedge] (p0)--node[exlabel] {$\term$}(start);
\node[exleaf] (stop) at (9.66,-1.64) {$\code b$};
\draw[exedge] (p3)--node[exlabel] {$\term$}(stop);
\foreach \i in {start,stop}
 \node[below=1pt,text=ink] at (\i.south) {$1$};
\node[align=left,anchor=west] at (10.8,-1.53)
 {\small $6$ leaves\\[2pt]\small $9$ total weight};
\end{tikzpicture}
\caption{Tree $\bp$ for $T=\code{aaabaaab}$ of Figure~\ref{fig:cdawg}. The boxes
represent the nodes of $B$, and the circles represent the new leaves with their colors.
The numbers show the total weights of the leaves in the respective subtrees. For instance,
the two leaves of colors $\lambda$ and $\code b$ below $\code{aaab}$ give the two
positive entries in column $\code a$ of $E_{\code{aa}}$ in Figure~\ref{fig:matrix}(b).}
\label{fig:weighttree}
\end{figure}

For any node $v$ of $\bp$, let $\wt_p(v)$ denote the sum of the weights of the leaves
of color $p$ in the subtree rooted at $v$. Then,
\[
                  \wt_p(Q_c(X))=E_X[p,c],\qquad \wt_p(X)=\occ(pX).
\]
Indeed, the first equality holds by definition for a leaf. Otherwise, the right-extensions
from $Xc$ to $Q_c(X)=F_c(X)$ are forced, and hence they preserve all the preceding
characters with their numbers of occurrences. Since summing over the children of $X$ gives
the second equality, the claim follows by induction. In particular, the total weight of the
leaves is $\occ(\eps)=n$. For the reversed scan, we cap all the weights at two.

\paragraph{The trees $K_p$.}
For each color $p$ occurring at a leaf of $\bp$, consider the subtree of paths from the root to
the leaves of color $p$. We remove each non-root node with only one child by connecting
its parent to its child. Let $K_p$ denote the resulting tree, where each edge is labeled by
the first character on the corresponding path in $\bp$.

A node $X$ has at least two children in $K_p$ iff there are at least two positive entries
in row $p$ of $E_X$, namely, iff $X$ has a $p$-child in $A$. Thus, the total number of
branching nodes in all the trees $K_p$ is exactly $\mu-1$, including the branching roots.
Since each leaf of $\bp$ occurs in only one tree, and there are at most $|\Post(\eps)|$
roots, the total number of nodes is $O(e)$.

We make the roots of the trees $K_p$ the children of a dummy root in increasing order of
$p$, and visit the children of each other node in the same order as in $\bp$. Then, the
preorder of the nodes other than the dummy root is exactly the lexicographic order of the
pairs $(p,\pre_{\bp}(v))$ for the nodes $v$ of $\bp$ retained in $K_p$, where
$\pre_{\bp}(v)$ is the preorder number of $v$ in $\bp$. Using the dictionary of
Section~\ref{sec:primitives}, we can go from each such pair to its node and vice versa in
constant time. We store $\min\{2,\wt_p(v)\}$ at this node. A bitvector marking the internal
nodes of $\bp$ in preorder gives the correspondence between $B$ and $\bp$. For a proper
ancestor $x$ of $y$ in $\bp$, let $\first(x,y)$ denote the label of the first edge on the
path from $x$ to $y$. This can be obtained in constant time by finding the ancestor of $y$
one level below $x$.

\paragraph{The reversed scan.}
We describe the scan from right to left in terms of $T$. Let $W$ be the longest prefix of
the suffix of $P$ already read that occurs in $T$. We maintain the list of right-maximal
prefixes of $W$ with their \emph{successors}, the characters immediately after them in $W$.
The list begins with the path in $B$ to the longest prefix $U$ of $W$ in $\MR$. Let $c$ be
the successor of $U$, where $c=\bot$ if $U=W$. The other entries constitute the tail.
Sections~\ref{sec:paths}--\ref{sec:micro} apply with $A$ and $B$ exchanged, since reversal
exchanges the two trees and transposes the matrices, where $\lambda$ and $\term$ are
swapped.

Let $d$ be the next character to the left. If there is no $K_d$, then $d$ does
not occur in $T$. We reset the list to $(\eps,\bot)$ and the capped count to two,
and proceed to the next character.

Suppose that $K_d$ exists. We find the deepest ancestor $V$ of $U$ in $B$ such
that $dV$ occurs in $T$, together with $\tau=\capocc(dV)$. If $c\ne\bot$,
we also compute $\tau_c=\min\{2,E_U[d,c]\}$. We omit all steps involving $\tau_c$
when $c=\bot$. Starting at $U$, we go up in $B$ to the first node $Z$ retained
in $K_d$. Such a node exists since the root is retained.

If $Z=U$, then $V=U$ and $\tau$ is the capped weight of $U$ in $K_d$. The
capped weight of its $c$-child in $K_d$ gives $\tau_c$, where a missing child
has weight zero.

Otherwise, $Z$ is a proper ancestor of $U$. Let $a=\first(Z,U)$. We have two cases.
\begin{itemize}
\item If $Z$ has no $a$-child in $K_d$, then $V=Z$, $\tau$ is the capped weight
of $Z$ in $K_d$, and $\tau_c=0$.
\item If $Z$ has an $a$-child $Y$ in $K_d$, then $V$ is the lowest common ancestor
of $U$ and $Y$ in $\bp$, and $\tau$ is the capped weight of $Y$. We have
$\tau_c=\tau$ if $V=U$ and $c=\first(U,Y)$, and $\tau_c=0$ otherwise.
\end{itemize}
To see the second case, note that $Y$ cannot be an ancestor of $U$ since we would have
reached it before $Z$. The two paths from $Z$ to $U$ and $Y$ begin with the same edge.
Thus, $V$ is strictly between $Z$ and $Y$. All the leaves of color $d$ below this edge
are in the subtree rooted at $Y$. If $V\ne U$, then there is no such leaf below the edge
from $V$ towards $U$. This proves the claim.

For instance, let $T=\code{aaaba}$ and $P=\code{baa}$. When $W=U=\code{aa}$,
we read $\code b$. The only leaf of color $\code b$ is the $\term$-child of $\code a$ in
$\bp$. Thus $Z=\eps$ and $Y$ is this leaf. The lowest common ancestor of $U$ and $Y$
is $\code a$, and hence the new match is $\code{ba}$.

By Lemma~\ref{lem:extend} applied to the reversed strings, we have
\[
 \capocc(dW)=
 \begin{cases}
 \tau\,[V=U] & \text{if }c=\bot,\\
 \tau_c & \text{if }c\ne\bot\text{ and the tail is empty},\\
 \capocc(W)\,[\tau_c>0] & \text{if the tail is non-empty}.
 \end{cases}
\]
On success we keep the tail. On failure we discard it and use $dV$ with count $\tau$, taking
$\bot$ as the successor of $V$ before the extension, by Lemma~\ref{lem:fail}. In updating
the path to $V$, we retain exactly the nodes having a $d$-child in $A$. Every node passed
strictly below $Z$ lacks such a child. Hence, each of them is deleted in this update, even
if the extension succeeds. Since we add only one new entry per character, the total number
of steps from $U$ to $Z$ is at most $m$. All the other operations take $O(m)$ time in total
as in Section~\ref{sec:cost}. In particular, the reversed scan needs neither the numbers of
Section~\ref{sec:rows} nor the $\eL$ edges of $\CDAWG(\rev T\term)$. Thus, if we scan $P$
from right to left, then Theorem~\ref{thm:membership} follows without
Section~\ref{sec:rows}.

\begin{samepage}
\begin{corollary}\label{cor:ms}
For any string $T$ over an integer alphabet of size $\sigma$, there exists a deterministic
data structure of $O(e\log\sigma)$ bits which, given a pattern $P$ of length $m$, can
compute $L(i)$ for all $1\le i\le m$ in $O(m)$ time. The working space is
$O(\min\{m,e\})$ words if the output array of $m$ words is readable and writable.
For write-only output, we use $m$ additional bits and output the lengths in
decreasing order of $i$. In either case, we can also determine whether each
non-empty match is unique in $T$.
\end{corollary}
\end{samepage}

\begin{proof}
An interval $[i,j]$ is said to be \emph{minimal} if $P[i..j]$ does not occur in $T$ but all of
its proper substrings occur in $T$. Suppose that the extension at position $j$ fails, and
let $d=|W_j|$, where $d\le |W_{j-1}|$ holds since the extension of $W_{j-1}$ fails.
Then, $[j-d,j]$ is the minimal interval that ends at $j$, since $P[j-d..j]$ does not occur
in $T$ by the maximality of $d$, while removing its first and last characters gives $W_j$
and a suffix of $W_{j-1}$, respectively. Conversely, the extension at the ending position $j$
of any minimal interval must fail, since $W_{j-1}P[j]$ contains the interval.

Since no minimal interval contains another one, their beginning positions and their
ending positions are in the same order. The failures of the forward scan give their
ending positions in increasing order. Similarly, the failures of the reversed scan give
their beginning positions in decreasing order (see also Figure~\ref{fig:fail}).

For each $1\le i\le m$, let $j$ be the ending position of the first minimal interval that begins
at or after $i$, where $j=m+1$ if there is no such interval. Then
\[
                              L(i)=j-i.
\]
Indeed, any substring of $P$ that does not occur in $T$ contains a minimal interval.
Thus, $P[i..j-1]$ occurs in $T$ since it contains no such interval, while $P[i..j]$
does not occur in $T$ if $j\le m$.

Let $L[1..m]$ be the output array, where we are to store $L(i)$ in $L[i]$.
During the forward scan we store the ending positions in the first entries of $L$
in the order in which we obtain them. We initialize $j$ to $m+1$. During the
reversed scan, at each position $i$ from $m$ down to $1$, if the extension fails,
then we take the last unused ending position as the new $j$. Otherwise, we keep $j$
unchanged. We then store $j-i$ in $L[i]$. We need only one counter to keep track
of the number of unused ending positions.

To see why $L[i]$ is available, observe that the remaining ending positions
correspond to minimal intervals beginning strictly before $i$. There are at most
$i-1$ such intervals, and their ending positions are stored in the first $i-1$ entries
of $L$. Thus, no unused ending position is overwritten. For instance, in
Figure~\ref{fig:fail}, when we store $L(4)=5$, the unused ending positions are
$4,5,6$. At position $3$ we read $6$ from $L[3]$ and then store $6-3=3$ in $L[3]$.

If the output can only be written, then we mark the ending positions with $m$ bits
in the forward scan. In the reversed scan we move $j$ to the rightmost unused mark
at each failure, and output the lengths in decreasing order of $i$. Since $j$ only
moves to the left, this takes $O(m)$ time in total. In either case, the reversed scan
also gives the capped number of occurrences of each match, which tells us whether
the match is unique. The claim follows from Lemma~\ref{lem:scan} and the above
analysis of the reversed scan.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.98cm,y=.64cm,>=Stealth, every node/.style={font=\small}]
\foreach \i/\ch in {1/a,2/a,3/a,4/a,5/a,6/a,7/b,8/a,9/b,10/b}{
\node[font=\scriptsize,text=black!62] at (\i,1) {\i};
\node[font=\normalsize] at (\i,0) {$\code{\ch}$};}
\node[anchor=east] at (.35,0) {$P$};
\node[anchor=east] at (.35,-1.5) {minimal intervals};
\foreach \i/\j/\row in {1/4/1,2/5/2,3/6/3,7/9/1,9/10/2}{
 \draw[sea,thick] (\i,-\row) -- (\j,-\row);
 \fill[sea] (\i,-\row) circle (2pt);
 \draw[rust,very thick] (\j,-\row-.17)--(\j,-\row+.17);}
\end{tikzpicture}
\caption{Illustration for Corollary~\ref{cor:ms} with $T=\code{aaabaaab}$ and
$P=\code{aaaaaababb}$. The failures of the forward scan give the ending positions $4,5,6,9,10$,
and the failures of the reversed scan give the beginning positions $9,7,3,2,1$. For instance,
the first minimal interval that begins at or after position $4$ ends at position $9$, and thus
$L(4)=5$.}\label{fig:fail}
\end{figure}

\subsection{Construction and Decoding}\label{sec:build}
\begin{proposition}\label{prop:construct}
Let $T$ be a string over an integer alphabet of size $\sigma$. Suppose that we are
given the endpoints and the first label character of each edge of $\CDAWG(T\term)$
and the suffix links from its internal nodes. For each node, suppose that its
in-coming edges are given in non-increasing order of label length, with ties broken
arbitrarily. Then we can construct the data structures of Theorem~\ref{thm:membership}
and Corollary~\ref{cor:ms} deterministically in $O(e\log\sigma)$ time with $O(e)$
words of working space. We need neither $T$ nor the label lengths themselves,
and ties need not be indicated.
\end{proposition}

For an in-coming edge $(X,D,Y)$, let $X$ be the longest string represented by its
origin and let $D$ be its label. Our construction processes the in-coming edges of
$Y$ in decreasing order of $|XD|$. For instance, for $T=00$ the required order at
the sink is $(X,D)=(0,0\term),(0,\term),(\eps,\term)$. The last two edges
may be given in either order. The suffix links and the first characters of the labels
allow us to identify and order all such ties in $O(e)$ total time (Appendix~\ref{app:construct}).

If neither the order nor the label lengths are given, all permutations of $\sigma$ distinct
characters give the same input, consisting of the source, the sink and one edge
for each first character, including $\term$. Yet the answers to patterns of length
two determine the permutation. If label lengths are given instead of the order,
we can first sort the in-coming edges in $O(e\log e)$ time with $O(e)$ words of space.

In the proof of Proposition~\ref{prop:construct}, we visit the nodes in topological
order. The preceding edge in the order of $|XD|$ gives the character preceding
the proper suffix $XD$ of $Y$ (see also~\cite{ari}). This gives the labels of $A$
and the leaf colors of $\bp$. A backward pass gives the numbers of occurrences.
Since there can be $\Theta(e^2)$ numbers $\rho_X(p)$, we instead maintain
the left-extensions in balanced search trees, using $O(e)$ operations in total.

We can also recover the text $T$ from our data structure, by using the tree $\bp$ and the
reversed scan of Section~\ref{sec:ms}, which give each preceding character in amortized constant time.

\begin{proposition}\label{prop:decode}
Given the data structure of Corollary~\ref{cor:ms}, one can recover $T$ in $O(n)$ time
with $O(e)$ words of working space.
\end{proposition}
\begin{proof}
We recover $T$ from right to left. Let $W$ be the suffix of $T$ recovered so far, where
initially $W=\eps$. Let $U$ be the longest prefix of $W$ in $\MR$, and let $c$ be the
character immediately after $U$ in $W\term$. Namely, when the successor of $U$ in the
reversed scan is $\bot$, we use $c=\term$.

We claim that $Q_c(U)$ is a leaf of $\bp$. This is clear for $c=\term$. Otherwise, if
$Uc$ is left-maximal, then the right-extensions from $Uc$ to $F_c(U)$ are forced. They
cannot reach $\term$ since $Uc$ occurs at least twice. Thus, $F_c(U)$ is a longer prefix
of $W$ in $\MR$, a contradiction. Hence, all occurrences of $Uc$ are preceded by the
same character, which is the color of the leaf $Q_c(U)$. In particular, this character
immediately precedes the suffix $W\term$ of $T\term$.

We stop if the color is $\lambda$. Otherwise, we output this character from right to left
and perform the update for a successful extension. We can store $n$ in $O(e)$ bits and
store the characters directly at their positions in the output. The same amortized analysis
as in Section~\ref{sec:ms} gives the claimed bounds. For instance, in
Figure~\ref{fig:weighttree}, the $\term$-child of $\eps$ gives $\code b$, and its
$\code b$-child gives $\code a$. After recovering $\code{aaab}$, the $\term$-child of
$\code{aaab}$ gives $\code b$.
\end{proof}

\section{Conclusions and Open Problems}
For a text $T$ over an integer alphabet of size $\sigma$, we presented a deterministic
index of $O(e\log\sigma)$ bits which determines whether a pattern of length $m$ occurs
in $T$ in $O(m)$ time without access to $T$. For each alphabet size, there are
families of texts with a common CDAWG size $e$ on which any index for this decision
problem needs $\Omega(e\log\sigma)$ bits in the worst case, regardless of the query
time. We can also compute the matching statistics lengths in $O(m)$ time with
$O(e\log\sigma)$ bits for the index, even if the CDAWG of $\rev T\term$ has
$\Theta(e^2)$ edges. A read-write output array allows us to use
$O(\min\{m,e\})$ words of working space, as for pattern matching.

For pattern matching with unrestricted query time, we compared monotone bounds on
worst-case index space in bits. For $\sigma=e^{o(1)}$, each of eight measures can be smaller than
$e$ by a factor of $\Theta(\sqrt{\log_\sigma e})$, while the smallest monotone bound
in terms of them exceeds $e\log\sigma$ bits by the same factor. The bound must
cover all texts of the same length over the same alphabet whose eight measures
are no larger. This common factor is best possible up to a constant. For binary
texts it can be attained even with $O(e)$ bits for our index and query working
space combined (Corollary~\ref{cor:working}). Excluding the smallest grammar size $g$
increases the largest common factor to $\Theta(\sqrt[3]{e/\log\sigma})$ for the
alphabet sizes in Theorem~\ref{thm:seven}.

For a single length $m$, $O(r\log(m\sigma))$ bits suffice with unrestricted query time.
For $\sigma=(\log e)^{o(1)}$ and $m=O(\log_\sigma e)$, this bounds the common factor by
$O(\sqrt{\log_\sigma\log e})$ with or without $g$. The bound is tight for some
$m=\Theta(\log_\sigma e)$. For binary texts and the eight measures, the largest possible
common factor thus decreases from $\Theta(\sqrt{\log e})$ to $\Theta(\sqrt{\log\log e})$.
For other texts, the eight measures together give a much tighter worst-case bound
on index space in bits than $e$ alone. These results suggest that a good measure for
bounding index size need not be a small one.

An intriguing open question is whether we can count the occurrences of $P$ in $O(m)$
time with $O(e\log\sigma)$ bits of space, even for constant-size alphabets. With $O(e)$
words we can also report all occurrences~\cite{bc,sim}. A path from the end of
the match to the sink spelling $\ell$ characters gives an occurrence ending at
position $n-\ell$. Here $\ell$ includes $\term$ and the rest of the current edge
if the match ends inside it. Our index does not store these lengths.
With $O(e\log\sigma)$ bits, can we find one occurrence in $O(m)$ time?
Can we report all of them in $O(m+\occ(P))$ time?

\paragraph{Use of AI.}
The main results and the first draft of this paper were produced with OpenAI's ChatGPT.
The author then used Anthropic's Claude to review the drafts, to check the proofs, to
verify the examples by computation, and to rewrite the text. Claude proposed the original
version of Theorem~\ref{thm:dropg} and Corollary~\ref{cor:shorter} together with their proofs.
Later, ChatGPT proposed the strings of Lemma~\ref{lem:family}, the proofs based on them,
the encoding of Lemma~\ref{lem:fixed}, Theorems~\ref{thm:seven}
and~\ref{thm:logpatterns} and their proofs, and the arguments
on the factor $\sqrt{\log e}$, on the shortest pattern length, and on de Bruijn sequences.
It also proposed Corollary~\ref{cor:working} and the ordering argument in
Appendix~\ref{app:construct}, and assisted with the extension to larger alphabets,
the construction, the lower bounds, the generalization of Theorem~\ref{thm:dropg},
the use of the output array in Corollary~\ref{cor:ms}, computational checks and revisions.
The author takes full responsibility for the contents.

\phantomsection
\addcontentsline{toc}{section}{References}
\begingroup
\fontsize{9.0}{9.95}\selectfont

\endgroup
\appendix

\section{Dictionaries}\label{app:dict}
We show how to implement the dictionaries of Section~\ref{sec:primitives}. We have a
constant number of sets of $O(e)$ integers from universes of size $O(e(\sigma+2)^2)$.
For each set, we wish to determine whether a given integer belongs to it, to obtain its
rank if it belongs to the set, and to obtain the $i$-th smallest integer, all in constant time.
The additional information stored for each integer, if any, takes $O(\log\sigma)$ bits.
We show that $O(e\log\sigma)$ bits suffice and that the construction takes $O(e\log\sigma)$
time with $O(e)$ words of working space deterministically.

\paragraph{The high and low bits.}
Let $\ell=\Theta(\log\sigma)$ be chosen so that there are $O(e)$ possible values of the
high part of an integer after removing its $\ell$ low bits. We can sort the integers by
$\ell$ stable binary radix sort passes on the low bits, beginning with the least significant
one, followed by a stable counting sort on the high part. This takes $O(e\log\sigma)$
time with $O(e)$ words of working space, even if few characters of $\Sigma$ occur in $T$.

We divide the sorted integers into buckets according to their high parts. We store the
low parts in the same order, and keep a bitvector $1^{k_0}0\,1^{k_1}0\cdots$ for the sizes
$k_0,k_1,\ldots$ of the buckets, including the empty ones. Rank and select queries on this
bitvector give the beginning position of any bucket and the high part of the $i$-th smallest
integer. In each non-empty bucket we build a static dictionary on its $k$ low parts which
returns the rank in the bucket of a present key. Adding the number of integers in the
preceding buckets gives its rank in the entire set.

We use the deterministic dictionary of Ru\v zi\'c~\cite{ruz,thesis} on words of
$\Theta(\ell)$ bits. For $k$ keys, it takes $O(k)$ such words, supports a lookup in constant
time, and can be constructed in $O(k(1+\log^2\log(k+2)))=O(k\ell)$ time since $k\le2^\ell$
(see~\cite[Theorem~3.1.3]{thesis}). We pack the words of the dictionaries consecutively,
where each address within a dictionary is relative to its beginning. We store the numbers
of words used by the dictionaries in another bitvector in unary as above. Thus we do not
need to reserve a machine word of $\Theta(w)$ bits for each bucket. Each operation on
a word of $\Theta(\ell)$ bits can be simulated in constant time, and the total space is
$O(e\log\sigma)$ bits.

\paragraph{Working space.}
We give the details of how to achieve $O(e)$ words of working space, since a bound on
the size of a static dictionary alone does not imply the same bound on the working space
for its construction. We build the buckets one at a time. For bounded $k$, we can compare
the keys directly. For $\ell>\log^4 k$, we can use the linear-time construction for sorted
keys of~\cite[Remark~3.1.6]{thesis}, which uses at most $O(k)$ words.

Suppose that $\log k\le \ell\le\log^4 k$. For sufficiently large $k$, there are at least $\ell$
primes in $[k^{1/3},k^{1/2}]$ by the prime number theorem. We find $\ell$ such primes by a
sieve and consider the residues of the $k$ keys modulo each prime. The difference of two
keys has fewer than $3\ell/\log k$ prime divisors in the interval. Thus, the average number of
unordered pairs of keys in the same residue class is at most
\[
                              \binom{k}{2}\frac{3}{\log k}.
\]
For a prime minimizing this number, every class has size $s=O(k/\sqrt{\log k})$.
We can count these pairs in one pass for each prime with an array of at most $\sqrt k$
counters. The total cost is $O(k\ell)$ time and $O(k)$ words of working space. For a
prime $p$, a remainder can be computed by multiplying the key by $\lfloor 2^\ell/p\rfloor$,
taking the high part and correcting the quotient by at most one. Computing these
multipliers by long division takes $O(\ell^2)=O(k\ell)$ time in total.

We use an array of offsets for the residue classes of the chosen prime and build their
dictionaries one at a time, where each dictionary stores the rank of each key in the
original bucket. The array uses $O(k)$ words of $\Theta(\ell)$ bits, and we only need one
more step for a lookup. Each construction takes at most
$O(s(1+\log^2\log(s+2)))=O(k)$ words of working space by the time bound. The total
time for this bucket is $O(k\ell)$, which completes the proof.

\section{\texorpdfstring{Proof of Proposition~\ref{prop:construct}}{Proof of Proposition 1}}\label{app:construct}
We show how to build our data structures from the CDAWG (see also
Figure~\ref{fig:in-coming}).

\begin{proof}[Proof of Proposition~\ref{prop:construct}]
We identify each node with its longest string, namely $T\term$ for the sink.
By Section~\ref{sec:prelim}, the paths from the source to a node $Y$ spell out
consecutive suffixes of $Y$. For each in-coming edge $f=(X,D,Y)$, the paths ending
with this edge spell out the strings represented by $X$ followed by $D$.
Their lengths form an interval with maximum $|XD|$. Since the CDAWG is deterministic,
these intervals partition the consecutive lengths at $Y$. We first obtain the order
of the intervals and then recover the required information in two passes.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[exdiagram]
\node[exhead] at (0,.75) {Origin $X$};
\node[exhead] at (2.39,.75) {Label $D$};
\node[exhead] at (4.9,.75) {Destination $Y$};
\node[exhead] at (7.65,.75) {$XD$};
\node[exhead] at (9.5,.75) {$|XD|$};
\node[exhead] at (11.2,.75) {$p(f)$};
\node[exhead] at (13.3,.75) {Column};
\node[exfocus,minimum width=15mm] (y) at (4.9,-1.26) {$\code{aaab}$};
\foreach \i/\v/\letter/\shade/\word/\len/\sym/\col in {
 0/\code{aa}/ab/sea/aaab/4/{\text{--}}/{E_{\code{aa}}[\cdot,\code a]},
 1/\code{aa}/b/rust/aab/3/\code a/{E_{\code{aa}}[\cdot,\code b]},
 2/\code a/b/rust/ab/2/\code a/{E_{\code a}[\cdot,\code b]},
 3/\eps/b/rust/b/1/\code a/{E_{\eps}[\cdot,\code b]}}{
 \node[exvertex,minimum width=11mm] (x\i) at (0,{-.84*\i}) {$\v$};
 \draw[exedge,draw=\shade] (x\i.east)--(2.39,{-.84*\i})
  ..controls +(1,0) and +(-.68,0).. ([yshift={5.4pt-3.6pt*\i}]y.west);
 \node[exlabel,text=\shade] at (1.85,{-.84*\i}) {$\code{\letter}$};
 \node at (7.65,{-.84*\i}) {$\code{\word}$};
 \node at (9.5,{-.84*\i}) {$\len$};
 \node at (11.2,{-.84*\i}) {$\sym$};
 \node at (13.3,{-.84*\i}) {$\col$};}
\draw[ink!35] (6.37,.97)--(6.37,-2.88);
\end{tikzpicture}
\caption{The in-coming edges $f=(X,D,Y)$ of $Y=\code{aaab}$ in Figure~\ref{fig:cdawg}
after ordering the ties in the proof of Proposition~\ref{prop:construct}.
Each interval consists of a single length $|XD|$. In each row after the first,
$p(f)$ is the character immediately preceding the suffix $XD$ in $Y$.
The last column gives $E_X[\cdot,c]$, the entire column of $E_X$ for the first
character $c$ of $D$, recovered in the backward pass.}
\label{fig:in-coming}
\end{figure}

\paragraph{Ordering the in-coming edges.}
Consider two distinct in-coming edges $(X,D,Y)$ and $(X',D',Y)$ with
$|XD|>|X'D'|$. Then $X'D'$ is a suffix of $XD$. We have $|D|\ge |D'|$.
Indeed, otherwise $D'=UD$ for a non-empty string $U$, and $X'U$ is a suffix
of $X$. Thus $X'U$ is right-maximal, although it ends strictly inside the edge
labeled by $D'$, a contradiction. Hence we need only order the ties in the input.

We claim that $|D|=|D'|$ iff the labels begin with the same character and one
origin is an ancestor of the other in $A$. If $|D|=|D'|$, then $D=D'$ and
$X'$ is a suffix of $X$, which proves the forward implication.
Conversely, let $c$ be the common first character. The ancestor relation implies
that the sets of ending positions of $Xc$ and $X'c$ in $T\term$ are nested.
Each occurrence of $Xc$ extends along the edge to $XD$, which has the same
ending positions as $Y$. The same holds for $X'c$ and $X'D'$. Thus the two
nested sets both have size $\occ(Y)$, where $\occ(T\term)=1$, and coincide.
Starting from these positions, the same characters are forced up to the first
branching position or the end-marker. Hence $D=D'$.

The suffix links give $A$ without its labels. Using preorder intervals in $A$,
we test the above condition on each consecutive pair of in-coming edges in
constant time. This identifies all groups of equal label length. In each group
the origins form a chain in $A$, so decreasing depth gives decreasing $|XD|$.
We bucket sort all edges by the depth of their origins and, in decreasing order
of depth, append each edge to the list of its group. This takes $O(e)$ time and
$O(e)$ words in total. From now on, all in-coming edges are in decreasing order
of $|XD|$. In Figure~\ref{fig:in-coming}, the last three labels are all $\code b$.
Their origins $\code{aa},\code a,\eps$ have depths $2,1,0$ in $A$, respectively.

\paragraph{Forward pass.}
For each non-source node $Y$, we compute the first character $a(Y)$ of the shortest string
represented by $Y$, in topological order. For an in-coming edge from the source, the
shortest string of its interval begins with the first character of $D$. For any other edge,
it begins with $a(X)$. Hence the last in-coming edge gives $a(Y)$. We need only the order of
the intervals, never their endpoints. For each in-coming edge $f=(X,D,Y)$ except the first, the longest
string $XD$ in its interval is a proper suffix of $Y$, and the character that precedes this
suffix in $Y$ is the character computed for the previous interval, whose shortest string is
of length $|XD|+1$. We store this character as $p(f)$. Note that this argument on
consecutive lengths was used for preceding symbols by Arimura et al.~\cite{ari}.

For each internal node $Y$ of the CDAWG, removing the first character from its shortest string
gives the longest proper suffix of $Y$ that is a maximal repeat. This is because the suffix
is right-maximal, and its set of ending positions is strictly larger, which implies that it
is left-maximal or empty, while no intermediate suffix with the old set is left-maximal.
Thus, the given suffix link from $Y$ is labeled by $a(Y)$ when it is reversed to form $A$. For
the first in-coming edge, we have $XD=Y$, and every intermediate string along the edge has a
unique right-extension. Hence, the first in-coming edge of each such node gives the edge of
$B$, whose label is the first character of $D$.

\paragraph{Backward pass.}
We process the nodes in reverse topological order, beginning with $\occ(T\term)=1$ at the
sink. For each out-going edge $f=(X,D,Y)$, let $c$ be the first character of $D$. Then,
$C_X[c]=\occ(Y)$, since every occurrence of $Xc$ is extended by the rest of $D$, and $XD$
has the same ending positions as $Y$. Summing these numbers over the out-going edges gives
$\occ(X)$.

If $f$ is the first in-coming edge of an internal node $Y$, then $Q_c(X)=Y$ and column $c$ of
$E_X$ is given by the preceding characters of $Y$ with their numbers of occurrences. For
every other edge, $Q_c(X)$ is a leaf of weight $\occ(Y)$. Its color is $\lambda$ for the
first in-coming edge of the sink, and $p(f)$ otherwise, since every occurrence of $XD$ as a
proper suffix of $Y$ is preceded by $p(f)$. Thus the two passes give $A$, $B$, and $\bp$ in
$O(e)$ time, apart from sorting the children.

The two occurrences of $Y=\code{aaab}$ are preceded by $\lambda$ and $\code b$,
respectively. Thus, the first edge in Figure~\ref{fig:in-coming} gives
$E_{\code{aa}}[\lambda,\code a]=E_{\code{aa}}[\code b,\code a]=1$. For the second
edge, both of the occurrences of $\code{aab}$ are preceded by $\code a$, and thus
$E_{\code{aa}}[\code a,\code b]=2$. These are exactly the non-zero entries in
Figure~\ref{fig:matrix}(b).

\paragraph{Constructing the trees $K_p$.}
For each leaf $v$ of color $p$, we make the pair $(p,\pre_{\bp}(v))$. We also make such a
pair for the root for each color, and for $X$ for each edge of $A$ from $X$ labeled by $p$.
These are exactly the pairs for the nodes of the trees $K_p$. We sort the pairs and remove
duplicates. For each $p$, we keep the ancestors of the current node in a stack, removing the
nodes whose subtrees have been visited. This gives the parent in $K_p$ of each non-root node
$v$, and $\first$ gives the label of the edge. We compute the weights bottom-up in $O(e)$
time after sorting.

\paragraph{Numbering the left-extensions.}
We cannot afford to compute $\rho_X(p)$ explicitly for every $X$ and $p\in\Pre(X)$. Instead,
we construct the sequence of the left-extensions of each node in postorder of $\bp$ from
those of its children. The sequence of a leaf of color $p$ consists only of $p$, and that of
an internal node $X$ is $\Pre(X)$ in the order of $\rho_X$ in Lemma~\ref{lem:numbers}.

We represent each sequence by an AVL tree with the entries at its leaves, and keep the
subtree sizes and the parent pointers. Thus, we can compute the position of a given entry by
going up to the root. We can also find an entry at a given position, exchange two entries,
remove the last entry, and concatenate two sequences. Each operation takes $O(\log\sigma)$
time since each sequence has at most $\sigma+1$ entries. Whenever we exchange two entries,
we update the pointers to them.

For each leaf and each branching node of $K_p$, we keep a pointer to the entry for $p$
created there. Suppose that $X$ is a branching node of $K_p$ and its $c$-child in $K_p$
is $v$. Then, the pointer at $v$ gives exactly the entry for $p$ in the sequence at
$Y=Q_c(X)$, since all the intermediate nodes on the path from $X$ to $v$ in $\bp$
have only one child with a leaf of color $p$ in its subtree. Thus, this entry has been
passed on to $Y$ even if its position has changed. By visiting all such edges of the
trees $K_p$, we find exactly the entries for $P_{X,c}\cap H_X$ for each $c$.

Let $h=|P_{X,c}\cap H_X|$ and $s=|P_{X,c}|-h$. Before changing the sequence at $Y$,
we obtain the positions of these $h$ entries, numbered from zero, and store the triples
of Lemma~\ref{lem:numbers} with these positions if $Y$ is internal. For a leaf we need
only the triples. We sort the $h$ positions and find those smaller than $s$. For each of
them in increasing order, we exchange its entry with the next one among the last $h$
entries whose character does not belong to $H_X$. We store the pair of positions as an
exception to $f(i)=i$ in Lemma~\ref{lem:numbers} for internal $Y$. We then remove the
last $h$ entries. We have thus obtained the desired order on $P_{X,c}\setminus H_X$
in $O((h+1)\log\sigma)$ time, since we need to examine only the $h$ given positions
and the last $h$ positions.

We concatenate the remaining sequences in the order of $c$, storing their beginning
positions and sizes, and append a new entry for each $p\in H_X$. This gives the desired
sequence at $X$ and the new pointers at the branching nodes of $K_p$. Only at the root
do we read the whole sequence. We process $e$ children, remove $e-|\Post(\eps)|$ entries
by~\eqref{eq:cells}, and create $(e+1-\mu)+(\mu-1)=e$ entries in total. Since we no
longer need the sequences of the children after concatenating them, the total time is
$O(e\log\sigma)$ and the working space is $O(e)$ words.

\paragraph{Path transfers and dictionaries.}
During construction we can use the same names for the nodes of $A$ and $B$. We construct
$\dF$ in Section~\ref{sec:micro} in the same way as the trees $K_p$, sorting the pairs
$(c,\pre_A(X))$ and using a stack. With the above names, we can test for a cut and mark the
beginnings of the subpaths in constant time per pair. The binary trees, their components,
the intervals and the samples are obtained in $O(\mu)$ time. For $q$ and $b_\Sigma$ of Section~\ref{sec:micro}, we build the table
when $q\ge2$ in $2^{O(qb_\Sigma)}\operatorname{poly}(q,b_\Sigma)=O(\mu)$ time. The same holds for the reversed scan. All the sorting and the
construction of the dictionaries take $O(e\log\sigma)$ time with $O(e)$ words of working
space by Appendix~\ref{app:dict}. We discard the common names after the construction.
\end{proof}

\section{Measures of the Reversed Text}\label{app:reversal}
Of the eight measures in Section~\ref{sec:budget}, only $r$, $z$ and $\noov$ can
change under reversal. Indeed, we can reverse the phrases and their sources in a
bidirectional macro scheme, reflect the positions of a string attractor, and reverse
the right-hand sides of the grammar rules. Also, reversal preserves the number of
distinct substrings of each length.

\begin{proposition}\label{prop:reversal}
Theorems~\ref{thm:measures}--\ref{thm:logpatterns} and
Corollaries~\ref{cor:shorter} and~\ref{cor:working} still hold if each vector
$\mathbf v(T)$ of measures used in the respective statement is replaced by
$(\mathbf v(T),\mathbf v(\rev T))$, where $\mathbf v\in\{\vect,\vect'\}$.
In all cases $e=e(T)$.
\end{proposition}
\begin{proof}
The upper bounds follow by using $\mathbf v(T)$ alone. For the lower bounds,
it suffices to show that the strings $X$ used in the proofs also satisfy
$\mathbf v(\rev X)\le\mathbf v(\rev T)$ for a sufficiently large constant $C$.
We show that the three additional measures are $\Theta(t)$ for $T$ and
$O(t/C)$ for every such $X$.

\paragraph{The text $T$ of Lemma~\ref{lem:family}.}
Since $\delta(\rev T)=\delta(T)=\Theta(t)$ and $g(\rev T)=g(T)=\Theta(t)$,
\eqref{eq:measures} gives $z(\rev T)=\Theta(t)$, $\noov(\rev T)=\Theta(t)$
and $r(\rev T)=\Omega(t)$.

Consider a run boundary in the BWT of $\rev T\term$. As in the proof of
Lemma~\ref{lem:family}, the longest common prefix of the two adjacent suffixes
is a maximal repeat. A maximal repeat with $a$ right-extensions accounts for
at most $a-1$ boundaries, since each right-extension gives one interval of
suffixes. Thus $\eps$ accounts for at most $\sigma$ boundaries. Each non-empty
maximal repeat is binary and has at most three right-extensions, since the only
possible one other than $0,1$ is the first character of $\rev Q$, or $\term$
if $Q=\eps$.

The maximal repeats of $\rev T$ are the reversals of those of $T$. Hence,
apart from $0^a$ with $2t<a<H$, there are only $O(t)$ of them by the proof of
Lemma~\ref{lem:family}. These powers occur only in the first run $0^H$ of
$\rev T$. Only its first position is preceded by a character other than $0$.
Thus all the boundaries for these powers are adjacent to the same suffix,
and there are at most two of them in total. Hence $r(\rev T)=O(t)$.

\paragraph{The strings $X$ in Theorems~\ref{thm:measures}--\ref{thm:seven}
and Corollary~\ref{cor:shorter}.}
Let $q=\lfloor t/C\rfloor$. In $X$, let $a_i$ be the length of the $i$-th run
of zeros between consecutive ones, for $1\le i\le q$, and let $f$ be the length
of the final run of zeros. For $X=X_\pi$ we have $a_i=\pi_i$. In the construction
for $w^2\le m\le n-1$ in Theorem~\ref{thm:dropg}, also used in
Theorem~\ref{thm:seven}, we have $1\le a_1<\cdots<a_q\le\min\{m-2,\lfloor\sqrt n\rfloor\}$.
In either case,
\[
       \rev X=0^f1\,0^{a_q}1\cdots 0^{a_1}1\,\rev Q,
\]
where $f>\max_i a_i$ since $\sum_{i=1}^q a_i=o(n)$ and $q+\sigma=o(n)$.
The BWT of $\rev X\term$ contains only $q+\sigma$ characters different from
$0$, including $\term$. Hence $r(\rev X)\le 2(q+\sigma)+1=O(q)$.
We can generate $0^f$ with $O(\log n)$ non-overlapping phrases by doubling,
and copy each subsequent run of zeros from this prefix in one phrase.
Taking each remaining character as a single phrase gives
$z(\rev X)\le\noov(\rev X)=O(q)$ since $\log n=O(q)$ and $\sigma=o(q)$.

\paragraph{The strings $X$ in Theorem~\ref{thm:logpatterns} and Corollary~\ref{cor:working}.}
Here $qN=t/C$ and $h\le q$. We have
$z(\rev X)\le\noov(\rev X)\le g(\rev X)=g(X)=O(qN)$.
Since each identifier $D_v$ is a palindrome, reversing $G_v$ simply reverses
the order of the entries of $\pi_v$. The argument for the BWT in the proof
of Theorem~\ref{thm:logpatterns} is independent of the order of the strings
$G_v$, since we remove the suffixes beginning in the first and last identifiers
of each $G_v$.

It remains to consider the run $0^f$, which is now at the beginning of $\rev X$.
As before, we remove the suffix beginning at its first position. All other
suffixes beginning in this run are preceded by $0$. In each such suffix,
$0^{2h+1}$ first occurs either at position $1$ or after a whole identifier
of length $2h+2$. Thus none of these suffixes belongs to an interval for
suffixes beginning in the remaining identifiers. The same bound
$r(\rev X)=O(qN)$ follows.

The constants in the above bounds are independent of $C$ and $m$ for
sufficiently large parameters. Thus, by choosing $C$ sufficiently large,
we obtain the required inequalities for all the strings $X$, and the lower
bounds follow from~\eqref{eq:answers}.
\end{proof}
\end{document}